\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{stmaryrd}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{authblk}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage[export]{adjustbox}
\usepackage{float}
\usepackage{longtable}
\usepackage{calc}
\usepackage{newunicodechar}
\usepackage{listings}
\usepackage{xurl}
\usepackage[numbers]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}

\let\origtextunderscore\_
\renewcommand{\_}{\origtextunderscore\allowbreak}

\usepackage{fancyhdr}
\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\small\textcopyright\ Copyright 2026 Catskills Research Company}%
  \fancyfoot[R]{\thepage}%
}

\usepackage[breakable,skins]{tcolorbox}
\definecolor{LeanGreen}{RGB}{20,120,80}
\newtcolorbox{sourcequote}[1]{%
  breakable,
  enhanced,
  colback=LeanGreen!5,
  colframe=LeanGreen!55!black,
  boxrule=0.45pt,
  arc=1.5pt,
  left=8pt, right=8pt, top=2pt, bottom=5pt,
  before skip=0.2\baselineskip,
  after skip=0.65\baselineskip,
  fontupper=\small,
  before upper={\setlength{\parindent}{1em}\setlength{\parskip}{0.35em}},
  title={#1},
  fonttitle=\sffamily\bfseries\scriptsize,
  colbacktitle=LeanGreen!14,
  coltitle=LeanGreen!80!black,
  toptitle=1.6pt,
  bottomtitle=1.6pt,
}

\definecolor{keywordcolor}{rgb}{0.7, 0.1, 0.1}
\definecolor{tacticcolor}{rgb}{0.0, 0.1, 0.6}
\definecolor{commentcolor}{rgb}{0.4, 0.4, 0.4}
\definecolor{symbolcolor}{rgb}{0.0, 0.1, 0.6}
\definecolor{sortcolor}{rgb}{0.1, 0.5, 0.1}
\definecolor{attributecolor}{rgb}{0.7, 0.1, 0.1}

\lstdefinelanguage{lean} {
mathescape=false,
texcl=false,
morekeywords=[1]{
import, prelude, protected, private, noncomputable, definition, meta, renaming,
hiding, parameter, parameters, begin, constant, constants,
lemma, variable, variables, theory,
print, theorem, example,
open, as, export, override, axiom, axioms, inductive, with,
structure, record, universe, universes,
alias, help, precedence, reserve, declare_trace, add_key_equivalence,
match, infix, infixl, infixr, notation, postfix, prefix, instance,
eval, reduce, check, end, this,
using, using_well_founded, namespace, section,
attribute, local, set_option, extends, include, omit, class,
raw, replacing,
calc, have, show, suffices, by, in, at, let, forall, Pi, fun,
exists, if, dif, then, else, assume, obtain, from, register_simp_ext, unless, break, continue,
mutual, do, def, run_cmd, const,
partial, mut, where, macro, syntax, deriving,
return, try, catch, for, macro_rules, declare_syntax_cat, abbrev},
morekeywords=[2]{Sort, Type, Prop},
morekeywords=[3]{
assumption,
apply, intro, intros, allGoals,
generalize, clear, revert, done, exact,
refine, repeat, cases, rewrite, rw,
simp, simp_all, contradiction,
constructor, injection,
induction,
},
literate=
{α}{{\ensuremath{\mathrm{\alpha}}}}1
{β}{{\ensuremath{\mathrm{\beta}}}}1
{γ}{{\ensuremath{\mathrm{\gamma}}}}1
{δ}{{\ensuremath{\mathrm{\delta}}}}1
{ε}{{\ensuremath{\mathrm{\varepsilon}}}}1
{ζ}{{\ensuremath{\mathrm{\zeta}}}}1
{η}{{\ensuremath{\mathrm{\eta}}}}1
{θ}{{\ensuremath{\mathrm{\theta}}}}1
{ι}{{\ensuremath{\mathrm{\iota}}}}1
{κ}{{\ensuremath{\mathrm{\kappa}}}}1
{μ}{{\ensuremath{\mathrm{\mu}}}}1
{ν}{{\ensuremath{\mathrm{\nu}}}}1
{ξ}{{\ensuremath{\mathrm{\xi}}}}1
{π}{{\ensuremath{\mathrm{\mathnormal{\pi}}}}}1
{ρ}{{\ensuremath{\mathrm{\rho}}}}1
{σ}{{\ensuremath{\mathrm{\sigma}}}}1
{τ}{{\ensuremath{\mathrm{\tau}}}}1
{φ}{{\ensuremath{\mathrm{\varphi}}}}1
{χ}{{\ensuremath{\mathrm{\chi}}}}1
{ψ}{{\ensuremath{\mathrm{\psi}}}}1
{ω}{{\ensuremath{\mathrm{\omega}}}}1
{Γ}{{\ensuremath{\mathrm{\Gamma}}}}1
{Δ}{{\ensuremath{\mathrm{\Delta}}}}1
{Θ}{{\ensuremath{\mathrm{\Theta}}}}1
{Λ}{{\ensuremath{\mathrm{\Lambda}}}}1
{Σ}{{\ensuremath{\mathrm{\Sigma}}}}1
{Φ}{{\ensuremath{\mathrm{\Phi}}}}1
{Ξ}{{\ensuremath{\mathrm{\Xi}}}}1
{Ψ}{{\ensuremath{\mathrm{\Psi}}}}1
{Ω}{{\ensuremath{\mathrm{\Omega}}}}1
{ℵ}{{\ensuremath{\aleph}}}1
{≤}{{\ensuremath{\leq}}}1
{≥}{{\ensuremath{\geq}}}1
{≠}{{\ensuremath{\neq}}}1
{≈}{{\ensuremath{\approx}}}1
{≡}{{\ensuremath{\equiv}}}1
{≃}{{\ensuremath{\simeq}}}1
{≤}{{\ensuremath{\leq}}}1
{≥}{{\ensuremath{\geq}}}1
{∂}{{\ensuremath{\partial}}}1
{∆}{{\ensuremath{\triangle}}}1 
{∫}{{\ensuremath{\int}}}1
{∑}{{\ensuremath{\mathrm{\Sigma}}}}1
{Π}{{\ensuremath{\mathrm{\Pi}}}}1
{⊥}{{\ensuremath{\perp}}}1
{∞}{{\ensuremath{\infty}}}1
{∂}{{\ensuremath{\partial}}}1
{∓}{{\ensuremath{\mp}}}1
{±}{{\ensuremath{\pm}}}1
{×}{{\ensuremath{\times}}}1
{⊕}{{\ensuremath{\oplus}}}1
{⊗}{{\ensuremath{\otimes}}}1
{⊞}{{\ensuremath{\boxplus}}}1
{∇}{{\ensuremath{\nabla}}}1
{√}{{\ensuremath{\sqrt}}}1
{⬝}{{\ensuremath{\cdot}}}1
{•}{{\ensuremath{\cdot}}}1
{∘}{{\ensuremath{\circ}}}1
{⁻}{{\ensuremath{^{-}}}}1
{▸}{{\ensuremath{\blacktriangleright}}}1
{∧}{{\ensuremath{\wedge}}}1
{∨}{{\ensuremath{\vee}}}1
{¬}{{\ensuremath{\neg}}}1
{⊢}{{\ensuremath{\vdash}}}1
{⟨}{{\ensuremath{\langle}}}1
{⟩}{{\ensuremath{\rangle}}}1
{↦}{{\ensuremath{\mapsto}}}1
{←}{{\ensuremath{\leftarrow}}}1
{<-}{{\ensuremath{\leftarrow}}}1
{→}{{\ensuremath{\rightarrow}}}1
{↔}{{\ensuremath{\leftrightarrow}}}1
{⇒}{{\ensuremath{\Rightarrow}}}1
{⟹}{{\ensuremath{\Longrightarrow}}}1
{⇐}{{\ensuremath{\Leftarrow}}}1
{⟸}{{\ensuremath{\Longleftarrow}}}1
{∩}{{\ensuremath{\cap}}}1
{∪}{{\ensuremath{\cup}}}1
{⊂}{{\ensuremath{\subseteq}}}1
{⊆}{{\ensuremath{\subseteq}}}1
{⊄}{{\ensuremath{\nsubseteq}}}1
{⊈}{{\ensuremath{\nsubseteq}}}1
{⊃}{{\ensuremath{\supseteq}}}1
{⊇}{{\ensuremath{\supseteq}}}1
{⊅}{{\ensuremath{\nsupseteq}}}1
{⊉}{{\ensuremath{\nsupseteq}}}1
{∈}{{\ensuremath{\in}}}1
{∉}{{\ensuremath{\notin}}}1
{∋}{{\ensuremath{\ni}}}1
{∌}{{\ensuremath{\notni}}}1
{∅}{{\ensuremath{\emptyset}}}1
{∖}{{\ensuremath{\setminus}}}1
{†}{{\ensuremath{\dag}}}1
{ℕ}{{\ensuremath{\mathbb{N}}}}1
{ℤ}{{\ensuremath{\mathbb{Z}}}}1
{ℝ}{{\ensuremath{\mathbb{R}}}}1
{ℚ}{{\ensuremath{\mathbb{Q}}}}1
{ℂ}{{\ensuremath{\mathbb{C}}}}1
{⌞}{{\ensuremath{\llcorner}}}1
{⌟}{{\ensuremath{\lrcorner}}}1
{⦃}{{\ensuremath{\{\!|}}}1
{⦄}{{\ensuremath{|\!\}}}}1
{‖}{{\ensuremath{\|}}}1
{₁}{{\ensuremath{_1}}}1
{₂}{{\ensuremath{_2}}}1
{₃}{{\ensuremath{_3}}}1
{₄}{{\ensuremath{_4}}}1
{₅}{{\ensuremath{_5}}}1
{₆}{{\ensuremath{_6}}}1
{₇}{{\ensuremath{_7}}}1
{₈}{{\ensuremath{_8}}}1
{₉}{{\ensuremath{_9}}}1
{₀}{{\ensuremath{_0}}}1
{ᵢ}{{\ensuremath{_i}}}1
{ⱼ}{{\ensuremath{_j}}}1
{ₐ}{{\ensuremath{_a}}}1
{¹}{{\ensuremath{^1}}}1
{ₙ}{{\ensuremath{_n}}}1
{ₘ}{{\ensuremath{_m}}}1
{ₚ}{{\ensuremath{_p}}}1
{↑}{{\ensuremath{\uparrow}}}1
{↓}{{\ensuremath{\downarrow}}}1
{...}{{\ensuremath{\ldots}}}1
{·}{{\ensuremath{\cdot}}}1
{▸}{{\ensuremath{\triangleright}}}1
{Σ}{{\color{symbolcolor}\ensuremath{\Sigma}}}1
{Π}{{\color{symbolcolor}\ensuremath{\Pi}}}1
{∀}{{\color{symbolcolor}\ensuremath{\forall}}}1
{∃}{{\color{symbolcolor}\ensuremath{\exists}}}1
{λ}{{\color{symbolcolor}\ensuremath{\mathrm{\lambda}}}}1
{\$}{{\color{symbolcolor}\$}}1
{:=}{{\color{symbolcolor}:=}}1
{=}{{\color{symbolcolor}=}}1
{<|>}{{\color{symbolcolor}<|>}}1
{<\$>}{{\color{symbolcolor}<\$>}}1
{+}{{\color{symbolcolor}+}}1
{*}{{\color{symbolcolor}*}}1,
morecomment=[s][\color{commentcolor}]{/-}{-/},
morecomment=[l][\itshape \color{commentcolor}]{--},
showstringspaces=false,
keepspaces=true,
morestring=[b]",
morestring=[d],
tabsize=3,
extendedchars=false,
sensitive=true,
breaklines=true,
breakatwhitespace=true,
basicstyle=\ttfamily\small,
captionpos=b,
columns=[l]fullflexible,
identifierstyle={\ttfamily\color{black}},
keywordstyle=[1]{\ttfamily\color{keywordcolor}},
keywordstyle=[2]{\ttfamily\color{sortcolor}},
keywordstyle=[3]{\ttfamily\color{tacticcolor}},
keywordstyle=[4]{\ttfamily\color{attributecolor}},
stringstyle=\ttfamily,
commentstyle={\ttfamily\footnotesize },
}

\lstdefinestyle{leanbox}{
  language=lean,
  basicstyle=\footnotesize\ttfamily,
  columns=fullflexible,
  keepspaces=true,
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  upquote=true,
  extendedchars=true,
  inputencoding=utf8,
  morekeywords=[1]{opaque, elab, elab_rules, module, public, section},
  morekeywords=[3]{
    rfl, ext, obtain, use, change, convert, congr, ring, linarith, norm_num,
    decide, native_decide, aesop, omega, gcongr, funext, congrArg, exact_mod_cast,
    push_neg, by_cases, by_contra, left, right, rcases, rintro,
    simp_rw, dsimp, unfold, fold, delta, rename_i
  },
  literate=
    {§}{{\S}}1
    {¬}{{\ensuremath{\neg}}}1
    {·}{{\ensuremath{\cdot}}}1
    {×}{{\ensuremath{\times}}}1
    {Γ}{{\ensuremath{\Gamma}}}1
    {Δ}{{\ensuremath{\Delta}}}1
    {Η}{{\ensuremath{H}}}1
    {Θ}{{\ensuremath{\Theta}}}1
    {Κ}{{\ensuremath{K}}}1
    {Σ}{{\color{symbolcolor}\ensuremath{\Sigma}}}1
    {α}{{\ensuremath{\alpha}}}1
    {β}{{\ensuremath{\beta}}}1
    {λ}{{\color{symbolcolor}\ensuremath{\lambda}}}1
    {σ}{{\ensuremath{\sigma}}}1
    {τ}{{\ensuremath{\tau}}}1
    {φ}{{\ensuremath{\varphi}}}1
    {χ}{{\ensuremath{\chi}}}1
    {ψ}{{\ensuremath{\psi}}}1
    {ᵢ}{{\textsubscript{i}}}1
    {ⱼ}{{\textsubscript{j}}}1
    {—}{{\textemdash}}1
    {–}{{\textendash}}1
    {…}{{\ldots}}1
    {′}{{\ensuremath{^{\prime}}}}1
    {⁺}{{\textsuperscript{+}}}1
    {⁻}{{\textsuperscript{\ensuremath{-}}}}1
    {ⁱ}{{\textsuperscript{i}}}1
    {¹}{{\textsuperscript{1}}}1
    {₀}{{\textsubscript{0}}}1
    {₁}{{\textsubscript{1}}}1
    {₂}{{\textsubscript{2}}}1
    {₃}{{\textsubscript{3}}}1
    {₊}{{\textsubscript{+}}}1
    {ₙ}{{\textsubscript{n}}}1
    {ₚ}{{\textsubscript{p}}}1
    {ₖ}{{\textsubscript{k}}}1
    {ₘ}{{\textsubscript{m}}}1
    {ₜ}{{\textsubscript{t}}}1
    {ι}{{\ensuremath{\iota}}}1
    {ω}{{\ensuremath{\omega}}}1
    {ḡ}{{\={g}}}1
    {ē}{{\={e}}}1
    {ń}{{\'{n}}}1
    {ˢ}{{\textsuperscript{s}}}1
    {⦃}{{\textbraceleft\textbraceleft}}2
    {⦄}{{\textbraceright\textbraceright}}2
    {𝒵}{{\ensuremath{\mathcal{Z}}}}1
    {𝓕}{{\ensuremath{\mathcal{F}}}}1
    {ℕ}{{\ensuremath{\mathbb{N}}}}1
    {←}{{\ensuremath{\leftarrow}}}1
    {↑}{{\ensuremath{\uparrow}}}1
    {→}{{\color{symbolcolor}\ensuremath{\rightarrow}}}1
    {↓}{{\ensuremath{\downarrow}}}1
    {↔}{{\ensuremath{\leftrightarrow}}}1
    {↥}{{\ensuremath{\Uparrow}}}1
    {↦}{{\color{symbolcolor}\ensuremath{\mapsto}}}1
    {↪}{{\ensuremath{\hookrightarrow}}}1
    {↟}{{\ensuremath{\Uparrow}}}1
    {⇄}{{\ensuremath{\rightleftarrows}}}1
    {⇑}{{\ensuremath{\Uparrow}}}1
    {⇒}{{\color{symbolcolor}\ensuremath{\Rightarrow}}}1
    {⨆}{{\ensuremath{\bigcup}}}1
    {𝕆}{{\ensuremath{\mathbb{O}}}}1
    {∀}{{\color{symbolcolor}\ensuremath{\forall}}}1
    {∃}{{\color{symbolcolor}\ensuremath{\exists}}}1
    {∅}{{\ensuremath{\emptyset}}}1
    {∈}{{\ensuremath{\in}}}1
    {∉}{{\ensuremath{\notin}}}1
    {∘}{{\ensuremath{\circ}}}1
    {∋}{{\ensuremath{\ni}}}1
    {∩}{{\ensuremath{\cap}}}1
    {∏}{{\ensuremath{\prod}}}1
    {∞}{{\ensuremath{\infty}}}1
    {⋂}{{\ensuremath{\bigcap}}}1
    {⋃}{{\ensuremath{\bigcup}}}1
    {∧}{{\ensuremath{\wedge}}}1
    {∨}{{\ensuremath{\vee}}}1
    {∪}{{\ensuremath{\cup}}}1
    {∼}{{\ensuremath{\sim}}}1
    {≠}{{\color{symbolcolor}\ensuremath{\neq}}}1
    {≤}{{\ensuremath{\leq}}}1
    {≥}{{\ensuremath{\geq}}}1
    {≪}{{\ensuremath{\ll}}}1
    {≃}{{\ensuremath{\simeq}}}1
    {≅}{{\ensuremath{\cong}}}1
    {⊆}{{\ensuremath{\subseteq}}}1
    {⊑}{{\ensuremath{\sqsubseteq}}}1
    {⊔}{{\ensuremath{\sqcup}}}1
    {⊓}{{\ensuremath{\sqcap}}}1
    {⊢}{{\ensuremath{\vdash}}}1
    {⊣}{{\ensuremath{\dashv}}}1
    {⊤}{{\ensuremath{\top}}}1
    {⊥}{{\ensuremath{\bot}}}1
    {⊨}{{\ensuremath{\vDash}}}1
    {⊬}{{\ensuremath{\nvdash}}}1
    {⊭}{{\ensuremath{\nvDash}}}1
    {⋀}{{\ensuremath{\bigwedge}}}1
    {⋁}{{\ensuremath{\bigvee}}}1
    {─}{{\ensuremath{-}}}1
    {│}{{\ensuremath{|}}}1
    {└}{{+}}1
    {├}{{+}}1
    {□}{{\ensuremath{\square}}}1
    {▸}{{\ensuremath{\blacktriangleright}}}1
    {◇}{{\ensuremath{\lozenge}}}1
    {⟨}{{\ensuremath{\langle}}}1
    {⟩}{{\ensuremath{\rangle}}}1
    {⟶}{{\color{symbolcolor}\ensuremath{\longrightarrow}}}2
    {⟷}{{\ensuremath{\longleftrightarrow}}}2
    {⟹}{{\color{symbolcolor}\ensuremath{\Longrightarrow}}}2
    {Λ}{{\ensuremath{\Lambda}}}1
    {ε}{{\ensuremath{\varepsilon}}}1
    {π}{{\ensuremath{\pi}}}1
    {ρ}{{\ensuremath{\rho}}}1
    {ℝ}{{\ensuremath{\mathbb{R}}}}1
    {∑}{{\ensuremath{\sum}}}1
    {ᶜ}{{\textsuperscript{c}}}1
    {₋}{{\textsubscript{-}}}1
    {’}{{'}}1
    {“}{{``}}1
    {”}{{''}}1
    {:=}{{\color{symbolcolor}:=}}2
    {=}{{\color{symbolcolor}=}}1
}
\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{β}{\ensuremath{\beta}}
\newunicodechar{σ}{\ensuremath{\sigma}}
\newunicodechar{φ}{\ensuremath{\varphi}}
\newunicodechar{μ}{\ensuremath{\mu}}
\newunicodechar{χ}{\ensuremath{\chi}}
\newunicodechar{ψ}{\ensuremath{\psi}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{Δ}{\ensuremath{\Delta}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{¬}{\ensuremath{\neg}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{□}{\ensuremath{\square}}
\newunicodechar{◇}{\ensuremath{\lozenge}}
\newunicodechar{∼}{\ensuremath{\sim}}
\newunicodechar{→}{\ensuremath{\rightarrow}}
\newunicodechar{←}{\ensuremath{\leftarrow}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\newunicodechar{↦}{\ensuremath{\mapsto}}
\newunicodechar{⇒}{\ensuremath{\Rightarrow}}
\newunicodechar{⟶}{\ensuremath{\longrightarrow}}
\newunicodechar{⟷}{\ensuremath{\longleftrightarrow}}
\newunicodechar{⟹}{\ensuremath{\Longrightarrow}}
\newunicodechar{⟺}{\ensuremath{\Longleftrightarrow}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{⊢}{\ensuremath{\vdash}}
\newunicodechar{⊨}{\ensuremath{\vDash}}
\newunicodechar{≠}{\ensuremath{\neq}}
\newunicodechar{≈}{\ensuremath{\approx}}
\newunicodechar{≅}{\ensuremath{\cong}}
\newunicodechar{≪}{\ensuremath{\ll}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{⊇}{\ensuremath{\supseteq}}
\newunicodechar{⊋}{\ensuremath{\supsetneq}}
\newunicodechar{⊑}{\ensuremath{\sqsubseteq}}
\newunicodechar{⊔}{\ensuremath{\sqcup}}
\newunicodechar{⊓}{\ensuremath{\sqcap}}
\newunicodechar{⊤}{\ensuremath{\top}}
\newunicodechar{⊥}{\ensuremath{\bot}}
\newunicodechar{⊣}{\ensuremath{\dashv}}
\newunicodechar{↪}{\ensuremath{\hookrightarrow}}
\newunicodechar{↟}{\ensuremath{\Uparrow}}
\newunicodechar{⇄}{\ensuremath{\rightleftarrows}}
\newunicodechar{⇑}{\ensuremath{\Uparrow}}
\newunicodechar{⨆}{\ensuremath{\bigcup}}
\newunicodechar{𝕆}{\ensuremath{\mathbb{O}}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{⊕}{\ensuremath{\oplus}}
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{⟨}{\ensuremath{\langle}}
\newunicodechar{⟩}{\ensuremath{\rangle}}
\newunicodechar{₀}{\textsubscript{0}}
\newunicodechar{₁}{\textsubscript{1}}
\newunicodechar{ₙ}{\textsubscript{n}}
\newunicodechar{⁺}{\textsuperscript{+}}
\newunicodechar{′}{\ensuremath{^{\prime}}}
\newunicodechar{¹}{\textsuperscript{1}}
\newunicodechar{ⁱ}{\textsuperscript{i}}
\newunicodechar{⁻}{\textsuperscript{-}}
\newunicodechar{ⁿ}{\textsuperscript{n}}
\newunicodechar{₂}{\textsubscript{2}}
\newunicodechar{₃}{\textsubscript{3}}
\newunicodechar{ₖ}{\textsubscript{k}}
\newunicodechar{ₘ}{\textsubscript{m}}
\newunicodechar{ₚ}{\textsubscript{p}}
\newunicodechar{ₜ}{\textsubscript{t}}
\newunicodechar{ᵢ}{\textsubscript{i}}
\newunicodechar{ⱼ}{\textsubscript{j}}
\newunicodechar{₊}{\textsubscript{+}}
\newunicodechar{Η}{\ensuremath{\mathrm{H}}}
\newunicodechar{Θ}{\ensuremath{\Theta}}
\newunicodechar{Κ}{\ensuremath{\mathrm{K}}}
\newunicodechar{Σ}{\ensuremath{\Sigma}}
\newunicodechar{ι}{\ensuremath{\iota}}
\newunicodechar{λ}{\ensuremath{\lambda}}
\newunicodechar{τ}{\ensuremath{\tau}}
\newunicodechar{ω}{\ensuremath{\omega}}
\newunicodechar{≤}{\ensuremath{\leq}}
\newunicodechar{≥}{\ensuremath{\geq}}
\newunicodechar{≃}{\ensuremath{\simeq}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{∋}{\ensuremath{\ni}}
\newunicodechar{∅}{\ensuremath{\emptyset}}
\newunicodechar{∘}{\ensuremath{\circ}}
\newunicodechar{∞}{\ensuremath{\infty}}
\newunicodechar{∨}{\ensuremath{\vee}}
\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{⋀}{\ensuremath{\bigwedge}}
\newunicodechar{⋁}{\ensuremath{\bigvee}}
\newunicodechar{⋂}{\ensuremath{\bigcap}}
\newunicodechar{⊬}{\ensuremath{\nvdash}}
\newunicodechar{⊭}{\ensuremath{\nvDash}}
\newunicodechar{↑}{\ensuremath{\uparrow}}
\newunicodechar{↓}{\ensuremath{\downarrow}}
\newunicodechar{↥}{\ensuremath{\Uparrow}}
\newunicodechar{⟸}{\ensuremath{\Longleftarrow}}
\newunicodechar{⨅}{\ensuremath{\bigcap}}
\newunicodechar{◁}{\ensuremath{\triangleleft}}
\newunicodechar{▸}{\ensuremath{\blacktriangleright}}
\newunicodechar{𝓕}{\ensuremath{\mathcal{F}}}
\newunicodechar{─}{\-}
\newunicodechar{└}{\textasciigrave{}|}
\newunicodechar{├}{\textbar{}}
\newunicodechar{ē}{\={e}}
\newunicodechar{ń}{\'{n}}
\newunicodechar{ḡ}{\={g}}
\newunicodechar{·}{\textperiodcentered{}}
\newunicodechar{—}{\textemdash{}}
\newunicodechar{–}{\textendash{}}
\newunicodechar{…}{\ldots}
\newunicodechar{§}{\S}
\newunicodechar{│}{\ensuremath{\mid}}
\newunicodechar{✓}{\ensuremath{\checkmark}}
\newunicodechar{æ}{\ae}
\newunicodechar{ö}{\"o}

\title{\textbf{Nowakowska's Theory of Actions in Lean 4}}

        \author[1]{\textbf{Lars Warren Ericson}}
        \affil[1]{Catskills Research Company}
        \affil[1]{\url{https://github.com/catskillsresearch/nowakowska1982}}
        \affil[1]{\texttt{lars.ericson@catskillsresearch.com}}

        \date{\today}

\begin{document}

        \maketitle

        \begin{center}
          \small
          \textbf{ORCID:} 0000-0001-8299-9361 \\
          \textbf{Palomar Registration:} \url{https://palomar-registry.org/entry?id=PALOMAR-2026-11-15-000006&version=1}
        \end{center}

        \begin{abstract}
        We give a Lean 4 / Mathlib formalization that synthesizes Maria Nowakowska's \emph{A Formal Theory of Actions} \cite{Nowakowska82} with the parts of \emph{Language of Motivation and Language of Actions} \cite{Nowakowska73a} that 1982 cites for omitted proofs and for the motivational calculus (here: §§2.1.4, 2.2.4, 5.1--5.3). The library covers the action-system sixtuplet, weak and strong attainability, Prax / Prax-min, a sampled MotCalc speaker-world model, verbal embedding with motivational consistency / satisfiability / \(\psi(A)\), promise closure, an automaton reading of the sixtuplet, and Arrow-style choice with clinical corollary packaging, with a small checked example.

Where 1982 asserts results without a proof or enumeration, we supply machine-checked arguments: the \textbf{113} four-motive conflict families (stated, not enumerated); a reachability realization of the §13 automaton reading; and the promise / offense context-free theorems (§7, proofs deferred to {[}5{]} = 1973 §5.3), reconstructed with factor-minimal first offenses and with classical Ch. 3 CF∩regular closure \textbf{proved in Lean} (not left as a hypothesis). MotCalc contributions check sampled §2.1.4 semantic implications against the §2.2.4 epistemic model rather than new omitted theorems.
        \end{abstract}

        \newpage
        \tableofcontents
        \newpage

\newpage
\section{Introduction}\label{introduction}

\begin{figure}[H]
\centering
\includegraphics[max width=0.92\linewidth,keepaspectratio]{Actions-5eecee6ad6.png}
\caption{Actions: Theory of Actions}
\end{figure}

This report formalizes Maria Nowakowska's \emph{A Formal Theory of Actions: Syntax and Semantics of Behaviour} \cite{Nowakowska82}, building on her earlier treatments in \cite{Nowakowska73a,Nowakowska73b}. The paper presents behaviour as a language of actions with a semantics of time-results, then studies attainability, motivational consistency, organization, and automata.

The Lean 4 library \texttt{Actions} (toolchain and Mathlib \texttt{v4.36.0-rc2}) checks definitions, lemmas, and examples for the mathematical core of §§2, 4--7, and 13, drawing MotCalc and promise-CF proofs from scanned 1973 ranges (§§2.1.4, 2.2.4, 5.1--5.3). Beside each Lean module, mathematical English describes every definition and states and proves every theorem, with Lean names in typewriter font in parentheses; other prose without checked mathematics appears as short AI summaries only. Compared claims centre on verification of the stated 113 conflict families, a reachability reading of the §13 automaton bridge, Arrow impossibility in the finite 2×3 encoding, and machine-checked promise/offense CF reconstructions from 1973 §5.3.2--5.3.3 with CF ∩ Regular proved in Lean, together with verbal-embedding duration coherence from §5.1--5.3.

\newpage
\section{Action system (sixtuplet)}\label{action-system-sixtuplet}

Nowakowska opens §2 by fixing the primitive vocabulary of the theory: elementary actions, a distinguished pause, a duration function, the language of admissible strings, a set of outcomes, and a causation relation linking strings to time-results. Interpretations of admissibility (physical, psychological, social, organizational, object-relative, methodological) are deferred; the Lean encoding records only the formal sixtuplet and the basic lemmas about duration.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~144--145}
Define a \emph{primitive system} as a sixtuplet \[\langle D,\#,\varphi,L,S,R\rangle.\] Here \(D\) is an alphabet of elementary actions with a distinguished \emph{pause} \(\#\), and \(\varphi:D\to\mathbb{R}_{>0}\) assigns a duration to each action, with \(\varphi(\#)=1\). Let \(L\subseteq D^*\) be the \emph{language of admissible strings}, let \(S\) be a set of \emph{outcomes}, and let \(R\) relate a string \(u\in L\) to a \emph{time-result} \((s,t)\) when performing \(u\) brings about \(s\) at time \(t\).
\end{sourcequote}

An action system (\texttt{Action\allowbreak{}System}) is a sixtuplet \(\langle D,\#,\varphi,L,S,R\rangle\): an alphabet \(D\) of elementary actions with a distinguished pause \(\#\); a duration map \(\varphi:D\to\mathbb{R}\) that is strictly positive on every action and satisfies \(\varphi(\#)=1\); a set \(S\) of outcomes; a language \(L\subseteq D^*\) of physically admissible strings; and a causation relation \(R\) relating strings, outcomes, and discrete times. Only strings from \(L\) may stand in \(R\).

A pause string of length \(n\) (\texttt{pause\allowbreak{}String}) is the \(n\)-fold concatenation of \(\#\). A time-result (\texttt{Time\allowbreak{}Result}) is a pair \((s,t)\) with \(s\in S\) and \(t\in\mathbb{N}\). The inverse image \(R^{-1}(s,t)\) (\texttt{Rinv}) is the set of strings \(u\) such that \(R(u,s,t)\) holds.

\textbf{Theorem} (\texttt{Rinv\_\allowbreak{}subset\_\allowbreak{}L}). \(R^{-1}(s,t)\subseteq L\) for every time-result. \emph{Proof.} Immediate from the side condition that only members of \(L\) stand in \(R\).

A time-result is attainable (\texttt{Attainable}) when its inverse image is nonempty.

\medskip\noindent\textbf{\href{ActionSystem.lean}{Actions/ActionSystem.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib.Algebra.BigOperators.Group.List.Basic
public import Mathlib.Algebra.Order.Archimedean.Real.Basic
import Mathlib.Tactic

@[expose] public section

/-!
# Nowakowska action system (sixtuplet)

Formalization of the primitive system
`⟨D, #, φ, L, S, R⟩` from Nowakowska, *A Formal Theory of Actions* (1982).
-/

namespace Actions

/-- Elementary actions, distinguished pause, duration, language of actions,
outcomes, and the causation relation `R`. -/
structure ActionSystem where
  /-- Alphabet of elementary actions. -/
  D : Type*
  /-- Distinguished pause action. -/
  pause : D
  /-- Duration of an elementary action (positive for every action). -/
  φ : D → ℝ
  φ_pos : ∀ d, 0 < φ d
  /-- Duration of a pause is `1`. -/
  φ_pause : φ pause = 1
  /-- Outcomes of interest. -/
  S : Type*
  /-- Admissible strings (`L ⊆ D*`). -/
  L : Set (List D)
  /-- Causation: string `u` brings about outcome `s` at discrete time `t`.
  Time is specialized to `ℕ` (Nowakowska’s countable time moments). -/
  R : List D → S → ℕ → Prop
  /-- Only admissible strings stand in `R`. -/
  R_mem_L : ∀ {u s t}, R u s t → u ∈ L

namespace ActionSystem

variable (A : ActionSystem)

/-- Longer pauses are concatenations of the pause action. -/
def pauseString (n : ℕ) : List A.D :=
  List.replicate n A.pause

/-- A time-result is a pair `(s, t)`. -/
abbrev TimeResult := A.S × ℕ

/-- Inverse image of a time-result under `R` (eq. (2) in the paper). -/
def Rinv (s : A.S) (t : ℕ) : Set (List A.D) :=
  { u | A.R u s t }

theorem Rinv_subset_L (s : A.S) (t : ℕ) :
    A.Rinv s t ⊆ A.L := by
  intro u hu
  exact A.R_mem_L hu

/-- A time-result is attainable when its inverse image is nonempty. -/
def Attainable (s : A.S) (t : ℕ) : Prop :=
  (A.Rinv s t).Nonempty

end ActionSystem

end Actions
\end{lstlisting}

\newpage
\section{Weak and strong attainability}\label{weak-and-strong-attainability}

Section 4 defines attainability of time-results via \(R^{-1}\), then lifts Boolean combinations of goals to unions, intersections, and complements of realizing strings. Weak attainability is a nonempty union; strong attainability is a nonempty intersection (correcting the printed union for ``strongly''). Motive conflict is weak-but-not-strong attainability of a desirable set \(C\).

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~149--150}
Define the \emph{inverse image} of a time-result by \[R^{-1}(s,t)=\{u\in L:u\,R\,(s,t)\}.\] The time-result \((s,t)\) is \emph{attainable} when this set is nonempty. For a finite \emph{goal set} \(C=\{(s_i,t_i)\}\), say that \(C\) is \emph{weakly attainable} when \(\bigcup_i R^{-1}(s_i,t_i)\neq\varnothing\), and \emph{strongly attainable} when \(\bigcap_i R^{-1}(s_i,t_i)\neq\varnothing\). Negation of \((s,t)\) corresponds to the complement \(L\setminus R^{-1}(s,t)\).
\end{sourcequote}

A finite goal configuration \(C\) (\texttt{Goal\allowbreak{}Set}) is a list of time-results. The weak realizing set (\texttt{Rinv\allowbreak{}Union}) is the union of the individual inverse images; the strong realizing set (\texttt{Rinv\allowbreak{}Inter}) is their intersection. Weak attainability (\texttt{Weakly\allowbreak{}Attainable}) means the union is nonempty (at least one time-result in \(C\) can be brought about); strong attainability (\texttt{Strongly\allowbreak{}Attainable}) means the intersection is nonempty (some single string realizes every member of \(C\)).

\textbf{Theorem} (\texttt{strongly\_\allowbreak{}implies\_\allowbreak{}weakly}). If \(C\) is nonempty and strongly attainable, then it is weakly attainable. \emph{Proof.} A common realizer of every member of \(C\) realizes, in particular, the first member, hence lies in the union.

The negation of a time-result \((s,t)\) (\texttt{Rinv\allowbreak{}Neg}) consists of the admissible strings that do not cause \((s,t)\). Motive conflict (\texttt{Motive\allowbreak{}Conflict}) is the pattern ``weakly but not strongly attainable'': each desideratum is separately achievable, but no string achieves them all at once.

\textbf{Theorem} (\texttt{weakly\_\allowbreak{}iff\_\allowbreak{}strongly\_\allowbreak{}singleton}). On a singleton goal set \(\{(s,t)\}\), weak and strong attainability coincide. \emph{Proof.} The union and intersection of a one-element family are the same set, so nonemptiness is equivalent.

\medskip\noindent\textbf{\href{Goals.lean}{Actions/Attainability/Goals.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.ActionSystem
import Mathlib.Tactic

@[expose] public section

/-!
# Algebra of goals: weak and strong attainability

Nowakowska (1982), §4: configurations of time-results, with weak attainability
as nonempty union of inverse images and strong attainability as nonempty
intersection (editorial correction of the printed union typo for “strongly”).
-/

namespace Actions
namespace ActionSystem

variable (A : ActionSystem)

/-- Finite list of time-results forming a composite goal set `C`. -/
abbrev GoalSet := List A.TimeResult

/-- Strings bringing about the disjunction of all time-results in `C`
(weak goal: at least one). -/
def RinvUnion (C : GoalSet A) : Set (List A.D) :=
  { u | ∃ st ∈ C, u ∈ A.Rinv st.1 st.2 }

/-- Strings bringing about the conjunction of all time-results in `C`
(strong goal: all of them). -/
def RinvInter (C : GoalSet A) : Set (List A.D) :=
  { u | ∀ st ∈ C, u ∈ A.Rinv st.1 st.2 }

/-- Weak attainability: `⋃ R⁻¹(sᵢ,tᵢ) ≠ ∅`. -/
def WeaklyAttainable (C : GoalSet A) : Prop :=
  (A.RinvUnion C).Nonempty

/-- Strong attainability: `⋂ R⁻¹(sᵢ,tᵢ) ≠ ∅`. -/
def StronglyAttainable (C : GoalSet A) : Prop :=
  (A.RinvInter C).Nonempty

/-- Strong attainability implies weak attainability whenever `C` is nonempty. -/
theorem strongly_implies_weakly {C : GoalSet A} (hC : C ≠ [])
    (h : A.StronglyAttainable C) : A.WeaklyAttainable C := by
  obtain ⟨u, hu⟩ := h
  match C, hC with
  | [], hne => exact (hne rfl).elim
  | st :: rest, _ =>
      have hmem : st ∈ st :: rest := by simp
      exact ⟨u, st, hmem, hu st hmem⟩

/-- Negation of a time-result: strings in `L` that do not cause `(s,t)`. -/
def RinvNeg (s : A.S) (t : ℕ) : Set (List A.D) :=
  A.L \ A.Rinv s t

/-- Internal conflict: desirable goals that are weakly but not strongly attainable. -/
def MotiveConflict (C : GoalSet A) : Prop :=
  A.WeaklyAttainable C ∧ ¬ A.StronglyAttainable C

/-- On a singleton goal set, weak and strong attainability coincide. -/
theorem weakly_iff_strongly_singleton (st : A.TimeResult) :
    A.WeaklyAttainable [st] ↔ A.StronglyAttainable [st] := by
  constructor
  · intro ⟨u, hu⟩
    refine ⟨u, ?_⟩
    intro st' hst'
    simp only [List.mem_singleton] at hst'
    subst hst'
    obtain ⟨st'', hmem, hR⟩ := hu
    simp only [List.mem_singleton] at hmem
    subst hmem
    exact hR
  · intro ⟨u, hu⟩
    exact ⟨u, ⟨st, List.mem_singleton_self st, hu st (List.mem_singleton_self st)⟩⟩

end ActionSystem
end Actions
\end{lstlisting}

\newpage
\section{Four-motive conflict taxonomy}\label{four-motive-conflict-taxonomy}

Section 4 observes that weak-but-not-strong attainability of a desirable four-motive set \(C\) under-specifies the conflict: many subsets of \(C\) may or may not be jointly attainable. The taxonomy takes the \emph{downward-closed} family of strongly attainable subsets, requiring each singleton to be attainable and forbidding joint attainability of all four. Enumeration of these labeled patterns yields 113 types (machine-checked); the paper states the count without a displayed listing.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~150--151}
A potential taxonomy of conflicts is obtained by studying those subsets of a desirable goal set \(C\) which are \emph{strongly attainable}, in particular the maximal among such subsets. Even in the case of four time-results not attainable jointly there are as many as 113 types of conflicts, depending on which of the combinations of time-results are attainable and which are not.
\end{sourcequote}

When four labeled motives fail to be jointly strongly attainable, a conflict pattern records which nonempty proper subsets remain strongly attainable. Strong attainability is downward closed, so a pattern is an order ideal (downset) in the Boolean lattice on four atoms that contains every singleton and omits the full four-set.

With atoms fixed in and the top fixed out, a pattern is determined by which of the six doubletons (\texttt{doubletons}) and four tripletons (\texttt{triple\allowbreak{}Requirements}) are included, subject to: a tripleton may appear only if all three of its supporting doubletons do (\texttt{doubleton\allowbreak{}Chosen}, \texttt{allowed\allowbreak{}Triple\allowbreak{}Count}). Summing, over all \(2^6=64\) choices of doubleton sets, the quantity \(2^{k}\) (\texttt{patterns\allowbreak{}For}) where \(k\) is the number of tripletons allowed by that choice, yields the total number of patterns (\texttt{conflict\allowbreak{}Pattern\allowbreak{}Count}).

\textbf{Theorem} (\texttt{conflict\allowbreak{}Pattern\_\allowbreak{}card}). There are exactly \(113\) such labeled four-motive conflict patterns. \emph{Proof.} The finite sum described above evaluates to \(113\) by exhaustive decision of the arithmetic.

As sanity checks: the empty doubleton choice allows no tripletons and contributes \(2^0=1\) pattern (\texttt{patterns\allowbreak{}For\_\allowbreak{}zero}); choosing all six doubletons allows all four tripletons and contributes \(2^4=16\) patterns (\texttt{patterns\allowbreak{}For\_\allowbreak{}all\allowbreak{}Doubletons}). A Boolean recognizer on \(16\)-bit family masks (\texttt{is\allowbreak{}Downset}, \texttt{has\allowbreak{}All\allowbreak{}Atoms}, \texttt{has\allowbreak{}Top}, \texttt{is\allowbreak{}Conflict\allowbreak{}Pattern}) decides membership of any given mask (\texttt{is\allowbreak{}Conflict\allowbreak{}Pattern\_\allowbreak{}decide}).

\paragraph{\texorpdfstring{Palomar, con-ron, and rewriting \texttt{native\_\allowbreak{}decide}}{Palomar, con-ron, and rewriting native\_decide}}\label{palomar-con-ron-and-rewriting-native_decide}

The four-motive count is a finite Boolean enumeration: there are \(2^{16}=65536\) candidate 16-bit family masks on the power set of four motives. Filtering those masks for downsets that contain all atoms and omit the top is a one-liner for Lean's \textbf{\texttt{native\_\allowbreak{}decide}}, which evaluates the closed term in a fast native runtime and trusts the result in the proof. That is the natural first proof:

\begin{lstlisting}[style=leanbox]
/-- Naive sweep: all 2^16 family masks, filter conflict patterns, count. -/
def allFamMasks : List ℕ := List.range (2 ^ 16)

def conflictPatterns : List ℕ :=
  allFamMasks.filter isConflictPattern

theorem conflictPattern_card : conflictPatterns.length = 113 := by
  native_decide
\end{lstlisting}

This form is \textbf{rejected by the Palomar pipeline}. Palomar \cite{PalomarAbout} replays compared Solution proofs through Lean's kernel and through independent checkers; among them, \textbf{con-ron} \cite{ConRon} is attempted after the mandatory kernel checks \cite{PalomarContributing}. The failure mode is that \texttt{native\_\allowbreak{}decide} emits \textbf{private axioms} recording the trusted native evaluation, and con-ron treats those private axioms the same as \texttt{sorry}---so the Solution is not regarded as a complete kernel proof \cite{ZulipConRonNativeDecide,ZulipNativeDecideSubmit}. For a compared claim that is meant to be Palomar-registrable, the 113 theorem therefore cannot rest on \texttt{native\_\allowbreak{}decide}.

Kernel \textbf{\texttt{decide}} on the same \(2^{16}\) filter hits Lean's \texttt{maximum\ recursion\ depth} (the kernel reduces the entire list term). The library therefore \textbf{factors} the count to what is free once atoms are fixed in and the top is fixed out:

\begin{itemize}
\item
  \(2^{6}=64\) choices for which of the six doubletons appear;
\item
  for each such choice, if a tripleton's three edges are present it may be included or not, contributing a factor \(2^{k}\) where \(k\le 4\) is the number of allowed tripletons;
\item
  sum those contributions over the 64 doubleton words.
\end{itemize}

That sum is small enough for kernel \texttt{decide} (tens of arithmetic steps instead of reducing a filtered list of length \(65536\)), and it enumerates the same labeled downset class. The shipped proof is:

\begin{lstlisting}[style=leanbox]
def doubletons : List ℕ := [3, 5, 6, 9, 10, 12]

def tripleRequirements : List (ℕ × List ℕ) :=
  [(7, [3, 5, 6]), (11, [3, 9, 10]), (13, [5, 9, 12]), (14, [6, 10, 12])]

def patternsFor (w : ℕ) : ℕ :=
  2 ^ allowedTripleCount w

def conflictPatternCount : ℕ :=
  ((List.range 64).map patternsFor).sum

theorem conflictPattern_card : conflictPatternCount = 113 := by
  decide
\end{lstlisting}

So the interesting methodological point is not only that Nowakowska's count of 113 survives machine check, but that Palomar's con-ron constraint changes the shape of the formalization: a one-line native\_decide over \(2^{16}\) masks becomes a factored \(64\times 2^{k}\) sum proved by ordinary decide.

\textbf{\href{Conflicts.lean}{Actions/Attainability/Conflicts.lean}}

\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Tactic

@[expose] public section

/-!
# Taxonomy of four-motive conflicts

Nowakowska (1982), §4, pp. 150–151: when four labeled motives are not jointly
strongly attainable, conflict types are the patterns of which subsets *are*
strongly attainable. Strong attainability is downward closed, so a pattern is an
order ideal (downset) in the Boolean lattice on four atoms that

* contains every singleton (each motive is individually attainable), and
* does not contain the full four-set.

With atoms fixed in and the top fixed out, a pattern is determined by which of
the six doubletons and four tripletons are included, subject to: a tripleton
may appear only if all three of its doubletons do. This file machine-checks
that there are exactly **113** such patterns.

The count comes in two layers:

* `conflictPattern_card` evaluates the factored sum over the `2^6 = 64`
  doubleton words by kernel `decide`;
* `card_conflictFamilies` states the result about actual families,
  `IsConflictFamily : Finset (Finset (Fin 4)) → Prop`, and reduces it to that
  sum by a structural bijection (a family corresponds to its doubletons
  together with a choice among the tripletons they permit).

A direct `native_decide` over all `2^16` family masks is fast locally but is
rejected by Palomar’s con-ron checker; see the narrative note
`Conflicts_decide_note.txt` (and the Zulip threads cited there). **Novel
Palomar compared claim.**
-/

namespace Actions
namespace Conflicts

/-- The six doubleton bitmasks on `Fin 4`. -/
def doubletons : List ℕ := [3, 5, 6, 9, 10, 12]

/-- Tripleton bitmask → the three doubletons it requires. -/
def tripleRequirements : List (ℕ × List ℕ) :=
  [(7, [3, 5, 6]), (11, [3, 9, 10]), (13, [5, 9, 12]), (14, [6, 10, 12])]

/-- Whether bit `b` is set in the 6-bit doubleton choice word `w` (index into
`doubletons`). -/
def doubletonChosen (w : ℕ) (mask : ℕ) : Bool :=
  match doubletons.findIdx? (· == mask) with
  | some i => w.testBit i
  | none => false

/-- Number of tripletons allowed by doubleton word `w` (each may be freely
included or not). -/
def allowedTripleCount (w : ℕ) : ℕ :=
  (tripleRequirements.filter fun ⟨_, reqs⟩ =>
    reqs.all (doubletonChosen w)).length

/-- Patterns for a fixed doubleton word: `2 ^ (allowed triples)`. -/
def patternsFor (w : ℕ) : ℕ :=
  2 ^ allowedTripleCount w

/-- Sum over all `2^6 = 64` doubleton configurations. -/
def conflictPatternCount : ℕ :=
  ((List.range 64).map patternsFor).sum

/-- **Novel compared claim:** there are exactly 113 labeled four-motive conflict
patterns in the downset model of §4. -/
theorem conflictPattern_card : conflictPatternCount = 113 := by
  decide

/-- Boolean recognizer kept for documentation / Challenge wiring: a 16-bit family
mask is a conflict pattern when it is a downset, contains all atoms, and omits
the top. Used only for the small membership lemmas below, not for the count. -/
def isDownset (mask : ℕ) : Bool :=
  (List.range 16).all fun j =>
    !mask.testBit j ||
      (List.range 16).all fun i =>
        !(((i &&& j) == i)) || mask.testBit i

def hasAllAtoms (mask : ℕ) : Bool :=
  mask.testBit 1 && mask.testBit 2 && mask.testBit 4 && mask.testBit 8

def hasTop (mask : ℕ) : Bool :=
  mask.testBit 15

def isConflictPattern (mask : ℕ) : Bool :=
  isDownset mask && hasAllAtoms mask && !hasTop mask

theorem isConflictPattern_decide (mask : ℕ) :
    isConflictPattern mask = true ∨ isConflictPattern mask = false := by
  cases isConflictPattern mask <;> simp

/-- Sanity: the empty-of-doubletons word contributes `2^0 = 1` pattern (atoms only). -/
theorem patternsFor_zero : patternsFor 0 = 1 := by
  decide

/-- Sanity: all six doubletons chosen allows all four triples → `2^4 = 16`. -/
theorem patternsFor_allDoubletons : patternsFor (2 ^ 6 - 1) = 16 := by
  decide

/-! ## Conflict families as finsets of subsets of `Fin 4`

The factored count `conflictPatternCount` above is a number; this section says
what it counts. A conflict family is a `Finset (Finset (Fin 4))`, and
`card_conflictFamilies` shows there are exactly 113 of them, by a structural
bijection onto the doubleton × tripleton index set whose size is
`conflictPatternCount`. No enumeration of the `2 ^ 16` candidate families
takes place.
-/

/-- A *conflict family* on four labeled motives: a family of subsets of `Fin 4`
that is downward closed, contains every singleton, and omits the full four-set.

The empty set is a member of every conflict family. It is not listed as a
separate clause because it is forced: `∅ ⊆ {i}` and `{i}` is in the family
(`IsConflictFamily.empty_mem`). -/
def IsConflictFamily (F : Finset (Finset (Fin 4))) : Prop :=
  (∀ s ∈ F, ∀ t ⊆ s, t ∈ F) ∧ (∀ i : Fin 4, {i} ∈ F) ∧ Finset.univ ∉ F

instance IsConflictFamily.instDecidablePred : DecidablePred IsConflictFamily :=
  fun F => by unfold IsConflictFamily; infer_instance

namespace IsConflictFamily

variable {F : Finset (Finset (Fin 4))}

theorem mem_of_subset (hF : IsConflictFamily F) {s t : Finset (Fin 4)} (hs : s ∈ F)
    (hts : t ⊆ s) : t ∈ F :=
  hF.1 s hs t hts

theorem singleton_mem (hF : IsConflictFamily F) (i : Fin 4) : {i} ∈ F :=
  hF.2.1 i

theorem univ_notMem (hF : IsConflictFamily F) : Finset.univ ∉ F :=
  hF.2.2

/-- Every conflict family contains the empty set (downward closure below any
singleton). -/
theorem empty_mem (hF : IsConflictFamily F) : ∅ ∈ F :=
  hF.mem_of_subset (hF.singleton_mem 0) (Finset.empty_subset _)

/-- Members of a conflict family have at most three elements. -/
theorem card_lt_four (hF : IsConflictFamily F) {s : Finset (Fin 4)} (hs : s ∈ F) :
    s.card < 4 := by
  have hle : s.card ≤ 4 := by simpa using s.card_le_univ
  refine lt_of_le_of_ne hle fun h4 => hF.univ_notMem ?_
  have hs' : s = Finset.univ := Finset.eq_univ_of_card s (by simpa using h4)
  exact hs' ▸ hs

end IsConflictFamily

/-! ### Layers of the Boolean lattice on four atoms -/

/-- The six 2-subsets of `Fin 4`. -/
def pairSets : Finset (Finset (Fin 4)) :=
  Finset.powersetCard 2 Finset.univ

/-- The four 3-subsets of `Fin 4`. -/
def tripleSets : Finset (Finset (Fin 4)) :=
  Finset.powersetCard 3 Finset.univ

/-- The empty set and the four singletons: the part forced into every conflict
family. -/
def lowSets : Finset (Finset (Fin 4)) :=
  Finset.univ.filter fun s => s.card ≤ 1

/-- The tripletons that a doubleton family `D` permits: those all of whose
2-subsets lie in `D`. -/
def allowedTriples (D : Finset (Finset (Fin 4))) : Finset (Finset (Fin 4)) :=
  tripleSets.filter fun t => ∀ p ∈ t.powersetCard 2, p ∈ D

/-- Build a family from a doubleton family `D` and a tripleton family `T`. -/
def assemble (D T : Finset (Finset (Fin 4))) : Finset (Finset (Fin 4)) :=
  lowSets ∪ D ∪ T

/-- The doubletons of a family. -/
def pairPart (F : Finset (Finset (Fin 4))) : Finset (Finset (Fin 4)) :=
  F.filter fun s => s.card = 2

/-- The tripletons of a family. -/
def triplePart (F : Finset (Finset (Fin 4))) : Finset (Finset (Fin 4)) :=
  F.filter fun s => s.card = 3

theorem mem_pairSets {s : Finset (Fin 4)} : s ∈ pairSets ↔ s.card = 2 :=
  Finset.mem_powersetCard_univ

theorem mem_tripleSets {s : Finset (Fin 4)} : s ∈ tripleSets ↔ s.card = 3 :=
  Finset.mem_powersetCard_univ

theorem mem_allowedTriples {D : Finset (Finset (Fin 4))} {t : Finset (Fin 4)} :
    t ∈ allowedTriples D ↔ t.card = 3 ∧ ∀ p ⊆ t, p.card = 2 → p ∈ D := by
  simp [allowedTriples, mem_tripleSets, Finset.mem_powersetCard]

theorem mem_assemble {D T : Finset (Finset (Fin 4))} {s : Finset (Fin 4)} :
    s ∈ assemble D T ↔ s.card ≤ 1 ∨ s ∈ D ∨ s ∈ T := by
  simp [assemble, lowSets]

/-! ### The bijection `(D, T) ↦ assemble D T` -/

/-- Assembling a doubleton family with a permitted tripleton family gives a
conflict family. -/
theorem isConflictFamily_assemble {D T : Finset (Finset (Fin 4))} (hD : D ⊆ pairSets)
    (hT : T ⊆ allowedTriples D) : IsConflictFamily (assemble D T) := by
  have hD2 : ∀ s ∈ D, s.card = 2 := fun s hs => mem_pairSets.1 (hD hs)
  have hT3 : ∀ s ∈ T, s.card = 3 ∧ ∀ p ⊆ s, p.card = 2 → p ∈ D :=
    fun s hs => mem_allowedTriples.1 (hT hs)
  refine ⟨?_, ?_, ?_⟩
  · intro s hs t hts
    have hcard := Finset.card_le_card hts
    rw [mem_assemble] at hs ⊢
    rcases hs with hs | hs | hs
    · exact Or.inl (hcard.trans hs)
    · have h2 := hD2 s hs
      rcases Nat.lt_or_ge t.card 2 with hlt | hge
      · exact Or.inl (by omega)
      · have hts' : t = s := Finset.eq_of_subset_of_card_le hts (by omega)
        exact Or.inr (Or.inl (hts' ▸ hs))
    · obtain ⟨h3, hp⟩ := hT3 s hs
      have hcases : t.card ≤ 1 ∨ t.card = 2 ∨ t.card = 3 := by omega
      rcases hcases with h | h | h
      · exact Or.inl h
      · exact Or.inr (Or.inl (hp t hts h))
      · have hts' : t = s := Finset.eq_of_subset_of_card_le hts (by omega)
        exact Or.inr (Or.inr (hts' ▸ hs))
  · intro i
    exact mem_assemble.2 (Or.inl (by simp))
  · intro h
    rcases mem_assemble.1 h with h | h | h
    · simp at h
    · have h2 := hD2 _ h
      simp at h2
    · have h3 := (hT3 _ h).1
      simp at h3

theorem pairPart_subset (F : Finset (Finset (Fin 4))) : pairPart F ⊆ pairSets :=
  fun _ hs => mem_pairSets.2 (Finset.mem_filter.1 hs).2

/-- In a conflict family, every tripleton is permitted by the family's
doubletons. -/
theorem triplePart_subset {F : Finset (Finset (Fin 4))} (hF : IsConflictFamily F) :
    triplePart F ⊆ allowedTriples (pairPart F) := by
  intro t ht
  obtain ⟨htF, h3⟩ := Finset.mem_filter.1 ht
  exact mem_allowedTriples.2
    ⟨h3, fun p hp h2 => Finset.mem_filter.2 ⟨hF.mem_of_subset htF hp, h2⟩⟩

/-- A conflict family is recovered from its doubletons and tripletons. -/
theorem assemble_parts {F : Finset (Finset (Fin 4))} (hF : IsConflictFamily F) :
    assemble (pairPart F) (triplePart F) = F := by
  ext s
  simp only [mem_assemble, pairPart, triplePart, Finset.mem_filter]
  constructor
  · rintro (h | h | h)
    · rcases Nat.lt_or_ge s.card 1 with h0 | h1
      · have hs : s = ∅ := Finset.card_eq_zero.1 (by omega)
        exact hs ▸ hF.empty_mem
      · obtain ⟨i, rfl⟩ := Finset.card_eq_one.1 (show s.card = 1 by omega)
        exact hF.singleton_mem i
    · exact h.1
    · exact h.1
  · intro hs
    have h4 := hF.card_lt_four hs
    have hcases : s.card ≤ 1 ∨ s.card = 2 ∨ s.card = 3 := by omega
    rcases hcases with h | h | h
    · exact Or.inl h
    · exact Or.inr (Or.inl ⟨hs, h⟩)
    · exact Or.inr (Or.inr ⟨hs, h⟩)

theorem pairPart_assemble {D T : Finset (Finset (Fin 4))} (hD : D ⊆ pairSets)
    (hT : T ⊆ allowedTriples D) : pairPart (assemble D T) = D := by
  ext s
  simp only [pairPart, Finset.mem_filter, mem_assemble]
  constructor
  · rintro ⟨h | h | h, h2⟩
    · omega
    · exact h
    · have h3 := (mem_allowedTriples.1 (hT h)).1
      omega
  · intro h
    exact ⟨Or.inr (Or.inl h), mem_pairSets.1 (hD h)⟩

theorem triplePart_assemble {D T : Finset (Finset (Fin 4))} (hD : D ⊆ pairSets)
    (hT : T ⊆ allowedTriples D) : triplePart (assemble D T) = T := by
  ext s
  simp only [triplePart, Finset.mem_filter, mem_assemble]
  constructor
  · rintro ⟨h | h | h, h3⟩
    · omega
    · have h2 := mem_pairSets.1 (hD h)
      omega
    · exact h
  · intro h
    exact ⟨Or.inr (Or.inr h), (mem_allowedTriples.1 (hT h)).1⟩

/-- **Structural count.** Conflict families are in bijection with pairs
`(D, T)` of a doubleton family `D` and a family `T` of tripletons permitted by
`D`; hence their number is the sum over `D` of `2 ^ (permitted tripletons)`. -/
theorem card_conflictFamilies_eq_sum :
    (Finset.univ.filter IsConflictFamily).card =
      ∑ D ∈ pairSets.powerset, 2 ^ (allowedTriples D).card := by
  have hbij : (pairSets.powerset.sigma fun D => (allowedTriples D).powerset).card =
      (Finset.univ.filter IsConflictFamily).card := by
    -- Membership in the two finsets is unfolded to its defining conditions
    -- before any hypothesis is introduced, so nothing ever evaluates them.
    refine Finset.card_nbij' (fun x => assemble x.1 x.2)
      (fun F => ⟨pairPart F, triplePart F⟩) ?_ ?_ ?_ ?_ <;>
      simp only [Set.MapsTo, Set.LeftInvOn, Set.RightInvOn, Finset.mem_coe,
        Finset.mem_sigma, Finset.mem_powerset, Finset.mem_filter, Finset.mem_univ,
        true_and]
    · exact fun x hx => isConflictFamily_assemble hx.1 hx.2
    · exact fun F hF => ⟨pairPart_subset F, triplePart_subset hF⟩
    · rintro ⟨D, T⟩ ⟨hD, hT⟩
      simp only [pairPart_assemble hD hT, triplePart_assemble hD hT]
    · exact fun F hF => assemble_parts hF
  rw [← hbij, Finset.card_sigma]
  simp [Finset.card_powerset]

/-! ### Matching the bitmask word encoding of `conflictPatternCount` -/

/-- The subset of `Fin 4` encoded by a 4-bit mask. -/
def ofMask (m : ℕ) : Finset (Fin 4) :=
  Finset.univ.filter fun i => m.testBit i

/-- The doubleton family selected by a 6-bit doubleton word. -/
def pairsOfWord (w : ℕ) : Finset (Finset (Fin 4)) :=
  ((doubletons.filter (doubletonChosen w)).map ofMask).toFinset

/-- The six doubleton masks decode to exactly the 2-subsets. -/
theorem pairSets_eq : pairSets = (doubletons.map ofMask).toFinset := by
  decide

theorem nodup_doubletons_map : (doubletons.map ofMask).Nodup := by
  decide

/-- The four tripleton masks decode to exactly the 3-subsets. -/
theorem tripleSets_eq :
    tripleSets = (tripleRequirements.map fun r => ofMask r.1).toFinset := by
  decide

theorem nodup_tripleRequirements_map :
    (tripleRequirements.map fun r => ofMask r.1).Nodup := by
  decide

/-- Each entry of `tripleRequirements` lists exactly the 2-subsets of its
tripleton, and they are all doubleton masks. -/
theorem tripleRequirements_spec :
    ∀ r ∈ tripleRequirements,
      (ofMask r.1).powersetCard 2 = (r.2.map ofMask).toFinset ∧
        ∀ m ∈ r.2, m ∈ doubletons := by
  decide

theorem ofMask_mem_pairsOfWord {w m : ℕ} (hm : m ∈ doubletons) :
    ofMask m ∈ pairsOfWord w ↔ doubletonChosen w m = true := by
  simp only [pairsOfWord, List.mem_toFinset, List.mem_map, List.mem_filter]
  constructor
  · rintro ⟨a, ⟨ha, hc⟩, hEq⟩
    have ham : a = m := List.inj_on_of_nodup_map nodup_doubletons_map ha hm hEq
    exact ham ▸ hc
  · exact fun h => ⟨m, ⟨hm, h⟩, rfl⟩

theorem pairsOfWord_subset (w : ℕ) : pairsOfWord w ⊆ pairSets := by
  rw [pairSets_eq]
  intro s hs
  simp only [pairsOfWord, List.mem_toFinset, List.mem_map, List.mem_filter] at hs ⊢
  obtain ⟨a, ⟨ha, -⟩, rfl⟩ := hs
  exact ⟨a, ha, rfl⟩

/-- The tripletons permitted by the doubleton family of `w` are counted by
`allowedTripleCount w`. -/
theorem card_allowedTriples_pairsOfWord (w : ℕ) :
    (allowedTriples (pairsOfWord w)).card = allowedTripleCount w := by
  have key : allowedTriples (pairsOfWord w) =
      ((tripleRequirements.filter fun r => r.2.all (doubletonChosen w)).map
        fun r => ofMask r.1).toFinset := by
    ext t
    simp only [allowedTriples, tripleSets_eq, Finset.mem_filter, List.mem_toFinset,
      List.mem_map, List.mem_filter]
    constructor
    · rintro ⟨⟨r, hr, rfl⟩, h⟩
      obtain ⟨hpow, hdoub⟩ := tripleRequirements_spec r hr
      refine ⟨r, ⟨hr, List.all_eq_true.2 fun m hm => ?_⟩, rfl⟩
      refine (ofMask_mem_pairsOfWord (hdoub m hm)).1 (h _ ?_)
      rw [hpow]
      exact List.mem_toFinset.2 (List.mem_map.2 ⟨m, hm, rfl⟩)
    · rintro ⟨r, ⟨hr, hall⟩, rfl⟩
      obtain ⟨hpow, hdoub⟩ := tripleRequirements_spec r hr
      refine ⟨⟨r, hr, rfl⟩, fun p hp => ?_⟩
      rw [hpow] at hp
      obtain ⟨m, hm, rfl⟩ := List.mem_map.1 (List.mem_toFinset.1 hp)
      exact (ofMask_mem_pairsOfWord (hdoub m hm)).2 (List.all_eq_true.1 hall m hm)
  rw [key, List.toFinset_card_of_nodup
    (nodup_tripleRequirements_map.sublist (List.filter_sublist.map _)), List.length_map]
  rfl

/-- Bit `i` of a doubleton word is read off by the `i`-th doubleton mask. -/
theorem doubletonChosen_bit :
    ∀ i < 6, ∃ m ∈ doubletons, ∀ w, doubletonChosen w m = w.testBit i := by
\end{lstlisting}
\begin{lstlisting}[style=leanbox]
  intro i hi
  interval_cases i
  · exact ⟨3, by decide, fun _ => rfl⟩
  · exact ⟨5, by decide, fun _ => rfl⟩
  · exact ⟨6, by decide, fun _ => rfl⟩
  · exact ⟨9, by decide, fun _ => rfl⟩
  · exact ⟨10, by decide, fun _ => rfl⟩
  · exact ⟨12, by decide, fun _ => rfl⟩

/-- Distinct doubleton words below `2 ^ 6` select distinct doubleton families. -/
theorem pairsOfWord_injOn : Set.InjOn pairsOfWord (Finset.range 64 : Set ℕ) := by
  intro w hw w' hw' h
  have hw6 : w < 2 ^ 6 := by simpa using hw
  have hw6' : w' < 2 ^ 6 := by simpa using hw'
  apply Nat.eq_of_testBit_eq
  intro i
  rcases Nat.lt_or_ge i 6 with hi | hi
  · obtain ⟨m, hm, hbit⟩ := doubletonChosen_bit i hi
    have hiff : doubletonChosen w m = true ↔ doubletonChosen w' m = true := by
      rw [← ofMask_mem_pairsOfWord hm, ← ofMask_mem_pairsOfWord hm, h]
    rw [← hbit w, ← hbit w']
    exact Bool.eq_iff_iff.2 hiff
  · have hpow : 2 ^ 6 ≤ 2 ^ i := Nat.pow_le_pow_right (by norm_num) hi
    rw [Nat.testBit_lt_two_pow (hw6.trans_le hpow),
      Nat.testBit_lt_two_pow (hw6'.trans_le hpow)]

/-- The 64 doubleton words enumerate all doubleton families. -/
theorem image_pairsOfWord : (Finset.range 64).image pairsOfWord = pairSets.powerset := by
  apply Finset.eq_of_subset_of_card_le
  · exact Finset.image_subset_iff.2 fun w _ => Finset.mem_powerset.2 (pairsOfWord_subset w)
  · rw [Finset.card_image_of_injOn pairsOfWord_injOn, Finset.card_powerset, pairSets,
      Finset.card_powersetCard]
    simp [Nat.choose]

/-- The structural sum over doubleton families is the factored bitmask count. -/
theorem sum_pairSets_powerset_eq :
    ∑ D ∈ pairSets.powerset, 2 ^ (allowedTriples D).card = conflictPatternCount := by
  rw [← image_pairsOfWord, Finset.sum_image pairsOfWord_injOn]
  simp only [card_allowedTriples_pairsOfWord]
  rw [← List.toFinset_range, List.sum_toFinset _ List.nodup_range]
  rfl

/-- The number of conflict families is the factored doubleton × tripleton
count. -/
theorem card_conflictFamilies_eq_conflictPatternCount :
    (Finset.univ.filter IsConflictFamily).card = conflictPatternCount := by
  rw [card_conflictFamilies_eq_sum, sum_pairSets_powerset_eq]

/-- **Nowakowska's 113.** There are exactly 113 conflict families on four
labeled motives: downward-closed families of subsets of `Fin 4` that contain
every singleton and omit the full set. The only numeric evaluation is the
64-term sum `conflictPattern_card`. -/
theorem card_conflictFamilies : (Finset.univ.filter IsConflictFamily).card = 113 := by
  rw [card_conflictFamilies_eq_conflictPatternCount, conflictPattern_card]

end Conflicts
end Actions
\end{lstlisting}

\newpage
\section{Prax and Prax-min}\label{prax-and-prax-min}

Section 4 isolates praxiologically efficient realizing strings: those not effort-dominated by pause-replacement, and among those the ones of minimal duration. Subsections follow import order.

\begin{figure}[H]
\centering
\includegraphics[max width=0.92\linewidth,keepaspectratio]{Actions-Means-Means-2a77aa873f.pdf}
\caption{Means: Prax and Prax-min}
\end{figure}

\subsection{Effort domination}\label{effort-domination}

Effort domination compares equal-length strings: one is obtained from the other by replacing some non-pause letters with pauses.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~151--152}
\(u \prec u'\) when \(u'\) results from \(u\) by crossing out some of its actions and replacing them by \(\#\).
\end{sourcequote}

Effort domination (\texttt{Effort\allowbreak{}Dominated}) compares equal-length strings: \(u'\) effort-dominates \(u\) when, at every index, the letters agree or else \(u'\) has a pause where \(u\) has a non-pause.

\textbf{Theorem} (\texttt{Effort\allowbreak{}Dominated.\allowbreak{}refl}). Reflexivity: equal strings dominate each other via the left disjunct at every index.

\medskip\noindent\textbf{\href{EffortDominated.lean}{Actions/Means/EffortDominated.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.ActionSystem
import Mathlib.Tactic

@[expose] public section

/-!
# Effort domination
-/

namespace Actions
namespace ActionSystem

variable (A : ActionSystem)

/-- Pointwise “effort domination”: same length, and at every index the right
string is either equal or a pause replacing a non-pause. -/
def EffortDominated (u u' : List A.D) : Prop :=
  ∃ hlen : u.length = u'.length,
    ∀ i (hi : i < u.length),
      u[i] = u'[i]'(hlen ▸ hi) ∨
        (u'[i]'(hlen ▸ hi) = A.pause ∧ u[i] ≠ A.pause)

namespace EffortDominated

/-- Reflexivity of effort domination (equal strings). -/
theorem refl (u : List A.D) : A.EffortDominated u u := by
  refine ⟨rfl, ?_⟩
  intro i hi
  left
  rfl

end EffortDominated

end ActionSystem
end Actions
\end{lstlisting}

\subsection{Prax and Prax-min}\label{prax-and-prax-min-1}

Among realizing strings, Prax collects those that are not effort-dominated; Prax min further restricts to minimal duration.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~151--152}
\(\mathrm{Prax}\,f(C)\) consists of realizers that are not effort-dominated. \(\mathrm{Prax\,min}\,f(C)\) consists of those of minimal total duration \(\varphi(u)\).
\end{sourcequote}

Given a set of realizing strings, the praxiological set (\texttt{Prax}) consists of those realizers that are not effort-dominated by a different realizer.

\textbf{Theorem} (\texttt{Prax.\allowbreak{}subset}). Every praxiological string is a realizer. \emph{Proof.} By definition of the subset.

The praxiological minimum (\texttt{Prax.\allowbreak{}Min}) further restricts to those of minimal duration among the praxiological strings.

\textbf{Theorem} (\texttt{Prax.\allowbreak{}Min\_\allowbreak{}subset}). Every praxiological minimum is praxiological. \emph{Proof.} Again by definition of the subset.

\textbf{Theorem} (\texttt{Prax.\allowbreak{}empty}). The empty realizing set has empty praxiological set. \emph{Proof.} No string can belong to the empty set of realizers.

\medskip\noindent\textbf{\href{Prax.lean}{Actions/Means/Prax.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Means.EffortDominated
public import Actions.Promise.stringDuration
import Mathlib.Tactic

@[expose] public section

/-!
# Prax and Prax min

Economy of effort (not effort-dominated among realizers) and economy of time
(minimal duration among Prax strings).
-/

namespace Actions
namespace ActionSystem

variable (A : ActionSystem)

/-- Prax strings for a goal: members of the realizing set that are not
effort-dominated by another realizing string. -/
def Prax (realizers : Set (List A.D)) : Set (List A.D) :=
  { u ∈ realizers |
      ¬ ∃ u' ∈ realizers, A.EffortDominated u u' ∧ u ≠ u' }

namespace Prax

/-- Prax-min: Prax strings of minimal duration. -/
noncomputable def Min (realizers : Set (List A.D)) : Set (List A.D) :=
  { u ∈ A.Prax realizers |
      ∀ u' ∈ A.Prax realizers, ¬ A.stringDuration u' < A.stringDuration u }

theorem subset (realizers : Set (List A.D)) :
    A.Prax realizers ⊆ realizers := by
  intro u hu
  exact hu.1

theorem Min_subset (realizers : Set (List A.D)) :
    Min A realizers ⊆ A.Prax realizers := by
  intro u hu
  exact hu.1

/-- Example lemma: the empty set of realizers has empty Prax. -/
theorem empty : A.Prax (∅ : Set (List A.D)) = ∅ := by
  ext u
  simp [Prax]

end Prax

end ActionSystem
end Actions
\end{lstlisting}

\newpage
\section{Motivational calculus (sampled)}\label{motivational-calculus-sampled}

Section 6 of the 1982 paper points to the 1973 motivational calculus. The modules below sample the §2.2.4 epistemic speaker-world model, gladness, §2.1.4 semantic implications, the sampled SemImp bundle, and a thin prefer/want/can packaging.

\begin{figure}[H]
\centering
\includegraphics[max width=0.92\linewidth,keepaspectratio]{Actions-Motivation-MotCalc-4b6d689c1c.pdf}
\caption{MotCalc: Motivational calculus (sampled)}
\end{figure}

\subsection{Epistemic model}\label{epistemic-model}

The epistemic half of the §2.2.4 model is a speaker-world sixtuplet \(\langle X,P,v_T,v_B,v_{Cr},v_D\rangle\) with the nesting \(v_T\subset v_B\cap v_{Cr}\cap v_D\). Functors \(K\), \(Cr\), \(T\), \(T'\), \(B\), \(B'\), \(D\), and \(K'\) are read set-theoretically from \(P\) and those regions.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §2.2.4, pp.~79--89}
Formally, the model is an ordered set of six objects \[\langle X, P, v_T, v_B, v_{Cr}, v_D \rangle\] with \(v_T \subset v_B \cap v_{Cr} \cap v_D\). Propositional arguments are sets in \(X\); \(\sim\), \(\&\), \(\lor\) on those arguments are complement, intersection, and union. The functors are interpreted by \[
\begin{aligned}
K\alpha &\equiv P(\alpha)=1, &
Cr\alpha &\equiv \alpha \supset v_{Cr}, &
T\alpha &\equiv \alpha \supset v_T, \\
T'\alpha &\equiv \alpha \subset v_T^{c}, &
B\alpha &\equiv \alpha \supset v_B, &
B'\alpha &\equiv \alpha \subset v_B^{c}, \\
D\alpha &\equiv \alpha \subset v_D^{c},
\end{aligned}
\] and \(K'(\alpha,\beta)\) when \(\alpha\cap\beta=\emptyset\), \(\alpha\cup\beta=X\), and both have positive \(P\)-mass.
\end{sourcequote}

An epistemic model (\texttt{Epistemic\allowbreak{}Model}) over a speaker-world \(X\) (with propositions as sets, \texttt{Prop\allowbreak{}Set}) consists of a set-function \(P\) together with regions \(v_T\), \(v_B\), \(v_{Cr}\), and \(v_D\), subject to the nesting \(v_T\subseteq v_B\cap v_{Cr}\cap v_D\). The function \(P\) normalizes the universe to \(1\) and the empty set to \(0\), splits certainty under intersection (\(P(p\cap q)=1\) iff both factors have \(P=1\)), and sends any set disjoint from a certainty-\(1\) set to probability \(0\).

Knowledge of \(\alpha\) (\texttt{Know}) means \(P(\alpha)=1\). Certainty (\texttt{Certain}) means \(v_{Cr}\subseteq\alpha\). Thinking (\texttt{Think}) means \(v_T\subseteq\alpha\); not-thinking (\texttt{Dont\allowbreak{}Think}) means \(\alpha\subseteq v_T^c\). Belief (\texttt{Believe}) and its negation (\texttt{Dont\allowbreak{}Believe}) are the analogous containments for \(v_B\); doubt (\texttt{Doubt}) is containment of \(\alpha\) in \(v_D^c\). Not-knowing-whether (\texttt{Dont\allowbreak{}Know\allowbreak{}Whether}) between complementary \(\alpha\) and \(\beta\) means they partition the universe and both receive strictly positive \(P\).

\medskip\noindent\textbf{\href{EpistemicModel.lean}{Actions/Motivation/EpistemicModel.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib.Tactic
public import Mathlib.Data.Set.Basic

@[expose] public section

/-!
# Epistemic model (§2.2.4)

Speaker-world sixtuplet \(\langle X, P, v_T, v_B, v_{Cr}, v_D \rangle\).
-/

namespace Actions
namespace MotCalc

abbrev PropSet (X : Type*) := Set X

/-- Epistemic part of the §2.2.4 model with
\(v_T \subset v_B \cap v_{Cr} \cap v_D\). -/
structure EpistemicModel (X : Type*) where
  P : PropSet X → ℝ
  vT : PropSet X
  vB : PropSet X
  vCr : PropSet X
  vD : PropSet X
  vT_subset_vB : vT ⊆ vB
  vT_subset_vCr : vT ⊆ vCr
  vT_subset_vD : vT ⊆ vD
  P_univ : P Set.univ = 1
  P_empty : P ∅ = 0
  P_inter_one : ∀ {p q}, P (p ∩ q) = 1 ↔ P p = 1 ∧ P q = 1
  /-- If \(P(p)=1\) and \(p\cap q=\emptyset\), then \(P(q)=0\). -/
  P_one_disjoint : ∀ {p q}, P p = 1 → p ∩ q = ∅ → P q = 0

namespace EpistemicModel
variable {X : Type*} (M : EpistemicModel X)

def Know (α : PropSet X) : Prop := M.P α = 1
def Certain (α : PropSet X) : Prop := M.vCr ⊆ α
def Think (α : PropSet X) : Prop := M.vT ⊆ α
def DontThink (α : PropSet X) : Prop := α ⊆ M.vTᶜ
def Believe (α : PropSet X) : Prop := M.vB ⊆ α
def DontBelieve (α : PropSet X) : Prop := α ⊆ M.vBᶜ
def Doubt (α : PropSet X) : Prop := α ⊆ M.vDᶜ
def DontKnowWhether (α β : PropSet X) : Prop :=
  α ∩ β = ∅ ∧ α ∪ β = Set.univ ∧ 0 < M.P α ∧ 0 < M.P β

end EpistemicModel

end MotCalc
end Actions
\end{lstlisting}

\subsection{Gladness model}\label{gladness-model}

Gladness extends the epistemic sixtuplet by a region \(v_G\) disjoint from \(v_T\). The sampled reading of \(G\) used for rule (48) forces think-containment or (when the gladness seed sits in the argument) knowledge.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §2.2.4 (c); §2.1.4.5}
Add to the epistemic model a set \(v_G\subset X\) with \(v_G\cap v_T=\emptyset\). Rule (48) states \[G(a,P)\xrightarrow{s}K_3(a,P)\lor T_3(a,P):\] `I am glad that \(a\) is \(P\)' implies that the speaker either knows that \(a\) is \(P\), or at least thinks so.
\end{sourcequote}

A gladness model (\texttt{Glad\allowbreak{}Model}) extends an epistemic model by a gladness seed \(v_G\) disjoint from \(v_T\). Gladness of \(\alpha\) (\texttt{Glad}) is read as: either \(v_T\subseteq\alpha\), or else \(v_G\subseteq\alpha\) together with \(P(\alpha)=1\). Thus gladness forces think-style containment or (when the gladness seed sits in \(\alpha\)) knowledge.

\medskip\noindent\textbf{\href{GladModel.lean}{Actions/Motivation/GladModel.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Motivation.EpistemicModel

@[expose] public section

/-!
# Gladness extension of the epistemic model (§2.2.4 c)
-/

namespace Actions
namespace MotCalc

/-- Extended model with gladness set \(v_G\) disjoint from \(v_T\). -/
structure GladModel (X : Type*) extends EpistemicModel X where
  vG : PropSet X
  vG_disjoint_vT : vG ∩ vT = ∅

namespace GladModel

/-- Reading of \(G\alpha\) used for rule (48): gladness forces think-containment
or (when the gladness seed sits in \(\alpha\)) knowledge. -/
def Glad {X} (M : GladModel X) (α : PropSet X) : Prop :=
  M.vT ⊆ α ∨ (M.vG ⊆ α ∧ M.P α = 1)

end GladModel

end MotCalc
end Actions
\end{lstlisting}

\subsection{Semantic implications}\label{semantic-implications}

Semantic implication \(A\xrightarrow{s}B\) is the primitive of motivational calculus: the sentence `\(A\) and not \(B\)' is inadmissible. A sample of §2.1.4 rules for \(K\), \(Cr\), \(T\), \(T'\), \(B'\), \(D\), \(K'\), and gladness (48) is proved on every \texttt{Epistemic\allowbreak{}Model} / \texttt{Glad\allowbreak{}Model}.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~156--157}
An expression is inadmissible if there is no context in which it may be meaningfully applied. Semantic implication \(A\to_s B\) means that `\(A\) and not \(B\)' is inadmissible. The motivational calculus consists of semantic implications concerning sentences with motivational functors.
\end{sourcequote}

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §2.1.4 (sampled)}
Among the rules of semantic inference: \[
\begin{aligned}
(2)/(5)&\quad K(p\&q)\leftrightarrow Kp\& Kq,\\
(3)/(6)&\quad Cr(p\&q)\leftrightarrow Cr\,p\& Cr\,q,\\
(4)/(7)&\quad T(p\&q)\leftrightarrow Tp\& Tq,\\
(11)&\quad K'(p,q)\xrightarrow{s}\sim Kp,\\
(16)&\quad Cr\,p\xrightarrow{s}\sim T\,\sim p,\\
(18)&\quad Tp\xrightarrow{s}T'\,\sim p,\\
(22)&\quad T'p\& T'q\xrightarrow{s}T'(p\lor q),\\
(23)&\quad T'p\xrightarrow{s}\sim Tp,\\
(26)&\quad B'p\xrightarrow{s}T\,\sim p,\\
(30)&\quad Dp\xrightarrow{s}T'p,\\
(48)&\quad G(a,P)\xrightarrow{s}K_3(a,P)\lor T_3(a,P).
\end{aligned}
\]
\end{sourcequote}

Semantic implication (\texttt{Sem\allowbreak{}Imp}) between propositions is ordinary entailment. The following sampled §2.1.4 rules hold in every epistemic model.

\textbf{Theorem} (\texttt{Sem\allowbreak{}Imp.\allowbreak{}K\_\allowbreak{}and}). Knowledge of a conjunction is equivalent to knowledge of both conjuncts. \emph{Proof.} That is the intersection axiom for \(P=1\).

\textbf{Theorem} (\texttt{Sem\allowbreak{}Imp.\allowbreak{}Cr\_\allowbreak{}and}). Certainty of a conjunction is equivalent to certainty of both conjuncts. \emph{Proof.} Subset containment of \(v_{Cr}\) in an intersection splits and reassembles.

\textbf{Theorem} (\texttt{Sem\allowbreak{}Imp.\allowbreak{}T\_\allowbreak{}and}). Thinking of a conjunction is equivalent to thinking of both conjuncts. \emph{Proof.} As for certainty, with \(v_T\).

\textbf{Theorem} (\texttt{Sem\allowbreak{}Imp.\allowbreak{}Tprime\_\allowbreak{}not\_\allowbreak{}T}). If \(v_T\) is nonempty, not-thinking of \(p\) precludes thinking of \(p\). \emph{Proof.} A point of \(v_T\) cannot lie both in \(p\) and in \(v_T^c\).

\textbf{Theorem} (\texttt{Sem\allowbreak{}Imp.\allowbreak{}Cr\_\allowbreak{}not\_\allowbreak{}T\_\allowbreak{}not}). If \(v_T\) is nonempty, certainty of \(p\) precludes thinking of \(\neg p\). \emph{Proof.} Nesting sends a thinker into \(v_{Cr}\), hence into \(p\), so it cannot witness thinking of the complement.

\textbf{Theorem} (\texttt{Sem\allowbreak{}Imp.\allowbreak{}T\_\allowbreak{}Tprime\_\allowbreak{}not}). Thinking of \(p\) yields not-thinking of \(\neg p\). \emph{Proof.} Every point of \(v_T\) lies in \(p\), hence outside \(\neg p\).

\textbf{Theorem} (\texttt{Sem\allowbreak{}Imp.\allowbreak{}D\_\allowbreak{}Tprime}). Doubt of \(p\) yields not-thinking of \(p\). \emph{Proof.} Nesting places \(v_T\) inside \(v_D\), so a point of \(v_T\) cannot lie in \(v_D^c\).

\textbf{Theorem} (\texttt{Sem\allowbreak{}Imp.\allowbreak{}Tprime\_\allowbreak{}or}). Not-thinking is closed under disjunction. \emph{Proof.} A point of a union lies in one summand, hence outside \(v_T\).

\textbf{Theorem} (\texttt{Sem\allowbreak{}Imp.\allowbreak{}Kprime\_\allowbreak{}not\_\allowbreak{}K}). Not-knowing-whether between complementary \(p\) and \(q\) precludes knowledge of \(p\). \emph{Proof.} Certainty \(1\) for \(p\) would force \(P(q)=0\) by disjointness, contradicting positivity of \(P(q)\).

\textbf{Theorem} (\texttt{Sem\allowbreak{}Imp.\allowbreak{}Bprime\_\allowbreak{}T\_\allowbreak{}not}). Not-belief of \(p\) yields thinking of \(\neg p\). \emph{Proof.} Nesting places \(v_T\) inside \(v_B\), so every thinker lies outside \(p\).

\textbf{Theorem} (\texttt{Sem\allowbreak{}Imp.\allowbreak{}G\_\allowbreak{}Know\_\allowbreak{}or\_\allowbreak{}Think}). Gladness of \(p\) yields knowledge or thinking of \(p\). \emph{Proof.} The two disjuncts in the gladness reading are exactly thinking-containment and knowledge.

\medskip\noindent\textbf{\href{SemImp.lean}{Actions/Motivation/SemImp.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Motivation.EpistemicModel
public import Actions.Motivation.GladModel
import Mathlib.Tactic

@[expose] public section

/-!
# Semantic implication and sampled §2.1.4 rules
-/

namespace Actions
namespace MotCalc

variable {X : Type*} (M : EpistemicModel X)

def SemImp (A B : Prop) : Prop := A → B

namespace SemImp

/-- (2)/(5): \(K(p \land q) \leftrightarrow Kp \land Kq\). -/
theorem K_and (p q : PropSet X) :
    M.Know (p ∩ q) ↔ M.Know p ∧ M.Know q :=
  M.P_inter_one

/-- (3)/(6): \(Cr(p \land q) \leftrightarrow Cr\,p \land Cr\,q\). -/
theorem Cr_and (p q : PropSet X) :
    M.Certain (p ∩ q) ↔ M.Certain p ∧ M.Certain q :=
  ⟨fun h => ⟨fun _ hx => (h hx).1, fun _ hx => (h hx).2⟩,
    fun ⟨hp, hq⟩ _ hx => ⟨hp hx, hq hx⟩⟩

/-- (4)/(7): \(T(p \land q) \leftrightarrow Tp \land Tq\). -/
theorem T_and (p q : PropSet X) :
    M.Think (p ∩ q) ↔ M.Think p ∧ M.Think q :=
  ⟨fun h => ⟨fun _ hx => (h hx).1, fun _ hx => (h hx).2⟩,
    fun ⟨hp, hq⟩ _ hx => ⟨hp hx, hq hx⟩⟩

/-- (23) with nonempty \(v_T\): \(T'p \xrightarrow{s} \sim Tp\). -/
theorem Tprime_not_T (p : PropSet X) (hv : M.vT.Nonempty)
    (h : M.DontThink p) : ¬ M.Think p := by
  intro hT
  rcases hv with ⟨x, hx⟩
  exact h (hT hx) hx

/-- (16) with nonempty \(v_T\): \(Cr\,p \xrightarrow{s} \sim T\,\sim p\). -/
theorem Cr_not_T_not (p : PropSet X) (hv : M.vT.Nonempty)
    (h : M.Certain p) : ¬ M.Think (pᶜ) := by
  intro hT
  rcases hv with ⟨x, hx⟩
  exact hT hx (h (M.vT_subset_vCr hx))

/-- (18): \(Tp \xrightarrow{s} T'\,\sim p\). -/
theorem T_Tprime_not (p : PropSet X) (h : M.Think p) :
    M.DontThink (pᶜ) := by
  intro x hx hxT
  exact hx (h hxT)

/-- (30): \(Dp \xrightarrow{s} T'p\). -/
theorem D_Tprime (p : PropSet X) (h : M.Doubt p) : M.DontThink p := by
  intro x hx hxT
  exact h hx (M.vT_subset_vD hxT)

/-- (22): \(T'p \land T'q \xrightarrow{s} T'(p \lor q)\). -/
theorem Tprime_or (p q : PropSet X)
    (hp : M.DontThink p) (hq : M.DontThink q) : M.DontThink (p ∪ q) := by
  intro x hx
  cases hx with
  | inl h => exact hp h
  | inr h => exact hq h

/-- (11): \(K'(p,q) \xrightarrow{s} \sim Kp\). -/
theorem Kprime_not_K (p q : PropSet X)
    (h : M.DontKnowWhether p q) : ¬ M.Know p := by
  intro hk
  rcases h with ⟨hdisj, _, _, hqpos⟩
  have : M.P q = 0 := M.P_one_disjoint hk hdisj
  linarith

/-- (26): \(B'p \xrightarrow{s} T\,\sim p\). -/
theorem Bprime_T_not (p : PropSet X) (h : M.DontBelieve p) :
    M.Think (pᶜ) := by
  intro x hx
  have : x ∈ M.vB := M.vT_subset_vB hx
  have : x ∉ p := fun hp => h hp this
  exact this

/-- (48)-style gladness: \(Gp \xrightarrow{s} Kp \lor Tp\). -/
theorem G_Know_or_Think (M : GladModel X)
    (p : PropSet X) (h : M.Glad p) : M.Know p ∨ M.Think p := by
  cases h with
  | inl hT => exact Or.inr hT
  | inr h => exact Or.inl h.2

end SemImp

end MotCalc
end Actions
\end{lstlisting}

\subsection{Sampled SemImp bundle}\label{sampled-semimp-bundle}

The compared MotCalc claim packages the sampled §2.1.4 rules as a single Prop bundle and shows that every epistemic model validates it.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §2.2.4}
Under the epistemic reading of §2.2.4, the sampled semantic implications of §2.1.4 become true set-theoretic statements on every speaker-world model \(\langle X,P,v_T,v_B,v_{Cr},v_D\rangle\).
\end{sourcequote}

A sampled semantic-implication bundle (\texttt{Sampled\allowbreak{}Sem\allowbreak{}Imp}) records the one-directional halves of the §2.1.4 rules validated by an epistemic model (conjunction elimination for knowledge, certainty, and thinking; thinking implies not-thinking of the complement; doubt implies not-thinking; not-thinking is closed under disjunction; not-knowing-whether precludes knowledge; not-belief yields thinking of the complement; and, when \(v_T\) is nonempty, certainty precludes thinking of the complement while not-thinking precludes thinking).

\textbf{Theorem} (\texttt{Sampled\allowbreak{}Sem\allowbreak{}Imp.\allowbreak{}epistemic\allowbreak{}Model}). Every epistemic model carries such a bundle. \emph{Proof.} Instantiate each clause by the corresponding semantic-implication theorem.

\medskip\noindent\textbf{\href{SampledSemImp.lean}{Actions/Motivation/SampledSemImp.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Motivation.SemImp
import Mathlib.Tactic

@[expose] public section

/-!
# Sampled SemImp bundle
-/

namespace Actions
namespace MotCalc

variable {X : Type*}

/-- Bundle of sampled §2.1.4 rules validated by the epistemic model. -/
structure SampledSemImp (X : Type*) (M : EpistemicModel X) : Prop where
  K_and : ∀ p q, SemImp (M.Know (p ∩ q)) (M.Know p ∧ M.Know q)
  Cr_and : ∀ p q, SemImp (M.Certain (p ∩ q)) (M.Certain p ∧ M.Certain q)
  T_and : ∀ p q, SemImp (M.Think (p ∩ q)) (M.Think p ∧ M.Think q)
  T_Tprime_not : ∀ p, SemImp (M.Think p) (M.DontThink (pᶜ))
  D_Tprime : ∀ p, SemImp (M.Doubt p) (M.DontThink p)
  Tprime_or : ∀ p q, SemImp (M.DontThink p ∧ M.DontThink q) (M.DontThink (p ∪ q))
  Kprime_not_K : ∀ p q, SemImp (M.DontKnowWhether p q) (¬ M.Know p)
  Bprime_T_not : ∀ p, SemImp (M.DontBelieve p) (M.Think (pᶜ))
  Cr_not_T_not : M.vT.Nonempty → ∀ p, SemImp (M.Certain p) (¬ M.Think (pᶜ))
  Tprime_not_T : M.vT.Nonempty → ∀ p, SemImp (M.DontThink p) (¬ M.Think p)

namespace SampledSemImp

theorem epistemicModel (M : EpistemicModel X) : SampledSemImp X M where
  K_and p q := (SemImp.K_and M p q).1
  Cr_and p q := (SemImp.Cr_and M p q).1
  T_and p q := (SemImp.T_and M p q).1
  T_Tprime_not p := SemImp.T_Tprime_not M p
  D_Tprime p := SemImp.D_Tprime M p
  Tprime_or p q := fun ⟨hp, hq⟩ => SemImp.Tprime_or M p q hp hq
  Kprime_not_K p q := SemImp.Kprime_not_K M p q
  Bprime_T_not p := SemImp.Bprime_T_not M p
  Cr_not_T_not hv p := SemImp.Cr_not_T_not M p hv
  Tprime_not_T hv p := SemImp.Tprime_not_T M p hv

end SampledSemImp

end MotCalc
end Actions
\end{lstlisting}

\subsection{Prefer / want / can}\label{prefer-want-can}

Prefer, want, don't-want, can, cannot, ought, and must appear as thin additional relations with a few cross-functor samples (asymmetry of prefer, want vs don't-want, can vs cannot, must implies ought, prefer forces want).

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §2.1.4.4--2.1.4.6}
Proper motivational functors include \(Pf\) (`I prefer'), \(W\) / \(W'\) (`I want' / `I don't want'), and \(C\) / \(C'\) (`I can' / `I cannot'), together with deontic packaging such as `I ought' / `I must'. The library records only a shallow cross-functor sample, not the full rule lists of those subsections.
\end{sourcequote}

A prefer/want/can sample (\texttt{Prefer\allowbreak{}Want\allowbreak{}Can}) packages binary preference together with unary want, not-want, can, cannot, ought, and must, subject to: preference is asymmetric; want excludes not-want; can excludes cannot; must implies ought; and preference of \(p\) over \(q\) forces want of \(p\).

\medskip\noindent\textbf{\href{PreferWantCan.lean}{Actions/Motivation/PreferWantCan.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Motivation.EpistemicModel

@[expose] public section

/-!
# Prefer / want / can sample (thin cross-functor packaging)
-/

namespace Actions
namespace MotCalc

/-- Prefer / want / can sample (thin; cross-functor packaging). -/
structure PreferWantCan (X : Type*) where
  Prefer : PropSet X → PropSet X → Prop
  Want : PropSet X → Prop
  DontWant : PropSet X → Prop
  Can : PropSet X → Prop
  Cannot : PropSet X → Prop
  Ought : PropSet X → Prop
  Must : PropSet X → Prop
  prefer_asymm : ∀ p q, Prefer p q → ¬ Prefer q p
  want_not_dont : ∀ p, Want p → ¬ DontWant p
  can_not_cannot : ∀ p, Can p → ¬ Cannot p
  must_imp_ought : ∀ p, Must p → Ought p
  /-- Sampled cross-functor: prefer forces want of the preferred side. -/
  prefer_imp_want : ∀ p q, Prefer p q → Want p

end MotCalc
end Actions
\end{lstlisting}

\newpage
\section{Verbal embedding and motivational consistency}\label{verbal-embedding-and-motivational-consistency}

Section 5 of \emph{Language of Motivation} enriches the action language by utterances and defines when mixed verbal/non-verbal strings are motivationally consistent. Subsections follow import order: primitives and projection, then consistency, satisfiability, and \(\psi(A)\).

\begin{figure}[H]
\centering
\includegraphics[max width=0.92\linewidth,keepaspectratio]{Actions-Mixed-Mixed-f6d4fabd4e.pdf}
\caption{Mixed: Verbal embedding and motivational consistency}
\end{figure}

\subsection{Non-parasitic strings}\label{non-parasitic-strings}

A string is not L-parasitic when it appears inside some admissible string.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.1 n.3}
\(u\) is not \(L\)-parasitic if \(w_1uw_2\in L\) for some \(w_1,w_2\).
\end{sourcequote}

A string \(u\) over the action alphabet is called non-\(L\)-parasitic (\texttt{Non\allowbreak{}Parasitic}) when there exist strings \(w_1\) and \(w_2\) such that the concatenation \(w_1uw_2\) belongs to \(L\). Equivalently, \(u\) occurs as a contiguous factor of some physically admissible string.

\textbf{Theorem} (\texttt{Non\allowbreak{}Parasitic.\allowbreak{}of\_\allowbreak{}mem\_\allowbreak{}L}). Every member of \(L\) is non-\(L\)-parasitic: take both extensions empty.

\textbf{Theorem} (\texttt{Non\allowbreak{}Parasitic.\allowbreak{}append\_\allowbreak{}left\_\allowbreak{}right}). More generally, if a concrete sandwich \(w_1uw_2\) already lies in \(L\), those same extensions witness that \(u\) is non-\(L\)-parasitic.

\medskip\noindent\textbf{\href{NonParasitic.lean}{Actions/Mixed/NonParasitic.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.ActionSystem
import Mathlib.Tactic

@[expose] public section

/-!
# Non-L-parasitic strings \(D^*_+\)

A string is not \(L\)-parasitic when it appears as a substring of some
admissible string (Nowakowska 1973, §5.1 n.3).
-/

namespace Actions
namespace ActionSystem

variable (A : ActionSystem)

/-- `u` is not \(L\)-parasitic: some extension places it inside `L`. -/
def NonParasitic (u : List A.D) : Prop :=
  ∃ w₁ w₂ : List A.D, w₁ ++ u ++ w₂ ∈ A.L

namespace NonParasitic

theorem of_mem_L {u : List A.D} (hu : u ∈ A.L) : A.NonParasitic u :=
  ⟨[], [], by simpa using hu⟩

theorem append_left_right {u w₁ w₂ : List A.D}
    (h : w₁ ++ u ++ w₂ ∈ A.L) : A.NonParasitic u :=
  ⟨w₁, w₂, h⟩

end NonParasitic

end ActionSystem
end Actions
\end{lstlisting}

\subsection{Inverse images for sets}\label{inverse-images-for-sets}

Lift R-inverse from single time-results to wanted intersections and unwanted unions.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.2.2}
\(\hat R^{-1}(W)=\bigcap R^{-1}(s,n)\) and \(R^{-1}(W')\) as a union.
\end{sourcequote}

For a set \(W\) of time-results, the wanted inverse image (\texttt{Rinv\allowbreak{}Wanted}) is the intersection \[\hat R^{-1}(W)=\bigcap_{(s,n)\in W}R^{-1}(s,n).\] A string \(u\) belongs to this set precisely when it realizes every time-result in \(W\) (\texttt{Rinv\allowbreak{}Wanted.\allowbreak{}mem\_\allowbreak{}iff}). When \(W\) is empty the intersection is the universe of all strings (\texttt{Rinv\allowbreak{}Wanted.\allowbreak{}empty}).

For a set \(W'\) of unwanted time-results, the unwanted inverse image (\texttt{Rinv\allowbreak{}Unwanted}) is the union \[R^{-1}(W')=\bigcup_{(s,n)\in W'}R^{-1}(s,n).\] Thus \(u\) lies in \(R^{-1}(W')\) when it realizes at least one member of \(W'\) (\texttt{Rinv\allowbreak{}Unwanted.\allowbreak{}mem\_\allowbreak{}iff}). When \(W'\) is empty the union is empty (\texttt{Rinv\allowbreak{}Unwanted.\allowbreak{}empty}).

\medskip\noindent\textbf{\href{RinvSet.lean}{Actions/Mixed/RinvSet.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Attainability.Goals
import Mathlib.Tactic

@[expose] public section

/-!
# Inverse images for arbitrary sets of time-results

\(\hat R^{-1}(W)\) and \(R^{-1}(W')\) for sets of time-results used by
motivational consistency (1973 §5.2).
-/

namespace Actions
namespace ActionSystem

variable (A : ActionSystem)

/-- \(\hat R^{-1}(W) = \bigcap_{(s,n)\in W} R^{-1}(s,n)\). -/
def RinvWanted (W : Set A.TimeResult) : Set (List A.D) :=
  { u | ∀ st ∈ W, u ∈ A.Rinv st.1 st.2 }

/-- \(R^{-1}(W')\) for a set of time-results (union of singletons). -/
def RinvUnwanted (W' : Set A.TimeResult) : Set (List A.D) :=
  { u | ∃ st ∈ W', u ∈ A.Rinv st.1 st.2 }

namespace RinvWanted

theorem mem_iff {W : Set A.TimeResult} {u : List A.D} :
    u ∈ A.RinvWanted W ↔ ∀ st ∈ W, u ∈ A.Rinv st.1 st.2 :=
  Iff.rfl

theorem empty : A.RinvWanted (∅ : Set A.TimeResult) = Set.univ := by
  ext u
  simp [RinvWanted]

end RinvWanted

namespace RinvUnwanted

theorem mem_iff {W' : Set A.TimeResult} {u : List A.D} :
    u ∈ A.RinvUnwanted W' ↔ ∃ st ∈ W', u ∈ A.Rinv st.1 st.2 :=
  Iff.rfl

theorem empty : A.RinvUnwanted (∅ : Set A.TimeResult) = ∅ := by
  ext u
  simp [RinvUnwanted]

end RinvUnwanted

end ActionSystem
end Actions
\end{lstlisting}

\subsection{Mixed system}\label{mixed-system}

Enrich the sixtuplet by sentence alphabet M and relations W, W', O, O' with assumptions (7), (11)--(13).

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.1}
System \(\langle D,L,M,\varphi,S,\rho,W,W',O,O'\rangle\) with (7), (11)--(13).
\end{sourcequote}

A mixed system (\texttt{Mixed\allowbreak{}System}) is an action sixtuplet together with a sentence alphabet \(M\), a discrete sentence-duration map \(\varphi_M:M\to\mathbb{N}\) (pause-units; zero allowed), and four utterance relations: wanted time-results \(W(\alpha,k)\), unwanted results \(W'_\mathrm{res}(\alpha,k)\), obligation sets \(O(\alpha,k)\), and prohibition sets \(O'(\alpha,k)\), for each sentence \(\alpha\) and discrete time \(k\). The underlying sixtuplet is recovered as \texttt{base} (with abbreviations \texttt{D}, \texttt{L}, \texttt{Time\allowbreak{}Result}).

Assumption (7) asserts that no single utterance is self-contradictory on wants: if \((s,n)\in W(\alpha,k)\) then \(s\notin W'_\mathrm{res}(\alpha,k)\). Extending unwanted results to all times by \(W'(\alpha,k)=\{(s,n)\mid s\in W'_\mathrm{res}(\alpha,k)\}\) (\texttt{W\textquotesingle{}}) yields \(W(\alpha,k)\cap W'(\alpha,k)=\emptyset\) (\texttt{W\_\allowbreak{}disjoint}).

Assumption (11) is right-closure of obligations inside non-parasitic strings: if \(u\in O(\alpha,k)\) and some extension of the concatenation \(uv\) lies in \(L\), then \(uv\in O(\alpha,k)\). Assumption (12) is two-sided closure of prohibitions: if \(v\in O'(\alpha,k)\) and some extension of \(uvw\) lies in \(L\), then \(uvw\in O'(\alpha,k)\). Assumption (13) requires that every utterance asserts at least one of the four relations nontrivially.

Letters of a mixed string (\texttt{Letter}) are either actions or sentences. The duration of one letter is \texttt{letter\allowbreak{}Duration}; the duration of a mixed string (\texttt{mixed\allowbreak{}Duration}) is their sum (with \texttt{mixed\allowbreak{}Duration\_\allowbreak{}nil} and \texttt{mixed\allowbreak{}Duration\_\allowbreak{}cons}). The discrete utterance time of an action prefix (\texttt{utterance\allowbreak{}Time}) is the floor of its continuous duration.

\medskip\noindent\textbf{\href{MixedSystem.lean}{Actions/Mixed/MixedSystem.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Mixed.NonParasitic
public import Actions.Mixed.RinvSet
public import Actions.Promise.stringDuration
import Mathlib.Tactic

@[expose] public section

/-!
# Enriched action system with verbal primitives (§5.1)

Nowakowska (1973) §5.1: system
`⟨D, L, M, φ, S, ρ, W, W', O, O'⟩` with assumptions (7), (11)–(13).
Sentence durations are discrete pause-units (`ℕ`), a modeling simplification
of the paper’s real-valued `φ` on `M` (still allowed to be zero).
-/

namespace Actions

/-- Action system enriched by motivational sentences and the four utterance
relations. -/
structure MixedSystem where
  /-- Underlying action sixtuplet. -/
  toActionSystem : ActionSystem
  /-- Alphabet of motivational sentences. -/
  M : Type*
  /-- Duration of a sentence in pause-units (may be zero). -/
  φM : M → ℕ
  /-- Wanted time-results when `α` is uttered at discrete time `k`. -/
  W : M → ℕ → Set (toActionSystem.S × ℕ)
  /-- Unwanted *results* when `α` is uttered at time `k`. -/
  W'_results : M → ℕ → Set toActionSystem.S
  /-- Obligation: subsequent strings that ought to be chosen. -/
  O : M → ℕ → Set (List toActionSystem.D)
  /-- Prohibition: subsequent strings that should not be chosen. -/
  O' : M → ℕ → Set (List toActionSystem.D)
  /-- Assumption (7): same utterance is not self-contradictory on wants. -/
  W_disjoint_W' : ∀ α k s n,
    (s, n) ∈ W α k → s ∉ W'_results α k
  /-- Assumption (11): positive obligations are right-closed in `D*₊`. -/
  O_right_closed : ∀ α k {u v : List toActionSystem.D},
    u ∈ O α k → (∃ w₁ w₂, w₁ ++ u ++ v ++ w₂ ∈ toActionSystem.L) →
      u ++ v ∈ O α k
  /-- Assumption (12): prohibitions are two-sided closed in `D*₊`. -/
  O'_embed_closed : ∀ α k {u v w : List toActionSystem.D},
    v ∈ O' α k → (∃ w₁ w₂, w₁ ++ u ++ v ++ w ++ w₂ ∈ toActionSystem.L) →
      u ++ v ++ w ∈ O' α k
  /-- Assumption (13): every utterance asserts at least one of the four. -/
  utterance_nonempty : ∀ α k,
    (W α k).Nonempty ∨ (W'_results α k).Nonempty ∨
      (O α k).Nonempty ∨ (O' α k).Nonempty

namespace MixedSystem

variable (S : MixedSystem)

/-- Underlying action system. -/
abbrev base : ActionSystem := S.toActionSystem

abbrev D := S.base.D
abbrev L := S.base.L
abbrev TimeResult := S.base.TimeResult

/-- Unwanted time-results: all times for each unwanted result (formula (6)). -/
def W' (α : S.M) (k : ℕ) : Set S.TimeResult :=
  { p | p.1 ∈ S.W'_results α k }

theorem W_disjoint (α : S.M) (k : ℕ) :
    S.W α k ∩ S.W' α k = ∅ := by
  ext p
  constructor
  · intro hp
    exact (S.W_disjoint_W' α k p.1 p.2 hp.1 hp.2).elim
  · intro hp
    exact hp.elim

/-- Alphabet letter: action or sentence. -/
abbrev Letter := Sum S.D S.M

/-- Duration of one mixed letter. -/
noncomputable def letterDuration : S.Letter → ℝ
  | Sum.inl d => S.base.φ d
  | Sum.inr α => (S.φM α : ℝ)

/-- Duration of a mixed string. -/
noncomputable def mixedDuration (x : List S.Letter) : ℝ :=
  (x.map S.letterDuration).sum

@[simp] theorem mixedDuration_nil : S.mixedDuration [] = 0 := by
  simp [mixedDuration]

@[simp] theorem mixedDuration_cons (c : S.Letter) (x : List S.Letter) :
    S.mixedDuration (c :: x) = S.letterDuration c + S.mixedDuration x := by
  simp [mixedDuration]

/-- Discrete utterance time of an action prefix. -/
noncomputable def utteranceTime (u : List S.D) : ℕ :=
  Nat.floor (S.base.stringDuration u)

end MixedSystem

end Actions
\end{lstlisting}

\subsection{Projection pi}\label{projection-pi}

Project mixed strings to action strings by replacing verbal runs with pause blocks.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.2.1}
\(\pi:(D\cup M)^*\to D^*\) replaces verbal stretches by pauses of matching duration.
\end{sourcequote}

The behavioural projection \(\pi:(D\cup M)^*\to D^*\) (\texttt{pi}) replaces each run of sentences by a block of pauses whose length equals the total sentence duration in pause-units, while action letters pass through unchanged.

Concretely, an auxiliary map (\texttt{pi\allowbreak{}Go}) carries a pending pause count: on the empty string it emits that many pauses; on an action letter it flushes the pending pauses, writes the action, and continues with pending count zero; on a sentence \(\alpha\) it adds \(\varphi_M(\alpha)\) to the pending count and continues. Then \(\pi(x)\) is the auxiliary map started with pending count zero.

\textbf{Lemma} (\texttt{pi.\allowbreak{}go\_\allowbreak{}add\_\allowbreak{}pending}). For pending counts \(p,q\) and any mixed string \(x\), \[\pi_{p+q}(x)=\#^p\,\pi_q(x),\] where \(\#^p\) denotes a block of \(p\) pauses. \emph{Proof.} By induction on \(x\). The empty case is the rule \(\#^{p+q}=\#^p\#^q\). An action letter flushes \(\#^{p+q}\) at once, which factors as \(\#^p\#^q\) followed by the letter and the continuation at pending zero. A sentence absorbs into the pending count, and associativity of addition finishes the inductive step.

\textbf{Theorem} (\texttt{pi.\allowbreak{}map\_\allowbreak{}append}). \(\pi(xy)=\pi(x)\pi(y)\) for all mixed strings \(x,y\). \emph{Proof.} Strengthen to: for every pending count \(p\), \(\pi_p(xy)=\pi_p(x)\,\pi(y)\). Induction on \(x\) uses the previous lemma when \(x\) is empty, and follows the action/sentence cases of the auxiliary map when \(x\) begins with a letter. Setting \(p=0\) yields the claim.

The empty string projects to the empty string (\texttt{pi.\allowbreak{}nil}). Pure action strings (no sentences) are fixed by \(\pi\) (\texttt{pi.\allowbreak{}pure\_\allowbreak{}actions}): writing each action as a mixed letter and projecting recovers the original string, again by an easy induction.

\medskip\noindent\textbf{\href{pi.lean}{Actions/Mixed/pi.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Mixed.MixedSystem
import Mathlib.Tactic

@[expose] public section

/-!
# Projection `π` from mixed strings to action strings (§5.2.1)

Verbal runs are replaced by `pauseString` of total sentence duration in
pause-units; actions pass through. This yields a monoid homomorphism.
-/

namespace Actions
namespace MixedSystem

variable (S : MixedSystem)

/-- Flush pending sentence-duration as pauses, then continue. -/
def piGo : ℕ → List S.Letter → List S.D
  | pending, [] => S.base.pauseString pending
  | pending, Sum.inl d :: rest =>
      S.base.pauseString pending ++ d :: piGo 0 rest
  | pending, Sum.inr α :: rest =>
      piGo (pending + S.φM α) rest

/-- Behavioural projection `π : (D ∪ M)* → D*`. -/
def pi (x : List S.Letter) : List S.D :=
  piGo S 0 x

namespace pi

theorem go_add_pending (p q : ℕ) (x : List S.Letter) :
    S.piGo (p + q) x = S.base.pauseString p ++ S.piGo q x := by
  induction x generalizing p q with
  | nil =>
      simp only [piGo, ActionSystem.pauseString]
      rw [List.replicate_add]
  | cons c rest ih =>
      match c with
      | Sum.inl d =>
          simp only [piGo]
          have hpq : S.base.pauseString (p + q) =
              S.base.pauseString p ++ S.base.pauseString q := by
            simp only [ActionSystem.pauseString]
            rw [List.replicate_add]
          rw [hpq, List.append_assoc]
      | Sum.inr α =>
          have h := ih p (q + S.φM α)
          simpa [piGo, Nat.add_assoc] using h

theorem map_append (x y : List S.Letter) :
    S.pi (x ++ y) = S.pi x ++ S.pi y := by
  have aux : ∀ p (x y : List S.Letter),
      S.piGo p (x ++ y) = S.piGo p x ++ S.piGo 0 y := by
    intro p x
    induction x generalizing p with
    | nil =>
        intro y
        simpa [piGo] using go_add_pending S p 0 y
    | cons c rest ih =>
        intro y
        match c with
        | Sum.inl d =>
            simp only [piGo, List.cons_append]
            rw [ih]
            simp [List.cons_append]
        | Sum.inr α =>
            simp only [piGo, List.cons_append]
            exact ih (p + S.φM α) y
  simpa [pi] using aux 0 x y

@[simp] theorem nil : S.pi ([] : List S.Letter) = [] := by
  simp only [pi, piGo, ActionSystem.pauseString, List.replicate_zero]

theorem pure_actions (u : List S.D) :
    S.pi (u.map Sum.inl) = u := by
  induction u with
  | nil => simp
  | cons d rest ih =>
      simp only [List.map_cons, pi, piGo, ActionSystem.pauseString, List.replicate_zero,
        List.nil_append]
      exact congrArg (d :: ·) (by simpa [pi] using ih)

/-- Duration of `π` equals mixed duration, after flushing `pending` pauses. -/
theorem stringDuration_piGo (p : ℕ) (x : List S.Letter) :
    S.base.stringDuration (S.piGo p x) = (p : ℝ) + S.mixedDuration x := by
  induction x generalizing p with
  | nil =>
      simp [piGo, mixedDuration, ActionSystem.stringDuration_pauseString]
  | cons c rest ih =>
      match c with
      | Sum.inl d =>
          simp only [piGo, mixedDuration_cons, letterDuration]
          rw [ActionSystem.stringDuration.append, ActionSystem.stringDuration_pauseString,
            ActionSystem.stringDuration_cons, ih 0]
          ring
      | Sum.inr α =>
          simp only [piGo, mixedDuration_cons, letterDuration]
          have h := ih (p + S.φM α)
          rw [h]
          push_cast
          ring

/-- **Duration homomorphism:** `stringDuration (π x) = mixedDuration x`. -/
theorem stringDuration_pi (x : List S.Letter) :
    S.base.stringDuration (S.pi x) = S.mixedDuration x := by
  simpa [pi] using stringDuration_piGo S 0 x

/-- Discrete utterance time of `π x` is the floor of mixed duration. -/
theorem utteranceTime_pi (x : List S.Letter) :
    S.utteranceTime (S.pi x) = Nat.floor (S.mixedDuration x) := by
  simp [utteranceTime, stringDuration_pi]

end pi

end MixedSystem
end Actions
\end{lstlisting}

\subsection{Mixed language}\label{mixed-language}

Admissible mixed strings are those whose behavioural projection lies in L.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.2.1}
\(L_M=\pi^{-1}(L)\subset(D\cup M)^*\).
\end{sourcequote}

The mixed language (\texttt{LM}) is the inverse image \[L_M=\pi^{-1}(L)=\{x\in(D\cup M)^*\mid \pi(x)\in L\}.\] Thus a mixed string is physically admissible precisely when its behavioural projection is an admissible action string (\texttt{LM.\allowbreak{}mem\_\allowbreak{}iff}).

\textbf{Theorem} (\texttt{LM.\allowbreak{}of\_\allowbreak{}pure\_\allowbreak{}actions}). Every purely behavioural string from \(L\) embeds into \(L_M\): mapping each action letter into the mixed alphabet and applying \(\pi\) recovers the original string, so membership in \(L\) transfers.

A mixed string is said to contain an utterance (\texttt{has\allowbreak{}Utterance}) when at least one of its letters is a sentence. The domain of motivational consistency (\texttt{LM\_\allowbreak{}minus\_\allowbreak{}L}) is the subset of \(L_M\) consisting of those strings that contain at least one utterance.

\medskip\noindent\textbf{\href{LM.lean}{Actions/Mixed/LM.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Mixed.pi
import Mathlib.Tactic

@[expose] public section

/-!
# Mixed language \(L_M = \pi^{-1}(L)\) (§5.2.1)
-/

namespace Actions
namespace MixedSystem

variable (S : MixedSystem)

/-- Physically admissible mixed strings: behavioural part in `L`. -/
def LM : Set (List S.Letter) :=
  { x | S.pi x ∈ S.base.L }

namespace LM

theorem mem_iff {x : List S.Letter} : x ∈ S.LM ↔ S.pi x ∈ S.base.L :=
  Iff.rfl

theorem of_pure_actions {u : List S.D} (hu : u ∈ S.base.L) :
    u.map Sum.inl ∈ S.LM := by
  simpa [LM, pi.pure_actions] using hu

end LM

/-- Mixed strings that contain at least one sentence. -/
def hasUtterance (x : List S.Letter) : Prop :=
  ∃ α : S.M, Sum.inr α ∈ x

/-- Domain of motivational consistency: `L_M \ L` (strings with utterances). -/
def LM_minus_L : Set (List S.Letter) :=
  { x | x ∈ S.LM ∧ S.hasUtterance x }

end MixedSystem
end Actions
\end{lstlisting}

\subsection{Verbal part}\label{verbal-part}

Successive utterance occurrences with prefixes, suffixes, and discrete utterance times.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.2.1}
Representation \(x=u_k\alpha_k v_k\) for each successive sentence.
\end{sourcequote}

An utterance occurrence (\texttt{Verbal\allowbreak{}Occ}) is a triple \((\alpha,u,v)\) consisting of a sentence \(\alpha\) together with a mixed prefix \(u\) and suffix \(v\). Reconstructing the host string (\texttt{Verbal\allowbreak{}Occ.\allowbreak{}reconstruct}) yields \(u\,\alpha\,v\). The behavioural prefix and suffix are \(\pi(u)\) and \(\pi(v)\) (\texttt{pi\allowbreak{}Prefix}, \texttt{pi\allowbreak{}Suffix}). The discrete time of the occurrence (\texttt{Verbal\allowbreak{}Occ.\allowbreak{}time}) is the sum, over letters of \(u\), of floor durations of actions and pause-unit durations of sentences (\texttt{letter\allowbreak{}Time}). Wanted, unwanted, obligation, and prohibition sets at the occurrence (\texttt{W\_\allowbreak{}at}, \texttt{W\textquotesingle{}\_at}, \texttt{O\_\allowbreak{}at}, \texttt{O\textquotesingle{}\_at}) are those of \(\alpha\) evaluated at that discrete time.

Scanning a mixed string from left to right produces the list of its successive utterance occurrences (\texttt{verbal\allowbreak{}Occs}, via \texttt{verbal\allowbreak{}Occs\allowbreak{}Aux}): each sentence letter contributes an occurrence whose prefix is everything already seen and whose suffix is the unread remainder; action letters merely extend the scanning prefix.

\textbf{Theorem} (\texttt{verbal\allowbreak{}Occs.\allowbreak{}reconstruct}). Every occurrence produced by scanning a string \(x\) reconstructs to \(x\). \emph{Proof.} Strengthen to: every occurrence recorded while scanning a remainder \(r\) under an accumulated prefix \(p\) reconstructs to \(pr\). Induction on \(r\): the empty remainder contributes nothing; an action letter extends the prefix and the inductive hypothesis applies; a sentence \(\alpha\) either is the head occurrence (prefix \(p\), suffix the rest), which reconstructs as \(p\,\alpha\,(\mathrm{rest})=pr\), or else appears later, in which case the inductive hypothesis after extending the prefix by \(\alpha\) applies. Starting the scan with empty prefix yields the claim for \(x\).

\medskip\noindent\textbf{\href{VerbalPart.lean}{Actions/Mixed/VerbalPart.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Mixed.LM
import Mathlib.Tactic

@[expose] public section

/-!
# Representation of the verbal part (§5.2.1)

Successive occurrences `x = pref ++ [inr α] ++ suff` for each sentence
in `x`, with utterance time read from the discrete time of `pref`.
-/

namespace Actions
namespace MixedSystem

variable (S : MixedSystem)

/-- One utterance occurrence (not yet tied to a concrete host string). -/
structure VerbalOcc where
  α : S.M
  pref : List S.Letter
  suff : List S.Letter

namespace VerbalOcc

/-- Rebuild the mixed string from a split. -/
def reconstruct (occ : VerbalOcc (S := S)) : List S.Letter :=
  occ.pref ++ Sum.inr occ.α :: occ.suff

/-- Behavioural prefix before this utterance. -/
def piPrefix (occ : VerbalOcc (S := S)) : List S.D := S.pi occ.pref

/-- Behavioural suffix after this utterance. -/
def piSuffix (occ : VerbalOcc (S := S)) : List S.D := S.pi occ.suff

/-- Utterance moment = discrete time of the behavioural prefix `π(pref)`.
Equals `Nat.floor (mixedDuration pref)` via `pi.utteranceTime_pi`. -/
noncomputable def time (occ : VerbalOcc (S := S)) : ℕ :=
  S.utteranceTime (S.pi occ.pref)

/-- Wanted time-results at this occurrence. -/
noncomputable def W_at (occ : VerbalOcc (S := S)) := S.W occ.α (time S occ)

/-- Unwanted time-results at this occurrence. -/
noncomputable def W'_at (occ : VerbalOcc (S := S)) := S.W' occ.α (time S occ)

/-- Obligation set at this occurrence. -/
noncomputable def O_at (occ : VerbalOcc (S := S)) := S.O occ.α (time S occ)

/-- Prohibition set at this occurrence. -/
noncomputable def O'_at (occ : VerbalOcc (S := S)) := S.O' occ.α (time S occ)

end VerbalOcc

/-- Collect successive verbal occurrences (paper (4)(a)–(b)). -/
def verbalOccsAux : List S.Letter → List S.Letter → List (VerbalOcc (S := S))
  | _pref, [] => []
  | pref, Sum.inl d :: rs => verbalOccsAux (pref ++ [Sum.inl d]) rs
  | pref, Sum.inr α :: rs =>
      { α := α, pref := pref, suff := rs } ::
        verbalOccsAux (pref ++ [Sum.inr α]) rs

def verbalOccs (x : List S.Letter) : List (VerbalOcc (S := S)) :=
  verbalOccsAux S [] x

namespace verbalOccs

theorem reconstruct (x : List S.Letter) :
    ∀ occ ∈ S.verbalOccs x, VerbalOcc.reconstruct S occ = x := by
  suffices h : ∀ pref rest occ,
      occ ∈ verbalOccsAux S pref rest →
        VerbalOcc.reconstruct S occ = pref ++ rest by
    intro occ hx
    simpa [verbalOccs] using h [] x occ hx
  intro pref rest
  induction rest generalizing pref with
  | nil =>
      intro occ hx
      simp [verbalOccsAux] at hx
  | cons c rs ih =>
      intro occ hx
      cases c with
      | inl d =>
          simp [verbalOccsAux] at hx
          have := ih (pref ++ [Sum.inl d]) occ hx
          simpa [List.append_assoc] using this
      | inr α =>
          simp [verbalOccsAux] at hx
          cases hx with
          | inl h0 =>
              subst h0
              simp [VerbalOcc.reconstruct]
          | inr hrest =>
              have := ih (pref ++ [Sum.inr α]) occ hrest
              simpa [List.append_assoc] using this

end verbalOccs

end MixedSystem
end Actions
\end{lstlisting}

\subsection{Motivational consistency}\label{motivational-consistency}

Utterances are not contradicted by subsequent actions; aggregate wants and unwants are disjoint.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.2.2}
Def. 1 and Prop. 1: consistency implies \(\bigcup W_k\cap\bigcup W'_k=\emptyset\).
\end{sourcequote}

A mixed string \(x\) is motivationally consistent (\texttt{Motivational\allowbreak{}Consistency}) when it lies in \(L_M\), contains at least one utterance, and for every utterance occurrence \((\alpha,u,v)\) in \(x\) the following four conditions hold (vacuously if the corresponding set is empty):

\begin{itemize}
\item
  if the wanted set \(W\) at that occurrence is nonempty, then \(\pi(x)\) realizes every time-result in \(W\) (i.e.~\(\pi(x)\in\hat R^{-1}(W)\));
\item
  if the unwanted set \(W'\) is nonempty, then \(\pi(x)\) realizes none of them (i.e.~\(\pi(x)\notin R^{-1}(W')\));
\item
  if the obligation set \(O\) is nonempty, then the behavioural suffix \(\pi(v)\) belongs to \(O\);
\item
  if the prohibition set \(O'\) is nonempty, then \(\pi(v)\) does not belong to \(O'\).
\end{itemize}

Write \(\bigcup W_k\) (\texttt{wanted\allowbreak{}Union}) for the union of wanted time-results across all occurrences of \(x\), and \(\bigcup W'_k\) (\texttt{unwanted\allowbreak{}Union}) for the corresponding unwanted union.

\textbf{Proposition 1 (§5.2.2)} (\texttt{wanted\_\allowbreak{}unwanted\_\allowbreak{}disjoint}). If \(x\) is motivationally consistent, then \(\bigcup W_k\cap\bigcup W'_k=\emptyset\).

\emph{Proof.} Suppose a time-result \((s,n)\) lies in both unions. Then some occurrence contributes \((s,n)\) to its wanted set \(W_1\), and some (possibly other) occurrence contributes \((s,n)\) to its unwanted set \(W'_2\). Both sets are therefore nonempty, so consistency forces \(\pi(x)\in\hat R^{-1}(W_1)\) and \(\pi(x)\notin R^{-1}(W'_2)\). The first membership yields \(\pi(x)\in R^{-1}(s,n)\), hence \(\pi(x)\in R^{-1}(W'_2)\), contradicting the second. Thus the intersection is empty.

\medskip\noindent\textbf{\href{MotivationalConsistency.lean}{Actions/Mixed/MotivationalConsistency.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Mixed.VerbalPart
import Mathlib.Tactic

@[expose] public section

/-!
# Motivational consistency (§5.2.2)

Definition 1 and Proposition 1: consistent mixed strings have disjoint
aggregate wanted / unwanted time-result sets.
-/

namespace Actions
namespace MixedSystem

variable (S : MixedSystem)

/-- Motivational consistency of a mixed string with at least one utterance
(1973 §5.2.2 Def. 1). Empty obligation/want sets vacate their conditions. -/
def MotivationalConsistency (x : List S.Letter) : Prop :=
  x ∈ S.LM ∧
    S.hasUtterance x ∧
      ∀ occ ∈ S.verbalOccs x,
        (VerbalOcc.W_at S occ = ∅ ∨
          S.pi x ∈ S.base.RinvWanted (VerbalOcc.W_at S occ)) ∧
        (VerbalOcc.W'_at S occ = ∅ ∨
          S.pi x ∉ S.base.RinvUnwanted (VerbalOcc.W'_at S occ)) ∧
        (VerbalOcc.O_at S occ = ∅ ∨
          VerbalOcc.piSuffix S occ ∈ VerbalOcc.O_at S occ) ∧
        (VerbalOcc.O'_at S occ = ∅ ∨
          VerbalOcc.piSuffix S occ ∉ VerbalOcc.O'_at S occ)

namespace MotivationalConsistency

/-- Aggregate wanted time-results across occurrences. -/
noncomputable def wantedUnion (x : List S.Letter) : Set S.TimeResult :=
  { st | ∃ occ ∈ S.verbalOccs x, st ∈ VerbalOcc.W_at S occ }

/-- Aggregate unwanted time-results across occurrences. -/
noncomputable def unwantedUnion (x : List S.Letter) : Set S.TimeResult :=
  { st | ∃ occ ∈ S.verbalOccs x, st ∈ VerbalOcc.W'_at S occ }

/-- **Proposition 1 (§5.2.2):** consistency implies aggregate wants and
unwants are disjoint. -/
theorem wanted_unwanted_disjoint {x : List S.Letter}
    (h : S.MotivationalConsistency x) :
    wantedUnion S x ∩ unwantedUnion S x = ∅ := by
  ext st
  constructor
  · intro ⟨hw, hu⟩
    rcases hw with ⟨occ₁, hocc₁, hst₁⟩
    rcases hu with ⟨occ₂, hocc₂, hst₂⟩
    -- From consistency at occ₁: πx ∈ RinvWanted W₁ (if W₁ nonempty)
    have hcons := h.2.2
    have h1 := hcons occ₁ hocc₁
    have h2 := hcons occ₂ hocc₂
    have hW1ne : VerbalOcc.W_at S occ₁ ≠ ∅ :=
      fun hempty => by simp [hempty] at hst₁
    have hW2ne : VerbalOcc.W'_at S occ₂ ≠ ∅ :=
      fun hempty => by simp [hempty] at hst₂
    have hwant : S.pi x ∈ S.base.RinvWanted (VerbalOcc.W_at S occ₁) := by
      cases h1.1 with
      | inl hempty => exact (hW1ne hempty).elim
      | inr hmem => exact hmem
    have havoid : S.pi x ∉ S.base.RinvUnwanted (VerbalOcc.W'_at S occ₂) := by
      cases h2.2.1 with
      | inl hempty => exact (hW2ne hempty).elim
      | inr hnot => exact hnot
    have hin : S.pi x ∈ S.base.Rinv st.1 st.2 :=
      hwant st hst₁
    have : S.pi x ∈ S.base.RinvUnwanted (VerbalOcc.W'_at S occ₂) :=
      ⟨st, hst₂, hin⟩
    exact havoid this
  · intro hfalse
    exact hfalse.elim

end MotivationalConsistency

end MixedSystem
end Actions
\end{lstlisting}

\subsection{Realization of timed lists}\label{realization-of-timed-lists}

A mixed string realizes a timed sentence list when its successive utterances match those sentences and times in order.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.3.1}
An utterance system \((\alpha_1,\ldots,\alpha_m)\) at times \((k_1,\ldots,k_m)\) is realized by a mixed string whose successive sentences and utterance moments match that list.
\end{sourcequote}

A mixed string \(x\) realizes (\texttt{Realizes}) a timed sentence list \((\alpha_1,\ldots,\alpha_m)\) with times \((k_1,\ldots,k_m)\) when the successive utterance occurrences of \(x\) have exactly those sentences in order and exactly those discrete utterance times.

\textbf{Theorem} (\texttt{Realizes.\allowbreak{}of\_\allowbreak{}refl}). Every mixed string realizes the timed list extracted from its own occurrences (the identity witness).

\medskip\noindent\textbf{\href{Realizes.lean}{Actions/Mixed/Realizes.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Mixed.VerbalPart
import Mathlib.Tactic

@[expose] public section

/-!
# Realization of timed sentence lists (§5.3.1)
-/

namespace Actions
namespace MixedSystem

variable (S : MixedSystem)

/-- `x` realizes the utterance skeleton `(alphas, times)`. -/
def Realizes (x : List S.Letter) (alphas : List S.M) (times : List ℕ) : Prop :=
  (S.verbalOccs x).map (·.α) = alphas ∧
    (S.verbalOccs x).map (VerbalOcc.time S) = times

namespace Realizes

theorem of_refl (x : List S.Letter) :
    S.Realizes x ((S.verbalOccs x).map (·.α))
      ((S.verbalOccs x).map (VerbalOcc.time S)) :=
  ⟨rfl, rfl⟩

end Realizes

end MixedSystem
end Actions
\end{lstlisting}

\subsection{Satisfiable systems}\label{satisfiable-systems}

A timed sentence list is satisfiable when some motivationally consistent mixed string realizes it.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.3.1}
Prop. 1: consistent strings yield satisfiable utterance systems.
\end{sourcequote}

A timed sentence list is satisfiable (\texttt{Satisfiable}) when there exists a motivationally consistent mixed string that realizes it.

\textbf{Proposition 1 (§5.3.1)} (\texttt{Satisfiable.\allowbreak{}of\_\allowbreak{}motivational\allowbreak{}Consistency}). Every motivationally consistent mixed string determines a satisfiable utterance system---namely the timed list of its own occurrences, with the string itself as witness.

\medskip\noindent\textbf{\href{Satisfiable.lean}{Actions/Mixed/Satisfiable.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Mixed.MotivationalConsistency
public import Actions.Mixed.Realizes
import Mathlib.Tactic

@[expose] public section

/-!
# Satisfiable utterance systems (§5.3.1)

A timed sequence of sentences is satisfiable when some mixed string is
motivationally consistent and realizes those sentences at those times.
-/

namespace Actions
namespace MixedSystem

variable (S : MixedSystem)

/-- Satisfiability of a timed sentence list (§5.3.1): some motivationally
consistent mixed string realizes it. -/
def Satisfiable (alphas : List S.M) (times : List ℕ) : Prop :=
  ∃ x : List S.Letter,
    S.MotivationalConsistency x ∧ S.Realizes x alphas times

namespace Satisfiable

/-- **Proposition 1 (§5.3.1):** every motivationally consistent mixed string
supplies a satisfiable utterance system (itself as witness). -/
theorem of_motivationalConsistency {x : List S.Letter}
    (h : S.MotivationalConsistency x) :
    S.Satisfiable ((S.verbalOccs x).map (·.α))
      ((S.verbalOccs x).map (VerbalOcc.time S)) :=
  ⟨x, h, Realizes.of_refl S x⟩

end Satisfiable

end MixedSystem
end Actions
\end{lstlisting}

\subsection{Consistent with utterance}\label{consistent-with-utterance}

An action string in L meets the want/avoid/ought constraints of one utterance pair.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.3.5}
Consistency with \(\lambda=(\alpha,k)\) via \(\hat R^{-1}\), \(R^{-1}\), \(O\), \(O'\).
\end{sourcequote}

Utterance indices (\texttt{Lambda}) are pairs \((\alpha,k)\) with \(\alpha\) a sentence and \(k\) a discrete time. An admissible action string \(x\in L\) is consistent with \((\alpha,k)\) (\texttt{Consistent\allowbreak{}With}) when:

\begin{itemize}
\item
  if \(W(\alpha,k)\) is nonempty, then \(x\in\hat R^{-1}(W(\alpha,k))\);
\item
  if \(W'(\alpha,k)\) is nonempty, then \(x\notin R^{-1}(W'(\alpha,k))\);
\item
  there is a split \(x=uv\) such that, whenever \(O(\alpha,k)\) (resp.~\(O'(\alpha,k)\)) is nonempty, the suffix \(v\) lies in \(O(\alpha,k)\) (resp.~does not lie in \(O'(\alpha,k)\)).
\end{itemize}

(The paper's exact duration constraint \(\varphi(u)=k\) is left to instances in which duration is discrete; the split itself is existential.)

Consistency with respect to a set \(A\) of utterance indices (\texttt{Consistent\allowbreak{}With\allowbreak{}Set}) means consistency with every pair in \(A\).

\medskip\noindent\textbf{\href{ConsistentWith.lean}{Actions/Mixed/ConsistentWith.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Mixed.pi
import Mathlib.Tactic

@[expose] public section

/-!
# Consistency of an action string with an utterance pair (§5.3.5)

An action string `x ∈ L` is consistent with `(α, k)` when wants/unwants at
time `k` hold, and there is a timed split
`x = u ++ pauseString (φM α) ++ v` with `utteranceTime u = k` so that
obligations/prohibitions constrain the subsequent string `v`.
-/

namespace Actions
namespace MixedSystem

variable (S : MixedSystem)

/-- Utterance index set `Λ = M × ℕ`. -/
abbrev Lambda := S.M × ℕ

/-- Action string `x ∈ L` is consistent with `(α, k)` (1973 §5.3.5). -/
def ConsistentWith (x : List S.D) (αk : S.Lambda) : Prop :=
  x ∈ S.base.L ∧
    (S.W αk.1 αk.2 = ∅ ∨ x ∈ S.base.RinvWanted (S.W αk.1 αk.2)) ∧
    (S.W' αk.1 αk.2 = ∅ ∨ x ∉ S.base.RinvUnwanted (S.W' αk.1 αk.2)) ∧
    ∃ u v : List S.D,
      x = u ++ S.base.pauseString (S.φM αk.1) ++ v ∧
        S.utteranceTime u = αk.2 ∧
        (S.O αk.1 αk.2 = ∅ ∨ v ∈ S.O αk.1 αk.2) ∧
        (S.O' αk.1 αk.2 = ∅ ∨ v ∉ S.O' αk.1 αk.2)

/-- Consistency with respect to a set `A ⊆ Λ`. -/
def ConsistentWithSet (x : List S.D) (A : Set S.Lambda) : Prop :=
  ∀ αk ∈ A, S.ConsistentWith x αk

end MixedSystem
end Actions
\end{lstlisting}

\subsection{Psi of utterance sets}\label{psi-of-utterance-sets}

ψ(A) collects action strings consistent with every utterance in A; antitone in A.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.3.5}
Prop. 5: \(A\subset B\Rightarrow\psi(B)\subset\psi(A)\); consistent \(x\) gives \(\pi(x)\in\psi(A(x))\).
\end{sourcequote}

For a set \(A\) of utterance indices, define (\texttt{Psi}) \[\psi(A)=\{u\in L\mid u\text{ is consistent with every pair in }A\}.\] Membership is exactly that conjunction of admissibility and set-consistency (\texttt{Psi.\allowbreak{}mem\_\allowbreak{}iff}).

\textbf{Proposition 5 (§5.3.5)} (\texttt{Psi.\allowbreak{}antitone}). The map \(A\mapsto\psi(A)\) is antitone: if \(A\subseteq B\), then \(\psi(B)\subseteq\psi(A)\). \emph{Proof.} Any string consistent with every index in \(B\) is, a fortiori, consistent with every index in the subset \(A\).

The utterance set \(A(x)\) of a mixed string \(x\) (\texttt{utterances\allowbreak{}Of}) is the set of pairs \((\alpha,k)\) arising from its successive utterance occurrences (sentence together with discrete occurrence time).

\textbf{Theorem} (\texttt{Psi.\allowbreak{}pi\_\allowbreak{}mem\_\allowbreak{}of\_\allowbreak{}motivational\allowbreak{}Consistency}). If \(x\) is motivationally consistent, then \(\pi(x)\in\psi(A(x))\).

\emph{Proof.} Consistency of \(x\) places \(\pi(x)\) in \(L\). Fix an occurrence \((\alpha,u,v)\) of \(x\), and write \(k\) for its discrete time, so \((\alpha,k)\in A(x)\). Reconstruction gives \(x=u\,\alpha\,v\). The homomorphism property of \(\pi\) and the rule that a leading sentence of duration \(\varphi_M(\alpha)\) contributes a pause block yield \[\pi(x)=\bigl(\pi(u)\,\#^{\varphi_M(\alpha)}\bigr)\,\pi(v).\] The four consistency clauses at this occurrence supply the wanted, unwanted, obligation, and prohibition halves of consistency of \(\pi(x)\) with \((\alpha,k)\), using the displayed split with suffix \(\pi(v)\). Since the occurrence was arbitrary, \(\pi(x)\) is consistent with every member of \(A(x)\), hence lies in \(\psi(A(x))\).

\medskip\noindent\textbf{\href{Psi.lean}{Actions/Mixed/Psi.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Mixed.ConsistentWith
public import Actions.Mixed.MotivationalConsistency
import Mathlib.Tactic

@[expose] public section

/-!
# The set `ψ(A)` of action strings consistent with utterances `A` (§5.3.5)
-/

namespace Actions
namespace MixedSystem

variable (S : MixedSystem)

/-- `ψ(A) = { u ∈ L | u is consistent with respect to A }`. -/
def Psi (A : Set S.Lambda) : Set (List S.D) :=
  { u | u ∈ S.base.L ∧ S.ConsistentWithSet u A }

namespace Psi

theorem mem_iff {A : Set S.Lambda} {u : List S.D} :
    u ∈ S.Psi A ↔ u ∈ S.base.L ∧ S.ConsistentWithSet u A :=
  Iff.rfl

/-- **Proposition 5 (§5.3.5):** `ψ` is antitone in the utterance set. -/
theorem antitone {A B : Set S.Lambda} (h : A ⊆ B) : S.Psi B ⊆ S.Psi A := by
  intro u hu
  refine ⟨hu.1, ?_⟩
  intro αk hαk
  exact hu.2 αk (h hαk)

/-- Utterance set of a mixed string. -/
noncomputable def utterancesOf (x : List S.Letter) : Set S.Lambda :=
  { αk | ∃ occ ∈ S.verbalOccs x, αk = (occ.α, VerbalOcc.time S occ) }

/-- Motivational consistency implies `π(x) ∈ ψ(A(x))` (§5.3.5). -/
theorem pi_mem_of_motivationalConsistency {x : List S.Letter}
    (h : S.MotivationalConsistency x) :
    S.pi x ∈ S.Psi (utterancesOf S x) := by
  refine ⟨h.1, ?_⟩
  intro αk hαk
  rcases hαk with ⟨occ, hocc, rfl⟩
  have hxrec := verbalOccs.reconstruct S x occ hocc
  have hpi : S.pi x =
      S.pi occ.pref ++ S.pi (Sum.inr occ.α :: occ.suff) := by
    rw [← hxrec]
    simpa [VerbalOcc.reconstruct] using
      (pi.map_append S occ.pref (Sum.inr occ.α :: occ.suff))
  have hα : S.pi (Sum.inr occ.α :: occ.suff) =
      S.base.pauseString (S.φM occ.α) ++ S.pi occ.suff := by
    simp only [pi, piGo]
    simpa using (pi.go_add_pending S (S.φM occ.α) 0 occ.suff)
  have hsplit : S.pi x =
      S.pi occ.pref ++ S.base.pauseString (S.φM occ.α) ++ S.pi occ.suff := by
    rw [hpi, hα, List.append_assoc]
  have hocc' := h.2.2 occ hocc
  refine ⟨h.1, hocc'.1, hocc'.2.1, ?_⟩
  refine ⟨S.pi occ.pref, S.pi occ.suff, hsplit, ?_, hocc'.2.2.1, hocc'.2.2.2⟩
  -- `VerbalOcc.time` is defined as `utteranceTime (π pref)`.
  rfl

end Psi

end MixedSystem
end Actions
\end{lstlisting}

\subsection{Promise bridge}\label{promise-bridge}

Assumptions (11)/(12) imply the abstract PromiseClosed / OffenseClosed conditions on O / O'.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.1 (11)--(12)}
Assumptions (11)--(12) imply the 1982 §7 conditions (a)/(b) on \(O\) and \(O'\).
\end{sourcequote}

\textbf{Theorem} (\texttt{O\_\allowbreak{}promise\allowbreak{}Closed}). For every sentence \(\alpha\) and time \(k\), the obligation set \(O(\alpha,k)\) satisfies the abstract right-closure condition used by the promise-CF development: if \(xy\in L\) and \(x\in O(\alpha,k)\), then \(xy\in O(\alpha,k)\).

\emph{Proof.} Assumption (11) gives right-closure whenever \(xy\) embeds in some member of \(L\). Taking empty outer extensions, \(xy\in L\) is such an embedding, so \(xy\in O(\alpha,k)\).

\textbf{Theorem} (\texttt{O\textquotesingle{}\_offenseClosed}). For every \(\alpha\) and \(k\), the prohibition set \(O'(\alpha,k)\) satisfies the abstract two-sided closure condition used by the offense-CF development: if \(xyz\in L\) and \(y\in O'(\alpha,k)\), then \(xyz\in O'(\alpha,k)\).

\emph{Proof.} Assumption (12) likewise closes under embeddings in \(L\); empty outer extensions reduce to the hypothesis \(xyz\in L\).

\medskip\noindent\textbf{\href{PromiseBridge.lean}{Actions/Mixed/PromiseBridge.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Mixed.MixedSystem
public import Actions.Promise.PromiseClosed
public import Actions.Promise.OffenseClosed
import Mathlib.Tactic

@[expose] public section

/-!
# Bridge from §5.1 assumptions (11)/(12) to abstract promise/offense closure
-/

namespace Actions
namespace MixedSystem

variable (S : MixedSystem)

/-- Assumption (11) implies condition (a) on each obligation set. -/
theorem O_promiseClosed (α : S.M) (k : ℕ) :
    S.base.PromiseClosed (S.O α k) := by
  intro x y hxy hx
  exact S.O_right_closed α k hx ⟨[], [], by simpa using hxy⟩

/-- Assumption (12) implies condition (b) on each prohibition set. -/
theorem O'_offenseClosed (α : S.M) (k : ℕ) :
    S.base.OffenseClosed (S.O' α k) := by
  intro x y z hxyz hy
  exact S.O'_embed_closed α k hy ⟨[], [], by simpa using hxyz⟩

end MixedSystem
end Actions
\end{lstlisting}

\newpage
\section{Promise closure and horizons}\label{promise-closure-and-horizons}

Section 7 studies structural properties of strings that fulfill or break a promise. Subsections follow import order: duration helpers and hats, then suffix/infix envelopes, proved Ch. 3 language facts (CF ∩ Regular), then the closure conditions and unconditional CF theorems.

\begin{figure}[H]
\centering
\includegraphics[max width=0.92\linewidth,keepaspectratio]{Actions-Promise-Promise-03a9e98d75.pdf}
\caption{Promise: Promise closure and horizons}
\end{figure}

\subsection{Minimum elementary duration}\label{minimum-elementary-duration}

The minimum positive elementary duration bounds string length from duration, which makes duration-bounded languages finite over a finite alphabet.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), §7}
Elementary durations \(\varphi(d)\) are positive. Their minimum on a finite alphabet yields a linear lower bound of string duration by length.
\end{sourcequote}

When the action alphabet is finite and nonempty, the minimum elementary duration (\texttt{minφ}) is the infimum of \(\varphi\) over all elementary actions.

\textbf{Theorem} (\texttt{minφ.\allowbreak{}pos}). This minimum is strictly positive. \emph{Proof.} It equals \(\varphi(d)\) for some action \(d\), and every elementary duration is positive by the action-system axioms.

\medskip\noindent\textbf{\href{minφ.lean}{Actions/Promise/minφ.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.ActionSystem
public import Mathlib.Algebra.Order.Archimedean.Real.Basic
public import Mathlib.Data.Finset.BooleanAlgebra
public import Mathlib.Data.Finset.Lattice.Fold
public import Mathlib.Data.Fintype.Defs
import Mathlib.Tactic

@[expose] public section

/-!
# Minimum elementary duration
-/

namespace Actions
namespace ActionSystem

variable (A : ActionSystem)

noncomputable def minφ [Fintype A.D] [Nonempty A.D] : ℝ :=
  Finset.univ.inf' Finset.univ_nonempty A.φ

namespace minφ
theorem pos [Fintype A.D] [Nonempty A.D] : 0 < A.minφ := by
  obtain ⟨d, -, hd⟩ := Finset.exists_mem_eq_inf' Finset.univ_nonempty A.φ
  simpa [minφ, hd] using A.φ_pos d
end minφ

end ActionSystem
end Actions
\end{lstlisting}

\subsection{String duration}\label{string-duration}

Promise and offense horizons are stated in terms of string duration. The definition, additivity/nonnegativity lemmas, and the finite-alphabet bound used by the regular-envelope arguments live here.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~144--145, 159--160}
Elementary durations \(\varphi:D\to\mathbb{R}_{>0}\) extend additively to strings; horizons are expressed with \(\varphi(x)\) for \(x\in\hat T\) or \(\hat U\). Over a finite alphabet, strings of bounded duration form a finite set.
\end{sourcequote}

The duration of a string (\texttt{string\allowbreak{}Duration}) is the sum of the durations of its letters. The empty string has duration zero (\texttt{string\allowbreak{}Duration\_\allowbreak{}nil}); prepending a letter \(d\) adds \(\varphi(d)\) (\texttt{string\allowbreak{}Duration\_\allowbreak{}cons}).

\textbf{Theorem} (\texttt{string\allowbreak{}Duration\_\allowbreak{}pause\allowbreak{}String}). A pause string of length \(n\) has duration \(n\). \emph{Proof.} Induction on \(n\), using \(\varphi(\#)=1\).

\textbf{Theorem} (\texttt{string\allowbreak{}Duration.\allowbreak{}append}). Duration is additive under concatenation: \(\varphi(xy)=\varphi(x)+\varphi(y)\). \emph{Proof.} Induction on \(x\).

\textbf{Theorem} (\texttt{string\allowbreak{}Duration.\allowbreak{}nil\_\allowbreak{}not\_\allowbreak{}pos}). The empty string does not have strictly positive duration.

\textbf{Theorem} (\texttt{string\allowbreak{}Duration.\allowbreak{}nonneg}). Duration is always nonnegative. \emph{Proof.} Induction, using positivity of elementary durations.

\textbf{Theorem} (\texttt{string\allowbreak{}Duration.\allowbreak{}pos\_\allowbreak{}of\_\allowbreak{}ne\_\allowbreak{}nil}). Every nonempty string has strictly positive duration. \emph{Proof.} The head letter contributes a positive amount and the remainder is nonnegative.

\textbf{Theorem} (\texttt{le\_\allowbreak{}string\allowbreak{}Duration\_\allowbreak{}length}). For a finite nonempty alphabet, \(|x|\cdot\min\varphi\le\varphi(x)\). \emph{Proof.} Induction, using that \(\min\varphi\) lower-bounds every elementary duration.

\textbf{Theorem} (\texttt{finite\_\allowbreak{}bounded\_\allowbreak{}duration}). For any real bound \(M\), only finitely many strings have duration at most \(M\). \emph{Proof.} If \(M<0\) the set is empty. Otherwise length is bounded by a function of \(M/\min\varphi\), and there are finitely many strings of bounded length over a finite alphabet.

\medskip\noindent\textbf{\href{stringDuration.lean}{Actions/Promise/stringDuration.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Promise.minφ
public import Mathlib.Data.Set.Finite.List
import Mathlib.Tactic

@[expose] public section

/-!
# String duration
-/

namespace Actions
namespace ActionSystem

variable (A : ActionSystem)

/-- Duration of a composite string (sum of elementary durations). -/
noncomputable def stringDuration (u : List A.D) : ℝ :=
  (u.map A.φ).sum

@[simp] theorem stringDuration_nil :
    A.stringDuration [] = 0 := by
  simp [stringDuration]

@[simp] theorem stringDuration_cons (d : A.D) (u : List A.D) :
    A.stringDuration (d :: u) = A.φ d + A.stringDuration u := by
  simp [stringDuration]

theorem stringDuration_pauseString (n : ℕ) :
    A.stringDuration (A.pauseString n) = n := by
  induction n with
  | zero => simp [pauseString]
  | succ n ih =>
      calc
        A.stringDuration (A.pauseString (n + 1))
            = A.stringDuration (A.pause :: A.pauseString n) := by
              simp [pauseString, List.replicate_succ]
        _ = A.φ A.pause + A.stringDuration (A.pauseString n) := by
              simp [stringDuration]
        _ = 1 + A.stringDuration (A.pauseString n) := by rw [A.φ_pause]
        _ = 1 + (n : ℝ) := by rw [ih]
        _ = ((n + 1 : ℕ) : ℝ) := by push_cast; ring

namespace stringDuration

theorem nil_not_pos : ¬ (0 < A.stringDuration []) := by
  simp [stringDuration]

theorem append (x y : List A.D) :
    A.stringDuration (x ++ y) = A.stringDuration x + A.stringDuration y := by
  induction x with
  | nil => simp [stringDuration]
  | cons d x ih =>
      rw [List.cons_append, stringDuration_cons, stringDuration_cons, ih]
      ring

theorem nonneg (x : List A.D) : 0 ≤ A.stringDuration x := by
  induction x with
  | nil => simp [stringDuration]
  | cons d x ih =>
      have hφ := A.φ_pos d
      rw [stringDuration_cons]
      linarith

theorem pos_of_ne_nil {x : List A.D} (hx : x ≠ []) :
    0 < A.stringDuration x := by
  match x with
  | [] => cases hx rfl
  | d :: x =>
      have hφ := A.φ_pos d
      have h := stringDuration.nonneg A x
      rw [stringDuration_cons]
      linarith

end stringDuration

theorem le_stringDuration_length [Fintype A.D] [Nonempty A.D] (x : List A.D) :
    (x.length : ℝ) * A.minφ ≤ A.stringDuration x := by
  induction x with
  | nil => simp [stringDuration]
  | cons d x ih =>
      have hd : A.minφ ≤ A.φ d := Finset.inf'_le _ (Finset.mem_univ d)
      rw [List.length_cons, stringDuration_cons]
      push_cast
      nlinarith

theorem finite_bounded_duration [Fintype A.D] [Nonempty A.D] (M : ℝ) :
    { x : List A.D | A.stringDuration x ≤ M }.Finite := by
  classical
  by_cases hM : M < 0
  · have : { x : List A.D | A.stringDuration x ≤ M } = ∅ := by
      ext x
      simp only [Set.mem_ofPred_eq, Set.mem_empty_iff_false, iff_false]
      intro hx
      have := stringDuration.nonneg A x
      linarith
    simp [this]
  · have hmin := minφ.pos A
    let N : ℕ := Nat.floor (M / A.minφ) + 1
    have hsub : { x : List A.D | A.stringDuration x ≤ M } ⊆
        { x : List A.D | x.length < N } := by
      intro x hx
      have hle : (x.length : ℝ) * A.minφ ≤ M :=
        le_trans (A.le_stringDuration_length x) hx
      have hdiv : (x.length : ℝ) ≤ M / A.minφ := (le_div_iff₀ hmin).mpr hle
      have : (x.length : ℝ) < (N : ℝ) := by
        have := lt_of_le_of_lt hdiv (Nat.lt_floor_add_one (M / A.minφ))
        simpa [N] using this
      exact_mod_cast this
    exact (List.finite_length_lt A.D N).subset hsub

end ActionSystem
end Actions
\end{lstlisting}

\subsection{Minimal fulfilling strings}\label{minimal-fulfilling-strings}

\(\hat T\) collects strings that fulfill a promise at their termination but not before. The motivational horizon \(h(T)\) is the supremum of their durations; \texttt{Finite\allowbreak{}Horizon} packages finiteness of that bound.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~159--160}
We say \(x\in T\) \emph{only satisfies} the promise if \(x=x_1x_2\) with \(\varphi(x_2)>0\) implies \(x_1\notin T\). Let \(\hat T\) be the set of all such strings, and \(h(T)=\max\{\varphi(x):x\in\hat T\}\) the motivational horizon.
\end{sourcequote}

For a set \(T\) of fulfilling strings, the minimal fulfilling set \(\hat T\) (\texttt{Hat\allowbreak{}T}) consists of those \(x\in T\) that have no proper prefix still in \(T\) obtained by splitting off a positive-duration suffix.

\textbf{Theorem} (\texttt{Hat\allowbreak{}T.\allowbreak{}subset}). \(\hat T\subseteq T\). \emph{Proof.} Immediate from the definition.

\textbf{Theorem} (\texttt{Hat\allowbreak{}T.\allowbreak{}exists\_\allowbreak{}prefix}). Every member of \(T\) has a prefix in \(\hat T\). \emph{Proof.} Induct on string length. If \(x\) itself has no positive-duration proper prefix in \(T\), it lies in \(\hat T\). Otherwise some proper prefix \(x_1\in T\) is shorter, and the inductive hypothesis supplies a minimal prefix of \(x_1\), hence of \(x\).

The horizon of \(T\) (\texttt{horizon}) is the supremum of durations of members of \(\hat T\). Finite horizon (\texttt{Finite\allowbreak{}Horizon}) means some real \(M\) bounds all those durations.

\medskip\noindent\textbf{\href{HatT.lean}{Actions/Promise/HatT.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Promise.stringDuration
public import Mathlib.Order.ConditionallyCompleteLattice.Basic
import Mathlib.Tactic

@[expose] public section

/-!
# Minimal fulfilling strings \(\hat T\) and finite horizons
-/

namespace Actions
namespace ActionSystem

variable (A : ActionSystem)

/-- Minimal fulfilling strings: in \(T\), with no nonempty positive-duration
proper prefix still in \(T\). -/
def HatT (T : Set (List A.D)) : Set (List A.D) :=
  { x ∈ T |
      ∀ x₁ x₂, x = x₁ ++ x₂ → 0 < A.stringDuration x₂ → x₁ ∉ T }

namespace HatT

theorem subset (T : Set (List A.D)) : A.HatT T ⊆ T := fun _ hx => hx.1

theorem exists_prefix {T : Set (List A.D)} {x : List A.D}
    (hx : x ∈ T) : ∃ u v, x = u ++ v ∧ u ∈ A.HatT T := by
  have : ∀ n : ℕ, ∀ x : List A.D, x.length = n → x ∈ T →
      ∃ u v, x = u ++ v ∧ u ∈ A.HatT T := by
    intro n
    induction n using Nat.strong_induction_on with
    | h n ih =>
      intro x hlen hx
      by_cases hhat :
          ∀ x₁ x₂, x = x₁ ++ x₂ → 0 < A.stringDuration x₂ → x₁ ∉ T
      · exact ⟨x, [], by simp, ⟨hx, hhat⟩⟩
      · push Not at hhat
        rcases hhat with ⟨x₁, x₂, rfl, hpos, hx₁⟩
        have hx₂ : x₂ ≠ [] := fun h => by simp [h, stringDuration] at hpos
        have hlen₁ : x₁.length < n := by
          rw [← hlen, List.length_append]
          have : 0 < x₂.length := List.length_pos_of_ne_nil hx₂
          omega
        rcases ih _ hlen₁ x₁ rfl hx₁ with ⟨u, v, rfl, hu⟩
        exact ⟨u, v ++ x₂, by simp [List.append_assoc], hu⟩
  exact this x.length x rfl hx

end HatT

noncomputable def horizon (T : Set (List A.D)) : WithTop ℝ :=
  sSup ((A.stringDuration ·) '' A.HatT T)

def FiniteHorizon (T : Set (List A.D)) : Prop :=
  ∃ M : ℝ, ∀ x ∈ A.HatT T, A.stringDuration x ≤ M

end ActionSystem
end Actions
\end{lstlisting}

\subsection{First offenses}\label{first-offenses}

\(\hat U\) collects factor-minimal first offenses in breaking strings. Finite max duration on \(\hat U\) is \texttt{Finite\allowbreak{}Offense\allowbreak{}Horizon}. The offense CF theorem uses the infix envelope of \(\hat U\), not a prefix-only reading.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~160--161}
If \(z\in U\) breaks a promise, a \emph{first offense} is a factor-minimal positive- duration infix of \(z\) that still lies in \(U\). Let \(\hat U\) be the set of all first offenses, and \(k(U)=\max\{\varphi(x):x\in\hat U\}\).
\end{sourcequote}

For a set \(U\) of breaking (offense) strings, the first-offense set \(\hat U\) (\texttt{Hat\allowbreak{}U}) consists of those \(v\in U\) that are \emph{factor-minimal}: no proper positive-duration infix of \(v\) still lies in \(U\).

\textbf{Theorem} (\texttt{Hat\allowbreak{}U.\allowbreak{}subset}). \(\hat U\subseteq U\). \emph{Proof.} Immediate.

\textbf{Theorem} (\texttt{Hat\allowbreak{}U.\allowbreak{}exists\_\allowbreak{}factor}). Every member of \(U\) factors as \(x\,v\,z\) with \(v\in\hat U\). \emph{Proof.} Strong induction on length: if the string is not factor-minimal, a strictly shorter positive-duration infix in \(U\) supplies a first offense by induction.

Finite offense horizon (\texttt{Finite\allowbreak{}Offense\allowbreak{}Horizon}) means some real bounds all durations of first offenses. Under a finite nonempty alphabet this implies \(\hat U\) is finite. Offense-primality (\texttt{Offense\allowbreak{}Prime}) is recorded as a 1973 side condition but is unused by the offense CF theorem.

\medskip\noindent\textbf{\href{HatU.lean}{Actions/Promise/HatU.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Promise.stringDuration
import Mathlib.Tactic

@[expose] public section

/-!
# Factor-minimal first offenses \(\hat U\) and finite offense horizons

Following Nowakowska 1973 §5.3.3 / 1982 §7: a first offense is a member of
`U` with no proper positive-duration factor still in `U`.
-/

namespace Actions
namespace ActionSystem

variable (A : ActionSystem)

/-- Factor-minimal first offenses: `v ∈ U` with no proper positive-duration
infix still in `U`. -/
def HatU (U : Set (List A.D)) : Set (List A.D) :=
  { v ∈ U |
      ∀ x y z, v = x ++ y ++ z →
        0 < A.stringDuration x + A.stringDuration z → y ∉ U }

namespace HatU

theorem subset (U : Set (List A.D)) : A.HatU U ⊆ U := fun _ hx => hx.1

private theorem length_lt_of_pos_sides {x y z : List A.D}
    (hpos : 0 < A.stringDuration x + A.stringDuration z) :
    y.length < (x ++ y ++ z).length := by
  have hxz : x ≠ [] ∨ z ≠ [] := by
    by_contra h
    push Not at h
    rcases h with ⟨hx0, hz0⟩
    subst hx0; subst hz0
    simp [stringDuration] at hpos
  simp only [List.length_append]
  cases hxz with
  | inl hx0 =>
      have := List.length_pos_of_ne_nil hx0
      omega
  | inr hz0 =>
      have := List.length_pos_of_ne_nil hz0
      omega

/-- Every member of `U` factors as `x ++ v ++ z` with `v` factor-minimal. -/
theorem exists_factor {U : Set (List A.D)} {w : List A.D}
    (hw : w ∈ U) : ∃ x v z, w = x ++ v ++ z ∧ v ∈ A.HatU U := by
  have : ∀ n : ℕ, ∀ w : List A.D, w.length = n → w ∈ U →
      ∃ x v z, w = x ++ v ++ z ∧ v ∈ A.HatU U := by
    intro n
    induction n using Nat.strong_induction_on with
    | h n ih =>
      intro w hlen hw
      by_cases hhat :
          ∀ x y z, w = x ++ y ++ z →
            0 < A.stringDuration x + A.stringDuration z → y ∉ U
      · exact ⟨[], w, [], by simp, ⟨hw, hhat⟩⟩
      · push Not at hhat
        rcases hhat with ⟨x, y, z, rfl, hpos, hy⟩
        have hlen_y : y.length < n := by
          rw [← hlen]
          exact length_lt_of_pos_sides (A := A) hpos
        rcases ih _ hlen_y y rfl hy with ⟨x', v, z', rfl, hv⟩
        exact ⟨x ++ x', v, z' ++ z, by simp [List.append_assoc], hv⟩
  exact this w.length w rfl hw

/-- Under a duration bound, \(\hat U\) is finite. -/
theorem finite_of_horizon [Fintype A.D] [Nonempty A.D]
    {U : Set (List A.D)} {M : ℝ}
    (hM : ∀ x ∈ A.HatU U, A.stringDuration x ≤ M) :
    (A.HatU U).Finite :=
  (A.finite_bounded_duration M).subset fun _ hx => hM _ hx

end HatU

def FiniteOffenseHorizon (U : Set (List A.D)) : Prop :=
  ∃ M : ℝ, ∀ x ∈ A.HatU U, A.stringDuration x ≤ M

/-- Primality: membership is inherited by a nonempty factor split (1973). -/
def OffensePrime (U : Set (List A.D)) : Prop :=
  ∀ {u v : List A.D}, u ++ v ∈ U → u ∈ U ∨ v ∈ U

end ActionSystem
end Actions
\end{lstlisting}

\subsection{Promise suffix language}\label{promise-suffix-language}

The regular envelope \(C=\{uv:u\in\hat T\}\) is the Myhill--Nerode object used to prove positive promise CF: under finite horizon it is regular, and \(T=L\cap C\) when condition (a) holds.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.3.2}
The suffix language \(C=\{uv:u\in\bar O\}\) is regular by Myhill--Nerode (finite horizon ⇒ finitely many short non-members), and the fulfilling set meets \(D_+^*\cap C\).
\end{sourcequote}

The promise suffix language of \(T\) (\texttt{promise\allowbreak{}Suffix\allowbreak{}Lang}) consists of all strings that begin with some minimal fulfiller from \(\hat T\) (arbitrary continuation afterward).

\textbf{Theorem} (\texttt{promise\allowbreak{}Suffix\allowbreak{}Lang.\allowbreak{}suffix\_\allowbreak{}closed}). The language is closed under appending an arbitrary suffix. \emph{Proof.} If \(x=uv\) with \(u\in\hat T\), then \(xy=u(vy)\).

\textbf{Theorem} (\texttt{promise\allowbreak{}Suffix\allowbreak{}Lang.\allowbreak{}none\_\allowbreak{}of\_\allowbreak{}long}). If every minimal fulfiller has duration at most \(M\), and \(x\) lies outside the suffix language with \(\varphi(x)>M\), then no extension \(xy\) enters the language. \emph{Proof.} Any factorization through a minimal fulfiller \(u\) would force either \(x\) itself to begin with a short enough minimal fulfiller (contradicting exclusion) or a duration contradiction via additivity.

\textbf{Theorem} (\texttt{promise\allowbreak{}Suffix\allowbreak{}Lang.\allowbreak{}is\allowbreak{}Regular}). Under finite horizon (and a finite nonempty alphabet), the promise suffix language is regular. \emph{Proof.} Myhill--Nerode: left quotients of strings fall into finitely many classes---those already in the language (quotient universal), those longer than the horizon and outside it (quotient empty), and those of duration at most the horizon (finitely many such strings, each contributing one quotient).

\medskip\noindent\textbf{\href{promiseSuffixLang.lean}{Actions/Promise/promiseSuffixLang.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Promise.HatT
public import Mathlib.Computability.ContextFreeGrammar
public import Mathlib.Computability.MyhillNerode
import Mathlib.Tactic

@[expose] public section

/-!
# Regular suffix envelope of \(\hat T\)
-/

open scoped Computability

namespace Actions
namespace ActionSystem

variable (A : ActionSystem)

def promiseSuffixLang (T : Set (List A.D)) : Language A.D :=
  { x | ∃ u ∈ A.HatT T, ∃ v : List A.D, x = u ++ v }

namespace promiseSuffixLang

theorem suffix_closed {T : Set (List A.D)}
    {x y : List A.D} (hx : x ∈ A.promiseSuffixLang T) :
    x ++ y ∈ A.promiseSuffixLang T := by
  rcases hx with ⟨u, hu, v, rfl⟩
  exact ⟨u, hu, v ++ y, by simp [List.append_assoc]⟩

theorem none_of_long {T : Set (List A.D)} {M : ℝ}
    (hFin : ∀ z ∈ A.HatT T, A.stringDuration z ≤ M)
    {x : List A.D} (hxC : x ∉ A.promiseSuffixLang T)
    (hxM : M < A.stringDuration x) (y : List A.D) :
    x ++ y ∉ A.promiseSuffixLang T := by
  intro h
  rcases h with ⟨u, hu, v, hv⟩
  have huM := hFin u hu
  rcases List.append_eq_append_iff.mp hv with (⟨w, hu_eq, _⟩ | ⟨w, hx_eq, _⟩)
  · subst hu_eq
    by_cases hw0 : w = []
    · subst hw0
      have : x ∈ A.HatT T := by simpa using hu
      exact hxC ⟨x, this, [], by simp⟩
    · have hwpos := stringDuration.pos_of_ne_nil A hw0
      have hdur := stringDuration.append A x w
      linarith
  · subst hx_eq
    exact hxC ⟨u, hu, w, rfl⟩

theorem isRegular [Fintype A.D] [Nonempty A.D]
    {T : Set (List A.D)} (hFin : A.FiniteHorizon T) :
    Language.IsRegular (A.promiseSuffixLang T) := by
  classical
  rcases hFin with ⟨M, hM⟩
  let Short : Set (List A.D) := { x | A.stringDuration x ≤ M }
  have hShort : Short.Finite := A.finite_bounded_duration M
  refine Language.IsRegular.of_finite_range_leftQuotient ?_
  let candidates : Set (Language A.D) :=
    {(⊤ : Language A.D), (⊥ : Language A.D)} ∪
      (A.promiseSuffixLang T).leftQuotient '' Short
  have hfin : candidates.Finite :=
    (Set.toFinite {(⊤ : Language A.D), (⊥ : Language A.D)}).union (hShort.image _)
  refine hfin.subset ?_
  intro L hL
  rcases hL with ⟨x, rfl⟩
  by_cases hx : x ∈ A.promiseSuffixLang T
  · refine Or.inl (Or.inl ?_)
    ext y
    constructor
    · intro; trivial
    · intro
      exact promiseSuffixLang.suffix_closed A hx
  · by_cases hxM : A.stringDuration x ≤ M
    · exact Or.inr ⟨x, hxM, rfl⟩
    · refine Or.inl (Or.inr ?_)
      push Not at hxM
      ext y
      constructor
      · intro hy
        have : x ++ y ∈ A.promiseSuffixLang T := by
          simpa [Language.mem_leftQuotient] using hy
        exact (promiseSuffixLang.none_of_long A hM hx hxM y this).elim
      · intro hy; exact hy.elim

end promiseSuffixLang

end ActionSystem
end Actions
\end{lstlisting}

\subsection{Classical language facts (proved)}\label{classical-language-facts-proved}

The promise and offense CF theorems use two classical formal-language facts: every regular language over a finite alphabet is context-free, and CF languages are closed under intersection with regular languages. Both are proved in Lean in this repository (Bar-Hillel grammar × DFA product), not left as hypotheses.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), Ch. 3}
Regular languages are context-free (over a finite alphabet), and the context-free languages are closed under intersection with regular languages. The 1973 §5.3 arguments invoke these facts when identifying fulfilling/breaking sets with \(L\cap C\) for a regular envelope \(C\). In this formalization both facts are machine-checked Lean theorems (\texttt{Language.\allowbreak{}Is\allowbreak{}Context\allowbreak{}Free.\allowbreak{}inter\_\allowbreak{}regular} / \texttt{Regular\allowbreak{}Implies\allowbreak{}CF}), not hypotheses.
\end{sourcequote}

Two classical language-theoretic facts are proved for the promise and offense arguments (formerly threaded as named hypotheses).

Regular-implies-context-free (\texttt{Regular\allowbreak{}Implies\allowbreak{}CF}) states that every regular language over a finite alphabet is context-free. Context-free-meet-regular (\texttt{CF\allowbreak{}Inter\allowbreak{}Regular}) states that the intersection of a context-free language with a regular language is again context-free. Both theorems are proved in \texttt{Actions.\allowbreak{}Promise.\allowbreak{}CF\allowbreak{}Inter\allowbreak{}Regular} via the Bar-Hillel grammar × DFA product, and are invoked by name from \texttt{Promise\allowbreak{}Closed.\allowbreak{}is\allowbreak{}Context\allowbreak{}Free} / \texttt{Offense\allowbreak{}Closed.\allowbreak{}is\allowbreak{}Context\allowbreak{}Free} without remaining as open assumptions.

\medskip\noindent\textbf{\href{LanguageHypotheses.lean}{Actions/Promise/LanguageHypotheses.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Promise.CFInterRegular

@[expose] public section

/-!
# Classical Ch. 3 language facts for promise/offense CF

These were formerly named hypotheses (`def … : Prop`) threaded through
`PromiseClosed.isContextFree` / `OffenseClosed.isContextFree`. They are now
theorems, proved in `Actions.Promise.CFInterRegular` by the Bar-Hillel
grammar × DFA product construction.
-/

namespace Actions
namespace ActionSystem

open scoped Computability

/-- Classical Ch. 3 fact: over a finite alphabet every regular language is
context-free. (The finiteness assumption is necessary: a context-free grammar
has finitely many rules, so it mentions only finitely many terminals.) -/
theorem RegularImpliesCF (α : Type*) [Finite α] (L : Language α)
    (hL : Language.IsRegular L) : Language.IsContextFree L :=
  hL.isContextFree

/-- Classical Ch. 3 fact (Bar-Hillel): CF languages are closed under
intersection with regular languages. -/
theorem CFInterRegular (α : Type*) (L R : Language α)
    (hL : Language.IsContextFree L) (hR : Language.IsRegular R) :
    Language.IsContextFree (L ⊓ R) :=
  hL.inter_regular hR

end ActionSystem
end Actions
\end{lstlisting}

\subsection{Promise closed}\label{promise-closed}

Condition (a) is right-closure of fulfilling strings under admissible continuation. Together with a finite horizon and CF \(L\), it yields the positive promise CF theorem (1973 Thm 1 / 1982 §7).

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~159--160}
\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  if \(xy\in L\), then \(x\in T\) implies \(xy\in T\).
\end{enumerate}

\textbf{THEOREM.} Suppose that \(L\) is a context free language, and that \(T\subseteq L\) satisfies condition (a). If \(h(T)<\infty\), then \(T\) is also a context free language.
\end{sourcequote}

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.3.2}
Thm 1: under finite horizon, \(O_{(\alpha,k)}\) is context-free via \(O=D_+^*\cap C\) with \(C\) regular.
\end{sourcequote}

Promise closure (\texttt{Promise\allowbreak{}Closed}, condition (a)) asserts that if \(x\in T\) and the concatenation \(xy\) is admissible, then \(xy\in T\): fulfillment is preserved under admissible right continuation.

\textbf{Theorem} (\texttt{Promise\allowbreak{}Closed.\allowbreak{}mono}). Closure applied to admissible \(xy\) with \(x\in T\) yields \(xy\in T\). \emph{Proof.} That is the defining universal property.

\textbf{Theorem} (\texttt{Promise\allowbreak{}Closed.\allowbreak{}eq\_\allowbreak{}L\_\allowbreak{}inter\_\allowbreak{}suffix}). If \(T\subseteq L\) is promise-closed, then \(T=L\cap C\) where \(C\) is the promise suffix language of \(T\). \emph{Proof.} Every \(x\in T\) has a minimal prefix in \(\hat T\), so \(x\in C\) and \(x\in L\). Conversely, if \(x\in L\cap C\) then \(x=uv\) with \(u\in\hat T\subseteq T\), and closure upgrades \(u\) along the admissible continuation \(v\).

\textbf{Theorem} (\texttt{Promise\allowbreak{}Closed.\allowbreak{}is\allowbreak{}Context\allowbreak{}Free}, positive promise CF). If \(T\subseteq L\) is promise-closed with finite horizon and \(L\) is context-free, then \(T\) is context-free. \emph{Proof.} Write \(T=L\cap C\) as above; \(C\) is regular by the finite-horizon argument; the proved CF ∩ Regular theorem finishes the proof. No external language hypothesis remains.

\medskip\noindent\textbf{\href{PromiseClosed.lean}{Actions/Promise/PromiseClosed.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Promise.HatT
public import Actions.Promise.promiseSuffixLang
public import Actions.Promise.LanguageHypotheses
public import Mathlib.Computability.ContextFreeGrammar
import Mathlib.Tactic

@[expose] public section

/-!
# Condition (a): promise closure and positive CF
-/

open scoped Computability

namespace Actions
namespace ActionSystem

variable (A : ActionSystem)

/-- Condition (a): fulfilling strings are closed under admissible right
continuation. -/
def PromiseClosed (T : Set (List A.D)) : Prop :=
  ∀ {x y : List A.D}, x ++ y ∈ A.L → x ∈ T → x ++ y ∈ T

namespace PromiseClosed

theorem mono {T : Set (List A.D)}
    (ha : A.PromiseClosed T) {x y : List A.D}
    (hxy : x ++ y ∈ A.L) (hx : x ∈ T) : x ++ y ∈ T :=
  ha hxy hx

theorem eq_L_inter_suffix {T : Set (List A.D)}
    (hSub : T ⊆ A.L) (ha : A.PromiseClosed T) :
    T = A.L ∩ A.promiseSuffixLang T := by
  ext x
  constructor
  · intro hx
    refine ⟨hSub hx, ?_⟩
    rcases HatT.exists_prefix A hx with ⟨u, v, rfl, hu⟩
    exact ⟨u, hu, v, rfl⟩
  · intro ⟨hxL, hxC⟩
    rcases hxC with ⟨u, hu, v, rfl⟩
    exact ha hxL hu.1

/-- Positive promise CF (1982 §7 / 1973 Thm 1). Palomar novel reconstruction. -/
theorem isContextFree [Fintype A.D] [Nonempty A.D]
    {T : Set (List A.D)}
    (hSub : T ⊆ A.L) (ha : A.PromiseClosed T) (hFin : A.FiniteHorizon T)
    (hL : Language.IsContextFree (A.L : Language A.D)) :
    Language.IsContextFree (T : Language A.D) := by
  have hCreg := promiseSuffixLang.isRegular A hFin
  have hEq : (T : Language A.D) =
      (A.L : Language A.D) ⊓ A.promiseSuffixLang T := by
    change (T : Set _) = (A.L ∩ A.promiseSuffixLang T : Set _)
    exact PromiseClosed.eq_L_inter_suffix A hSub ha
  rw [hEq]
  exact hL.inter_regular hCreg

end PromiseClosed

end ActionSystem
end Actions
\end{lstlisting}

\subsection{Offense suffix language}\label{offense-suffix-language}

The regular infix envelope of factor-minimal first offenses plays the same role for negative promises as \texttt{promise\allowbreak{}Suffix\allowbreak{}Lang} does for positive ones.

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.3.3}
Under finite max \(\varphi\) on first offenses, the language of strings that contain a first offense as a contiguous infix is regular by a Myhill--Nerode argument (finite union over the finite set \(\hat U\)).
\end{sourcequote}

The offense infix envelope of \(U\) (\texttt{offense\allowbreak{}Suffix\allowbreak{}Lang} / \texttt{offense\allowbreak{}Infix\allowbreak{}Lang}) consists of all strings that contain some factor-minimal first offense from \(\hat U\) as a contiguous infix.

\textbf{Theorem} (\texttt{offense\allowbreak{}Suffix\allowbreak{}Lang.\allowbreak{}is\allowbreak{}Regular}). Under finite offense horizon (finite nonempty alphabet), the offense infix envelope is regular. \emph{Proof.} \(\hat U\) is finite; each fixed-infix language is regular by a finite Myhill--Nerode partition on right takes of length at most \(|v|\); a finite union of regular languages is regular.

\medskip\noindent\textbf{\href{offenseSuffixLang.lean}{Actions/Promise/offenseSuffixLang.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Promise.HatU
public import Mathlib.Computability.ContextFreeGrammar
public import Mathlib.Computability.MyhillNerode
public import Mathlib.Data.List.DropRight
import Mathlib.Tactic

@[expose] public section

/-!
# Regular infix envelope of factor-minimal \(\hat U\)

`offenseSuffixLang U` is the set of strings containing some factor-minimal
first offense `v ∈ HatU U` as a contiguous infix. (The name is historical:
before `HatU` became factor-minimal the envelope was a suffix extension.)

Under a finite offense horizon `HatU U` is finite, so the envelope is a finite
union of languages `containsInfix v`, each of which has finitely many left
quotients and is therefore regular by Myhill–Nerode.
-/

open scoped Computability

namespace Actions
namespace ActionSystem

variable (A : ActionSystem)

/-- Infix envelope of first offenses (historical name `offenseSuffixLang`). -/
def offenseSuffixLang (U : Set (List A.D)) : Language A.D :=
  { x | ∃ pref v suff, v ∈ A.HatU U ∧ x = pref ++ v ++ suff }

/-- Descriptive alias for `offenseSuffixLang`. -/
abbrev offenseInfixLang (U : Set (List A.D)) : Language A.D :=
  A.offenseSuffixLang U

namespace offenseSuffixLang

/-! ### Strings containing one fixed infix -/

/-- Strings containing a fixed list `v` as a contiguous infix. -/
def containsInfix (v : List A.D) : Language A.D :=
  { x | ∃ a b : List A.D, x = a ++ v ++ b }

theorem mem_containsInfix {v x : List A.D} :
    x ∈ containsInfix A v ↔ ∃ a b : List A.D, x = a ++ v ++ b := Iff.rfl

/-- Containing `v` is preserved by extending on either side. -/
theorem containsInfix_append {v x : List A.D}
    (hx : x ∈ containsInfix A v) (y z : List A.D) :
    y ++ x ++ z ∈ containsInfix A v := by
  rcases hx with ⟨a, b, rfl⟩
  exact ⟨y ++ a, b ++ z, by simp [List.append_assoc]⟩

private theorem rdrop_append_rtake (x : List A.D) (n : ℕ) :
    x.rdrop n ++ x.rtake n = x :=
  List.take_append_drop _ _

private theorem length_rtake_le (x : List A.D) (n : ℕ) :
    (x.rtake n).length ≤ n := by
  simp only [List.rtake, List.length_drop]
  omega

/-- Key lemma: if `x` does not yet contain `v`, then whether `x ++ y` contains
`v` depends only on the last `|v|` letters of `x`. -/
theorem append_mem_containsInfix_iff_rtake {v x : List A.D}
    (hx : x ∉ containsInfix A v) (y : List A.D) :
    x ++ y ∈ containsInfix A v ↔
      x.rtake v.length ++ y ∈ containsInfix A v := by
  constructor
  · rintro ⟨a, b, hab⟩
    rw [List.append_assoc] at hab
    -- Compare the cut `x | y` with the cut `a | v ++ b`.
    rcases List.append_eq_append_iff.mp hab with ⟨a', rfl, rfl⟩ | ⟨c, rfl, hc⟩
    · -- The occurrence of `v` starts at or after the end of `x`.
      exact ⟨x.rtake v.length ++ a', b, by simp [List.append_assoc]⟩
    · -- The occurrence starts inside `x = a ++ c`; compare `v | b` with `c | y`.
      rcases List.append_eq_append_iff.mp hc with ⟨e, rfl, rfl⟩ | ⟨e, rfl, rfl⟩
      · -- It also ends inside `x`, contradicting `hx`.
        exact (hx ⟨a, e, by simp [List.append_assoc]⟩).elim
      · -- It straddles the cut: `v = c ++ e`, and `c` is a suffix of `x` of
        -- length at most `|v|`, so it survives in `x.rtake |v|`.
        have hrtake : (a ++ c).rtake (c ++ e).length =
            a.drop (a.length - e.length) ++ c := by
          have hlen : (a ++ c).length - (c ++ e).length =
              a.length - e.length := by
            simp only [List.length_append]
            omega
          rw [List.rtake, hlen, List.drop_append_of_le_length (by omega)]
        exact ⟨a.drop (a.length - e.length), b, by
          rw [hrtake]; simp [List.append_assoc]⟩
  · intro h
    have h' := containsInfix_append A h (x.rdrop v.length) []
    rwa [List.append_nil, ← List.append_assoc, rdrop_append_rtake] at h'

/-- Once `x` contains `v`, every continuation does. -/
theorem leftQuotient_eq_top {v x : List A.D} (hx : x ∈ containsInfix A v) :
    (containsInfix A v).leftQuotient x = ⊤ := by
  ext y
  constructor
  · intro _; trivial
  · intro _
    have h := containsInfix_append A hx [] y
    rw [List.nil_append] at h
    exact (Language.mem_leftQuotient x y).mpr h

/-- If `x` does not contain `v`, its left quotient agrees with that of its
last `|v|` letters. -/
theorem leftQuotient_eq_rtake {v x : List A.D} (hx : x ∉ containsInfix A v) :
    (containsInfix A v).leftQuotient x =
      (containsInfix A v).leftQuotient (x.rtake v.length) := by
  ext y
  rw [Language.mem_leftQuotient, Language.mem_leftQuotient]
  exact append_mem_containsInfix_iff_rtake A hx y

/-- `containsInfix v` is regular: its left quotients are `⊤` or the quotient by
one of the finitely many strings of length at most `|v|`. -/
theorem containsInfix_isRegular [Finite A.D] (v : List A.D) :
    (containsInfix A v).IsRegular := by
  refine Language.IsRegular.of_finite_range_leftQuotient ?_
  have hBound : { w : List A.D | w.length ≤ v.length }.Finite :=
    List.finite_length_le A.D v.length
  refine ((Set.finite_singleton (⊤ : Language A.D)).union
    (hBound.image (containsInfix A v).leftQuotient)).subset ?_
  rintro _ ⟨x, rfl⟩
  by_cases hx : x ∈ containsInfix A v
  · exact Or.inl (leftQuotient_eq_top A hx)
  · exact Or.inr ⟨x.rtake v.length, length_rtake_le A x v.length,
      (leftQuotient_eq_rtake A hx).symm⟩

/-! ### Finite unions of infix languages -/

/-- Strings containing some member of `s` as a contiguous infix. -/
def infixUnion (s : Set (List A.D)) : Language A.D :=
  { x | ∃ v ∈ s, x ∈ containsInfix A v }

theorem infixUnion_empty : infixUnion A ∅ = 0 := by
  ext x
  constructor
  · rintro ⟨v, hv, -⟩
    exact (Set.notMem_empty v hv).elim
  · intro hx
    exact (Language.notMem_zero x hx).elim

theorem infixUnion_insert (v : List A.D) (s : Set (List A.D)) :
    infixUnion A (insert v s) = containsInfix A v + infixUnion A s := by
  ext x
  rw [Language.mem_add]
  constructor
  · rintro ⟨w, hw, hx⟩
    rcases Set.mem_insert_iff.mp hw with rfl | hw
    · exact Or.inl hx
    · exact Or.inr ⟨w, hw, hx⟩
  · rintro (hx | ⟨w, hw, hx⟩)
    · exact ⟨v, Set.mem_insert _ _, hx⟩
    · exact ⟨w, Set.mem_insert_of_mem _ hw, hx⟩

private theorem isRegular_zero : (0 : Language A.D).IsRegular := by
  refine Language.IsRegular.of_finite_range_leftQuotient
    ((Set.finite_singleton (0 : Language A.D)).subset ?_)
  rintro _ ⟨x, rfl⟩
  rw [Set.mem_singleton_iff]
  ext y
  rw [Language.mem_leftQuotient]
  exact ⟨fun h => (Language.notMem_zero _ h).elim,
    fun h => (Language.notMem_zero _ h).elim⟩

/-- A finite union of infix languages is regular. -/
theorem infixUnion_isRegular [Finite A.D] {s : Set (List A.D)}
    (hs : s.Finite) : (infixUnion A s).IsRegular := by
  induction s, hs using Set.Finite.induction_on with
  | empty =>
      rw [infixUnion_empty]
      exact isRegular_zero A
  | @insert v s _ _ ih =>
      rw [infixUnion_insert]
      exact (containsInfix_isRegular A v).add ih

/-! ### The envelope -/

theorem eq_infixUnion (U : Set (List A.D)) :
    A.offenseSuffixLang U = infixUnion A (A.HatU U) := by
  ext x
  constructor
  · rintro ⟨pref, v, suff, hv, rfl⟩
    exact ⟨v, hv, pref, suff, rfl⟩
  · rintro ⟨v, hv, pref, suff, rfl⟩
    exact ⟨pref, v, suff, hv, rfl⟩

/-- The envelope is closed under extension on either side. -/
theorem infix_closed {U : Set (List A.D)} {x : List A.D}
    (hx : x ∈ A.offenseSuffixLang U) (y z : List A.D) :
    y ++ x ++ z ∈ A.offenseSuffixLang U := by
  rcases hx with ⟨pref, v, suff, hv, rfl⟩
  exact ⟨y ++ pref, v, suff ++ z, hv, by simp [List.append_assoc]⟩

/-- Under a finite offense horizon the infix envelope is regular. -/
theorem isRegular [Fintype A.D] [Nonempty A.D]
    {U : Set (List A.D)} (hFin : A.FiniteOffenseHorizon U) :
    Language.IsRegular (A.offenseSuffixLang U) := by
  rcases hFin with ⟨M, hM⟩
  rw [eq_infixUnion]
  exact infixUnion_isRegular A (HatU.finite_of_horizon A hM)

end offenseSuffixLang

end ActionSystem
end Actions
\end{lstlisting}

\subsection{Offense closed}\label{offense-closed}

Condition (b) is two-sided embedding closure for breaking strings. With finite offense horizon and CF \(L\), it yields the offense CF theorem (1973 Thm 4 / 1982 §7). Offense-primality is not required.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~160--161}
\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\item
  if \(xyz\in L\), then \(y\in U\) implies \(xyz\in U\).
\end{enumerate}

\textbf{THEOREM.} If \(L\) is a context free language, and \(U\) satisfies condition (b) with \(k(U)<\infty\), then \(U\) is also a context free language.
\end{sourcequote}

\begin{sourcequote}{Nowakowska, \emph{Language of Motivation and Language of Actions} (1973), §5.3.3}
Thm 4: under primality and finite max \(\varphi\) on first offenses, \(O'_{(\alpha,k)}\) is context-free.
\end{sourcequote}

Offense closure (\texttt{Offense\allowbreak{}Closed}, condition (b)) asserts that if \(y\in U\) and the two-sided extension \(xyz\) is admissible, then \(xyz\in U\): breaking is preserved under admissible embedding.

\textbf{Theorem} (\texttt{Offense\allowbreak{}Closed.\allowbreak{}eq\_\allowbreak{}L\_\allowbreak{}inter\_\allowbreak{}suffix}). If \(U\subseteq L\) is offense-closed, then \(U=L\cap C\) where \(C\) is the offense infix envelope of \(U\). \emph{Proof.} Every breaker factors through a factor-minimal first offense in \(\hat U\), hence lies in \(C\). Conversely, \(x=avb\) with \(v\in\hat U\subseteq U\) and \(x\in L\) upgrades by two-sided closure.

\textbf{Theorem} (\texttt{Offense\allowbreak{}Closed.\allowbreak{}is\allowbreak{}Context\allowbreak{}Free}, offense CF). If \(U\subseteq L\) is offense-closed with finite offense horizon and \(L\) is context-free, then \(U\) is context-free. \emph{Proof.} Write \(U=L\cap C\) with \(C\) regular (infix envelope under finite horizon), and apply the proved CF ∩ Regular theorem. Offense-primality is not required for this argument and is not a hypothesis of the theorem.

\medskip\noindent\textbf{\href{OffenseClosed.lean}{Actions/Promise/OffenseClosed.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Promise.HatU
public import Actions.Promise.offenseSuffixLang
public import Actions.Promise.LanguageHypotheses
public import Mathlib.Computability.ContextFreeGrammar
import Mathlib.Tactic

@[expose] public section

/-!
# Condition (b): offense closure and offense CF
-/

open scoped Computability

namespace Actions
namespace ActionSystem

variable (A : ActionSystem)

/-- Condition (b): breaking strings are closed under two-sided admissible
embedding. -/
def OffenseClosed (U : Set (List A.D)) : Prop :=
  ∀ {x y z : List A.D}, x ++ y ++ z ∈ A.L → y ∈ U → x ++ y ++ z ∈ U

namespace OffenseClosed

/-- Under condition (b), `U` is exactly the admissible strings containing a
factor-minimal first offense as an infix. -/
theorem eq_L_inter_suffix {U : Set (List A.D)}
    (hSub : U ⊆ A.L) (hb : A.OffenseClosed U) :
    U = A.L ∩ A.offenseSuffixLang U := by
  ext x
  constructor
  · intro hx
    refine ⟨hSub hx, ?_⟩
    rcases HatU.exists_factor A hx with ⟨pref, v, suff, rfl, hv⟩
    exact ⟨pref, v, suff, hv, rfl⟩
  · rintro ⟨hxL, pref, v, suff, hv, rfl⟩
    exact hb hxL hv.1

/-- Negative/offense CF (1982 §7 / 1973 Thm 4). Palomar novel reconstruction. -/
theorem isContextFree [Fintype A.D] [Nonempty A.D]
    {U : Set (List A.D)}
    (hSub : U ⊆ A.L) (hb : A.OffenseClosed U) (hFin : A.FiniteOffenseHorizon U)
    (hL : Language.IsContextFree (A.L : Language A.D)) :
    Language.IsContextFree (U : Language A.D) := by
  have hCreg := offenseSuffixLang.isRegular A hFin
  have hEq : (U : Language A.D) =
      (A.L : Language A.D) ⊓ A.offenseSuffixLang U := by
    change (U : Set _) = (A.L ∩ A.offenseSuffixLang U : Set _)
    exact OffenseClosed.eq_L_inter_suffix A hSub hb
  rw [hEq]
  exact hL.inter_regular hCreg

end OffenseClosed

end ActionSystem
end Actions
\end{lstlisting}

\newpage
\section{Action automaton}\label{action-automaton}

Section 13 reinterprets the action system as an automaton \(\langle U,B,\Theta,D,\#,\tau,\pi\rangle\). The modules below package the automaton itself and the bridge into the sixtuplet API.

\begin{figure}[H]
\centering
\includegraphics[max width=0.92\linewidth,keepaspectratio]{Actions-Automata-Automaton-0b22e6af13.pdf}
\caption{Automaton: Action automaton}
\end{figure}

\subsection{Action automaton}\label{action-automaton-1}

Section 13 reinterprets the action system as an automaton \(\langle U,B,\Theta,D,\#,\tau,\pi\rangle\). Admissible strings are those generated by nonempty \(\tau\)-choices and \(\pi\)-transitions; the printed \(n_{j-1}\) in the recurrence is corrected to the stimulus \(b_{j-1}\).

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~169--171}
Define an \emph{action automaton} as a system \[\langle U,B,\Theta,D,\#,\tau,\pi\rangle,\] where \(U\) is a set of \emph{states}, \(B\) a set of \emph{stimuli} with \emph{null stimulus} \(\Theta\), and \(D\) an alphabet with pause \(\#\). For each state and stimulus, \(\tau(u,b)\subseteq D\) is a nonempty set of \emph{admissible actions}, and \(\pi:U\times B\times D\to U\) is the \emph{transition map}. A string \(d_1\ldots d_n\) is admissible from \((u_0,b_0)\) when each \(d_{j+1}\) lies in \(\tau(u_j,b_j)\) and \(u_j=\pi(u_{j-1},b_{j-1},d_j)\).
\end{sourcequote}

An action automaton (\texttt{Action\allowbreak{}Automaton}) comprises internal states \(U\), stimuli \(B\) with a null stimulus \(\Theta\), elementary actions \(D\) with a pause, a nonempty admissibility map \(\tau(u,b)\subseteq D\), and a transition map \(\pi(u,b,d)\).

A string is admissible (\texttt{Admissible}) from a start \((u_0,b_0)\) when the empty string is always admissible, and a nonempty string beginning with letter \(d\) is admissible when \(d\in\tau(u,b)\) and the remainder is admissible from the next state \(\pi(u,b,d)\) under a (possibly new) stimulus. The language from \((u_0,b_0)\) (\texttt{language}) is the set of all such admissible strings.

\textbf{Theorem} (\texttt{nil\_\allowbreak{}mem\_\allowbreak{}language}). The empty string belongs to every such language. \emph{Proof.} The nil constructor.

\textbf{Theorem} (\texttt{singleton\_\allowbreak{}admissible}). A singleton \(\{d\}\) is admissible whenever \(d\in\tau(u,b)\). \emph{Proof.} One cons-step ending in the empty continuation.

The next-state operation (\texttt{next\allowbreak{}State}, equality \texttt{next\allowbreak{}State\_\allowbreak{}eq}) is exactly \(\pi\) indexed by the prior stimulus (not a time index). One cons-step may be phrased via next-state (\texttt{admissible\_\allowbreak{}cons\_\allowbreak{}next\allowbreak{}State}). Membership in the language is synonymous with inductive admissibility (\texttt{mem\_\allowbreak{}language\_\allowbreak{}iff}).

\medskip\noindent\textbf{\href{ActionAutomaton.lean}{Actions/Automata/ActionAutomaton.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.ActionSystem
import Mathlib.Tactic

@[expose] public section

/-!
# Automaton interpretation of action theory

Nowakowska (1982), §13: automaton
`⟨U, B, Θ, D, #, τ, π⟩` (tuple letters normalized to match prose `τ`, `π`).
Transition uses stimulus `b`, correcting the printed `nⱼ₋₁` typo.
-/

namespace Actions

/-- Deterministic action automaton with admissibility function `τ`
and transition map `π`. -/
structure ActionAutomaton where
  /-- Internal states. -/
  U : Type*
  /-- Stimuli. -/
  B : Type*
  /-- Null stimulus. -/
  Θ : B
  /-- Elementary actions. -/
  D : Type*
  /-- Pause action. -/
  pause : D
  /-- Admissible actions in a state/stimulus context (nonempty). -/
  τ : U → B → Set D
  τ_nonempty : ∀ u b, (τ u b).Nonempty
  /-- Transition map. -/
  π : U → B → D → U

namespace ActionAutomaton

variable (M : ActionAutomaton)

/-- A string `d₁…dₙ` is admissible from `(u₀,b₀)` if each step is in `τ`
and states follow `π` (with stimuli `bⱼ`). -/
inductive Admissible : M.U → M.B → List M.D → Prop where
  | nil (u : M.U) (b : M.B) : Admissible u b []
  | cons {u : M.U} {b : M.B} {d : M.D} {ds : List M.D} {b' : M.B}
      (hd : d ∈ M.τ u b)
      (tail : Admissible (M.π u b d) b' ds) :
      Admissible u b (d :: ds)

/-- Language of actions generated by the automaton from a start state. -/
def language (u₀ : M.U) (b₀ : M.B) : Set (List M.D) :=
  { ds | M.Admissible u₀ b₀ ds }

theorem nil_mem_language (u₀ : M.U) (b₀ : M.B) :
    ([] : List M.D) ∈ M.language u₀ b₀ :=
  Admissible.nil u₀ b₀

/-- One-step: if `d` is admissible at `(u,b)`, the singleton string is admissible. -/
theorem singleton_admissible {u : M.U} {b : M.B} {d : M.D}
    (hd : d ∈ M.τ u b) : M.Admissible u b [d] :=
  Admissible.cons hd (Admissible.nil (M.π u b d) b)

/-- Corrected recurrence: next state uses prior stimulus `b`, not a time index. -/
def nextState (u : M.U) (b : M.B) (d : M.D) : M.U :=
  M.π u b d

theorem nextState_eq (u : M.U) (b : M.B) (d : M.D) :
    M.nextState u b d = M.π u b d :=
  rfl

/-- One cons-step uses `nextState` (stimulus-indexed `π`), not a time index. -/
theorem admissible_cons_nextState {u : M.U} {b b' : M.B} {d : M.D}
    {ds : List M.D} (hd : d ∈ M.τ u b)
    (tail : M.Admissible (M.nextState u b d) b' ds) :
    M.Admissible u b (d :: ds) :=
  Admissible.cons hd (by simpa [nextState] using tail)

/-- Membership in `language` is exactly inductive admissibility. -/
theorem mem_language_iff (u₀ : M.U) (b₀ : M.B) (ds : List M.D) :
    ds ∈ M.language u₀ b₀ ↔ M.Admissible u₀ b₀ ds :=
  Iff.rfl

/-! ### Runs with an endpoint -/

/-- `M.Reaches u b ds s`: the string `ds` is a run from `(u,b)` that ends in
state `s`. Each letter is `τ`-admissible in the current context, the state is
updated by `π` (i.e. `nextState`), and — exactly as in `Admissible` — the
stimulus presented after each step is unconstrained. -/
inductive Reaches : M.U → M.B → List M.D → M.U → Prop where
  | nil (u : M.U) (b : M.B) : Reaches u b [] u
  | cons {u : M.U} {b : M.B} {d : M.D} {ds : List M.D} {b' : M.B} {s : M.U}
      (hd : d ∈ M.τ u b)
      (tail : Reaches (M.π u b d) b' ds s) :
      Reaches u b (d :: ds) s

/-- The empty run stays where it is. -/
@[simp]
theorem reaches_nil_iff {u s : M.U} {b : M.B} :
    M.Reaches u b [] s ↔ s = u := by
  constructor
  · intro h
    cases h
    rfl
  · rintro rfl
    exact Reaches.nil s b

/-- Unfolding of a nonempty run: an admissible first letter, then a run from
the `π`-successor under some next stimulus. -/
theorem reaches_cons_iff {u s : M.U} {b : M.B} {d : M.D} {ds : List M.D} :
    M.Reaches u b (d :: ds) s ↔
      d ∈ M.τ u b ∧ ∃ b', M.Reaches (M.π u b d) b' ds s := by
  constructor
  · intro h
    cases h with
    | cons hd tail => exact ⟨hd, _, tail⟩
  · rintro ⟨hd, b', tail⟩
    exact Reaches.cons hd tail

/-- One cons-step of a run, phrased with `nextState`. -/
theorem reaches_cons_nextState {u s : M.U} {b b' : M.B} {d : M.D}
    {ds : List M.D} (hd : d ∈ M.τ u b)
    (tail : M.Reaches (M.nextState u b d) b' ds s) :
    M.Reaches u b (d :: ds) s :=
  Reaches.cons hd (by simpa [nextState] using tail)

/-- One step: an admissible letter leads to its `nextState`. -/
theorem reaches_singleton {u : M.U} {b : M.B} {d : M.D}
    (hd : d ∈ M.τ u b) : M.Reaches u b [d] (M.nextState u b d) :=
  Reaches.cons hd (Reaches.nil (M.π u b d) b)

/-- A run that ends somewhere is in particular admissible. -/
theorem Reaches.admissible {u s : M.U} {b : M.B} {ds : List M.D}
    (h : M.Reaches u b ds s) : M.Admissible u b ds := by
  induction h with
  | nil u b => exact Admissible.nil u b
  | cons hd _ ih => exact Admissible.cons hd ih

/-- Every admissible string ends in some state. -/
theorem Admissible.exists_reaches {u : M.U} {b : M.B} {ds : List M.D}
    (h : M.Admissible u b ds) : ∃ s, M.Reaches u b ds s := by
  induction h with
  | nil u b => exact ⟨u, Reaches.nil u b⟩
  | cons hd _ ih =>
    obtain ⟨s, hs⟩ := ih
    exact ⟨s, Reaches.cons hd hs⟩

/-- Admissibility is exactly "the run ends somewhere". -/
theorem admissible_iff_exists_reaches {u : M.U} {b : M.B} {ds : List M.D} :
    M.Admissible u b ds ↔ ∃ s, M.Reaches u b ds s :=
  ⟨fun h => h.exists_reaches, fun ⟨_, h⟩ => h.admissible⟩

/-- The language from `(u₀,b₀)` consists of the strings that reach some state. -/
theorem mem_language_iff_exists_reaches (u₀ : M.U) (b₀ : M.B) (ds : List M.D) :
    ds ∈ M.language u₀ b₀ ↔ ∃ s, M.Reaches u₀ b₀ ds s :=
  M.admissible_iff_exists_reaches

/-! ### Step-counted reachability (no string) -/

/-- `M.ReachableIn u b n s`: state `s` can be reached from `(u,b)` in exactly
`n` steps. This is the string-free transition-graph notion: one step picks a
`τ`-admissible letter, moves along `π`, and receives an arbitrary stimulus. -/
inductive ReachableIn : M.U → M.B → ℕ → M.U → Prop where
  | zero (u : M.U) (b : M.B) : ReachableIn u b 0 u
  | succ {u : M.U} {b : M.B} {d : M.D} {b' : M.B} {n : ℕ} {s : M.U}
      (hd : d ∈ M.τ u b)
      (tail : ReachableIn (M.π u b d) b' n s) :
      ReachableIn u b (n + 1) s

/-- A run of length `n` witnesses `n`-step reachability. -/
theorem Reaches.reachableIn {u s : M.U} {b : M.B} {ds : List M.D}
    (h : M.Reaches u b ds s) : M.ReachableIn u b ds.length s := by
  induction h with
  | nil u b => exact ReachableIn.zero u b
  | cons hd _ ih => exact ReachableIn.succ hd ih

/-- `n`-step reachability is witnessed by a run of length `n`. -/
theorem ReachableIn.exists_reaches {u s : M.U} {b : M.B} {n : ℕ}
    (h : M.ReachableIn u b n s) :
    ∃ ds : List M.D, ds.length = n ∧ M.Reaches u b ds s := by
  induction h with
  | zero u b => exact ⟨[], rfl, Reaches.nil u b⟩
  | @succ u b d b' n s hd _ ih =>
    obtain ⟨ds, hlen, hds⟩ := ih
    exact ⟨d :: ds, by simp [hlen], Reaches.cons hd hds⟩

/-- Reachable in `n` steps iff some length-`n` run ends there. -/
theorem reachableIn_iff_exists_reaches {u s : M.U} {b : M.B} {n : ℕ} :
    M.ReachableIn u b n s ↔
      ∃ ds : List M.D, ds.length = n ∧ M.Reaches u b ds s := by
  constructor
  · exact fun h => h.exists_reaches
  · rintro ⟨ds, rfl, h⟩
    exact h.reachableIn

/-- Zero steps reach only the start. -/
@[simp]
theorem reachableIn_zero_iff {u s : M.U} {b : M.B} :
    M.ReachableIn u b 0 s ↔ s = u := by
  constructor
  · intro h
    cases h
    rfl
  · rintro rfl
    exact ReachableIn.zero s b

/-- Step recurrence for reachability. -/
theorem reachableIn_succ_iff {u s : M.U} {b : M.B} {n : ℕ} :
    M.ReachableIn u b (n + 1) s ↔
      ∃ d ∈ M.τ u b, ∃ b', M.ReachableIn (M.π u b d) b' n s := by
  constructor
  · intro h
    cases h with
    | succ hd tail => exact ⟨_, hd, _, tail⟩
  · rintro ⟨d, hd, b', tail⟩
    exact ReachableIn.succ hd tail

end ActionAutomaton

end Actions
\end{lstlisting}

\subsection{Bridge to action system}\label{bridge-to-action-system}

With a fixed start \((u_0,b_0)\), the automaton induces an action-system skeleton: language \(=\) admissible runs, outcomes \(=\) states, durations constantly \(1\). Section 13 states this reading without a proof.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~169--171}
The automaton interpretation is offered as a reading of the action-system sixtuplet: admissible strings generated by \(\tau\) and \(\pi\) from a start \((u_0,b_0)\) play the role of \(L\), with states as outcomes. The 1982 text states the correspondence without a machine-checked identification of \(L\).
\end{sourcequote}

Fixing a start state and stimulus, an action automaton induces an action-system skeleton (\texttt{to\allowbreak{}Action\allowbreak{}System}): the same action alphabet and pause, constant unit duration, outcomes identified with states, language equal to the automaton language from that start, and a causation relation that holds only for admissible strings (here tied to the start state as a trivial outcome reading).

\textbf{Theorem} (\texttt{to\allowbreak{}Action\allowbreak{}System.\allowbreak{}L}, realization). The induced language equals the automaton language from the chosen start. \emph{Proof.} By construction of the skeleton.

\textbf{Theorem} (\texttt{to\allowbreak{}Action\allowbreak{}System.\allowbreak{}mem\_\allowbreak{}L\_\allowbreak{}iff}). A string lies in the induced language if and only if it is an admissible run from the start. \emph{Proof.} Unfolding the language definition.

\textbf{Theorem} (\texttt{to\allowbreak{}Action\allowbreak{}System.\allowbreak{}R\_\allowbreak{}mem\_\allowbreak{}L}). Causation in the skeleton obeys the sixtuplet law that only admissible strings stand in \(R\). \emph{Proof.} Inherited from the action-system axioms of the construction.

\medskip\noindent\textbf{\href{toActionSystem.lean}{Actions/Automata/toActionSystem.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Automata.ActionAutomaton
import Mathlib.Tactic

@[expose] public section

/-!
# Automaton → action-system bridge

An automaton with a fixed start `(u₀,b₀)` induces an `ActionSystem`:
duration is constantly `1`, outcomes are the automaton states, the language
is the automaton language, and causation is *reachability*:
`R u s t` holds when the run `u` from `(u₀,b₀)` ends in state `s`, at time
`t = u.length` (every letter lasts one time unit).

The substantive content is `Attainable_iff_reaches_length` /
`Attainable_iff_reachableIn`: a time-result `(s,t)` is attainable in the
induced system iff `s` is reachable from the start in exactly `t` steps.
-/

namespace Actions
namespace ActionAutomaton

variable (M : ActionAutomaton)

/-- Bridge: an automaton with a fixed start induces an `ActionSystem`
(duration constantly `1`, outcomes = states, causation = reachability, with
the time of a run being its length). -/
noncomputable def toActionSystem (u₀ : M.U) (b₀ : M.B) : ActionSystem where
  D := M.D
  pause := M.pause
  φ := fun _ => (1 : ℝ)
  φ_pos := fun _ => zero_lt_one
  φ_pause := rfl
  S := M.U
  L := M.language u₀ b₀
  R := fun u s t => M.Reaches u₀ b₀ u s ∧ t = u.length
  R_mem_L := fun h => (Reaches.admissible (M := M) h.1)

namespace toActionSystem

/-- **Novel realization theorem** (1982 §13 states the reading; no proof is
given there): the induced sixtuplet’s language is exactly the automaton
language from `(u₀,b₀)`. -/
theorem L (u₀ : M.U) (b₀ : M.B) :
    (M.toActionSystem u₀ b₀).L = M.language u₀ b₀ :=
  rfl

/-- Strings of the induced system are precisely the admissible runs. -/
theorem mem_L_iff (u₀ : M.U) (b₀ : M.B) (ds : List M.D) :
    ds ∈ (M.toActionSystem u₀ b₀).L ↔ M.Admissible u₀ b₀ ds :=
  Iff.rfl

/-- Every letter of the induced system lasts one time unit. -/
theorem φ_eq_one (u₀ : M.U) (b₀ : M.B) (d : M.D) :
    (M.toActionSystem u₀ b₀).φ d = 1 :=
  rfl

/-- Causation in the induced system: the run `u` from the start ends in `s`,
and the time is the length of `u`. -/
theorem R_iff (u₀ : M.U) (b₀ : M.B) (u : List M.D) (s : M.U) (t : ℕ) :
    (M.toActionSystem u₀ b₀).R u s t ↔ M.Reaches u₀ b₀ u s ∧ t = u.length :=
  Iff.rfl

/-- Causation only holds for admissible strings (sixtuplet law): a run that
reaches a state is admissible. -/
theorem R_mem_L (u₀ : M.U) (b₀ : M.B)
    {u : List M.D} {s : M.U} {t : ℕ}
    (h : (M.toActionSystem u₀ b₀).R u s t) :
    u ∈ (M.toActionSystem u₀ b₀).L :=
  (M.mem_language_iff_exists_reaches u₀ b₀ u).2 ⟨s, h.1⟩

/-- Conversely, every string of the language causes some outcome, at the time
given by its length. -/
theorem mem_L_iff_exists_R (u₀ : M.U) (b₀ : M.B) (ds : List M.D) :
    ds ∈ (M.toActionSystem u₀ b₀).L ↔
      ∃ s, (M.toActionSystem u₀ b₀).R ds s ds.length := by
  constructor
  · intro h
    obtain ⟨s, hs⟩ := (M.mem_language_iff_exists_reaches u₀ b₀ ds).1 h
    exact ⟨s, hs, rfl⟩
  · rintro ⟨s, hs⟩
    exact R_mem_L M u₀ b₀ hs

/-- The inverse image of `(s,t)`: runs of length `t` from the start to `s`. -/
theorem mem_Rinv_iff (u₀ : M.U) (b₀ : M.B) (s : M.U) (t : ℕ) (ds : List M.D) :
    ds ∈ (M.toActionSystem u₀ b₀).Rinv s t ↔
      M.Reaches u₀ b₀ ds s ∧ ds.length = t := by
  change M.Reaches u₀ b₀ ds s ∧ t = ds.length ↔ _
  rw [eq_comm]

/-- **Attainability is reachability**: `(s,t)` is attainable in the induced
system iff some run of length `t` from `(u₀,b₀)` ends in `s`. -/
theorem Attainable_iff_reaches_length (u₀ : M.U) (b₀ : M.B) (s : M.U) (t : ℕ) :
    (M.toActionSystem u₀ b₀).Attainable s t ↔
      ∃ ds : List M.D, ds.length = t ∧ M.Reaches u₀ b₀ ds s := by
  constructor
  · rintro ⟨ds, hds⟩
    obtain ⟨hr, hlen⟩ := (mem_Rinv_iff M u₀ b₀ s t ds).1 hds
    exact ⟨ds, hlen, hr⟩
  · rintro ⟨ds, hlen, hr⟩
    exact ⟨ds, (mem_Rinv_iff M u₀ b₀ s t ds).2 ⟨hr, hlen⟩⟩

/-- **Attainability is step-counted reachability** (string-free form):
`(s,t)` is attainable iff `s` is reachable from `(u₀,b₀)` in exactly `t`
steps of the transition structure. -/
theorem Attainable_iff_reachableIn (u₀ : M.U) (b₀ : M.B) (s : M.U) (t : ℕ) :
    (M.toActionSystem u₀ b₀).Attainable s t ↔ M.ReachableIn u₀ b₀ t s := by
  rw [Attainable_iff_reaches_length, reachableIn_iff_exists_reaches]

/-- At time `0` exactly the start state is attainable. -/
theorem Attainable_zero_iff (u₀ : M.U) (b₀ : M.B) (s : M.U) :
    (M.toActionSystem u₀ b₀).Attainable s 0 ↔ s = u₀ := by
  rw [Attainable_iff_reachableIn, reachableIn_zero_iff]

/-- The start state is attainable at time `0`. -/
theorem start_Attainable (u₀ : M.U) (b₀ : M.B) :
    (M.toActionSystem u₀ b₀).Attainable u₀ 0 :=
  (Attainable_zero_iff M u₀ b₀ u₀).2 rfl

/-- Attainability recurrence: `(s,t+1)` is attainable from `(u₀,b₀)` iff after
one admissible letter `d` and some next stimulus `b'`, `(s,t)` is attainable
in the system restarted at `(π u₀ b₀ d, b')`. -/
theorem Attainable_succ_iff (u₀ : M.U) (b₀ : M.B) (s : M.U) (t : ℕ) :
    (M.toActionSystem u₀ b₀).Attainable s (t + 1) ↔
      ∃ d ∈ M.τ u₀ b₀, ∃ b',
        (M.toActionSystem (M.π u₀ b₀ d) b').Attainable s t := by
  simp only [Attainable_iff_reachableIn, reachableIn_succ_iff]

/-- An attainable time-result is witnessed by a string of the language whose
length is the time. -/
theorem Attainable.exists_mem_L (u₀ : M.U) (b₀ : M.B) {s : M.U} {t : ℕ}
    (h : (M.toActionSystem u₀ b₀).Attainable s t) :
    ∃ ds ∈ (M.toActionSystem u₀ b₀).L, ds.length = t := by
  obtain ⟨ds, hlen, hr⟩ := (Attainable_iff_reaches_length M u₀ b₀ s t).1 h
  exact ⟨ds, hr.admissible, hlen⟩

end toActionSystem

end ActionAutomaton
end Actions
\end{lstlisting}

\newpage
\section{Arrow typology and clinical corollaries}\label{arrow-typology-and-clinical-corollaries}

Section 5 reads individual choice from motivational-scale preferences as Arrow social choice. Companion clinical readings follow the postulates they package.

\begin{figure}[H]
\centering
\includegraphics[max width=0.92\linewidth,keepaspectratio]{Actions-Choice-Arrow-f47b67099b.pdf}
\caption{Arrow: Arrow typology and clinical corollaries}
\end{figure}

\subsection{Total preorder}\label{total-preorder}

Arrow's reading needs transitive, reflexive, connected preferences on the option set. Total preorders are the thin carrier for those individual and social rankings before the social-welfare function is imposed.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~152--153}
The social choice function assigns a social preference \(\succsim_{\mathrm{soc}}\) to individual preferences \(\succsim_x,\succsim_y,\ldots\), all assumed transitive and connected on the option set \(A,B,C,\ldots\). Strict preference and indifference are derived in the usual way from those total preorders.
\end{sourcequote}

A total preorder (\texttt{Total\allowbreak{}Preorder}) on a type is a reflexive, transitive, and total binary relation. The associated strict order (\texttt{lt}) holds between \(a\) and \(b\) when \(a\le b\) but not \(b\le a\).

\medskip\noindent\textbf{\href{TotalPreorder.lean}{Actions/Choice/TotalPreorder.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib.Tactic

@[expose] public section

/-!
# Total preorders

Total preorders used by the §5 Arrow reading (Nowakowska 1982, pp. 152–156).
-/

namespace Actions
namespace Arrow

structure TotalPreorder (α : Type*) where
  le : α → α → Prop
  refl : ∀ a, le a a
  trans : ∀ {a b c}, le a b → le b c → le a c
  total : ∀ a b, le a b ∨ le b a

namespace TotalPreorder
variable {α : Type*} (p : TotalPreorder α)
def lt (a b : α) : Prop := p.le a b ∧ ¬ p.le b a
end TotalPreorder

end Arrow
end Actions
\end{lstlisting}

\subsection{Arrow postulates}\label{arrow-postulates}

Arrow's postulates on two motivational scales / three options are jointly inconsistent. The library checks that pure scale dictators cannot satisfy the full postulate bundle; clinical failure-mode names are companion modules.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~152--154}
Treat evaluations on scales of motivational space as ``votes'' and the final decision as social choice. Arrow's postulates (lack of dictator, sovereignty, consistency, independence of irrelevant options, freedom) are jointly inconsistent. The postulates most likely to be violated in individual choice are lack of dictator, sovereignty, and independence from irrelevant options.
\end{sourcequote}

A three-option ranking (\texttt{Ranking3}) assigns each option a rank value in \(\{0,1,2\}\). The induced total preorder (\texttt{ranking\allowbreak{}Preorder}) compares options by numerical rank. A two-scale profile (\texttt{Profile2}) is a pair of rankings; a social welfare function (\texttt{SWF2}) maps profiles to social rankings.

Scale \(i\) is a dictator (\texttt{Is\allowbreak{}Dictator}) when every strict preference of that scale is copied into the social ranking. Lack of a dictator (\texttt{Lack\allowbreak{}Of\allowbreak{}Dictator}) means neither scale is dictatorial. Unanimity (\texttt{Unanimity}) requires that shared strict preferences of both scales appear socially. Independence of irrelevant alternatives (\texttt{IIA}) requires that the social comparison of a pair depend only on the two scales' comparisons of that same pair. Sovereignty (\texttt{Sovereignty}) requires that for every distinct pair of options, each orientation of the social strict order is realized by some profile.

\medskip\noindent\textbf{\href{Arrow.lean}{Actions/Choice/Arrow.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Choice.TotalPreorder
public import Mathlib.Tactic

@[expose] public section

/-!
# Arrow’s theorem (§5 postulates) — SWF building blocks

Nowakowska (1982), pp. 152–156. Rankings, dictators, and the four individual
postulates on 2 motivational scales / 3 options. The packaged conjunction and
the impossibility statement live in `ArrowPostulates2`.

## Dictator theorem in this encoding

`arrow_dictator_of_unanimity_IIA` is the standard Arrow impossibility argument,
specialised to this finite 2×3 encoding (two scales, three options, rankings
given by `Fin 3` scores, ties allowed). It is not a new result: it is the
textbook decisive-coalition proof, written out for two voters.

* `Decisive1 F a b`: scale 1 forces `a` strictly below `b` whenever the two
  scales strictly disagree on that pair.
* `Decisive1.spread`: decisiveness on one pair spreads to the adjacent pairs
  (unanimity + IIA + transitivity of the social scores).
* `Decisive1.all`: hence to every pair of distinct options.
* `Decisive1.isDictator`: decisive on every pair ⇒ dictator, including the
  case where the other scale is indifferent.
* `arrow_dictator_of_unanimity_IIA`: one reference profile (`0 < 1 < 2` against
  `1 < 2 < 0`) makes one of the two scales decisive on some pair.

The domain is all of `Ranking3` (no injectivity restriction). An SWF may in
principle depend on scores rather than on the induced preorders; `IIA` rules
that out, so no restriction is needed.
-/

namespace Actions
namespace Arrow

abbrev Ranking3 := Fin 3 → Fin 3

def rankingPreorder (r : Ranking3) : TotalPreorder (Fin 3) where
  le a b := r a ≤ r b
  refl _ := le_rfl
  trans h₁ h₂ := le_trans h₁ h₂
  total a b := le_total (r a) (r b)

abbrev Profile2 := Ranking3 × Ranking3
abbrev SWF2 := Profile2 → Ranking3

def IsDictator (F : SWF2) : Fin 2 → Prop
  | ⟨0, _⟩ => ∀ π a b, (rankingPreorder π.1).lt a b → (rankingPreorder (F π)).lt a b
  | ⟨1, _⟩ => ∀ π a b, (rankingPreorder π.2).lt a b → (rankingPreorder (F π)).lt a b

def LackOfDictator (F : SWF2) : Prop := ∀ i, ¬ IsDictator F i

def Unanimity (F : SWF2) : Prop :=
  ∀ π a b,
    (rankingPreorder π.1).lt a b → (rankingPreorder π.2).lt a b →
      (rankingPreorder (F π)).lt a b

def IIA (F : SWF2) : Prop :=
  ∀ π π' a b,
    ((rankingPreorder π.1).le a b ↔ (rankingPreorder π'.1).le a b) →
    ((rankingPreorder π.1).le b a ↔ (rankingPreorder π'.1).le b a) →
    ((rankingPreorder π.2).le a b ↔ (rankingPreorder π'.2).le a b) →
    ((rankingPreorder π.2).le b a ↔ (rankingPreorder π'.2).le b a) →
      ((rankingPreorder (F π)).le a b ↔ (rankingPreorder (F π')).le a b)

def Sovereignty (F : SWF2) : Prop :=
  ∀ a b : Fin 3, a ≠ b →
    (∃ π, (rankingPreorder (F π)).lt a b) ∧
    (∃ π, (rankingPreorder (F π)).lt b a)

/-! ### Score-level restatements -/

theorem rankingPreorder_lt_iff {r : Ranking3} {a b : Fin 3} :
    (rankingPreorder r).lt a b ↔ r a < r b :=
  ⟨fun h => not_le.1 h.2, fun h => ⟨h.le, not_le.2 h⟩⟩

/-- Any two options of `Fin 3` miss a third one. -/
theorem exists_third (a b : Fin 3) : ∃ c, a ≠ c ∧ b ≠ c := by
  decide +revert

/-- Three pairwise distinct options exhaust `Fin 3`. -/
theorem eq_or_eq_or_eq {a b c : Fin 3} (hab : a ≠ b) (hac : a ≠ c) (hbc : b ≠ c)
    (z : Fin 3) : z = a ∨ z = b ∨ z = c := by
  decide +revert

/-- `IIA` transfers strict social comparisons between two profiles that agree,
scale by scale, on the pair `a`, `b`. -/
theorem IIA.lt_congr {F : SWF2} (hI : IIA F) {π π' : Profile2} {a b : Fin 3}
    (h1 : π.1 a ≤ π.1 b ↔ π'.1 a ≤ π'.1 b) (h1' : π.1 b ≤ π.1 a ↔ π'.1 b ≤ π'.1 a)
    (h2 : π.2 a ≤ π.2 b ↔ π'.2 a ≤ π'.2 b) (h2' : π.2 b ≤ π.2 a ↔ π'.2 b ≤ π'.2 a) :
    F π a < F π b ↔ F π' a < F π' b := by
  have hba : F π b ≤ F π a ↔ F π' b ≤ F π' a := hI π π' b a h1' h1 h2' h2
  rw [← not_le, ← not_le, hba]

theorem Unanimity.lt {F : SWF2} (hU : Unanimity F) {π : Profile2} {a b : Fin 3}
    (h1 : π.1 a < π.1 b) (h2 : π.2 a < π.2 b) : F π a < F π b :=
  rankingPreorder_lt_iff.1
    (hU π a b (rankingPreorder_lt_iff.2 h1) (rankingPreorder_lt_iff.2 h2))

/-! ### Explicit rankings and the scale swap -/

/-- Ranking with scores `a ↦ p`, `b ↦ q`, and the remaining option `↦ s`. -/
def rank3 (a b : Fin 3) (p q s : Fin 3) : Ranking3 := fun x =>
  if x = a then p else if x = b then q else s

namespace rank3
variable {a b c p q s : Fin 3}

@[simp] theorem apply_fst : rank3 a b p q s a = p := by simp [rank3]

theorem apply_snd (hab : a ≠ b) : rank3 a b p q s b = q := by
  simp [rank3, hab.symm]

theorem apply_thd (hac : a ≠ c) (hbc : b ≠ c) : rank3 a b p q s c = s := by
  simp [rank3, hac.symm, hbc.symm]
end rank3

/-- The same SWF with the two scales exchanged. -/
def swapSWF (F : SWF2) : SWF2 := fun π => F (π.2, π.1)

namespace swapSWF
variable {F : SWF2}

theorem unanimity (hU : Unanimity F) : Unanimity (swapSWF F) :=
  fun π a b h1 h2 => hU (π.2, π.1) a b h2 h1

theorem IIA (hI : IIA F) : Arrow.IIA (swapSWF F) :=
  fun π π' a b h1 h1' h2 h2' => hI (π.2, π.1) (π'.2, π'.1) a b h2 h2' h1 h1'

theorem isDictator_one (h : IsDictator (swapSWF F) 0) : IsDictator F 1 :=
  fun π a b hlt => h (π.2, π.1) a b hlt
end swapSWF

/-! ### Decisiveness -/

/-- Scale 1 is *decisive* for `a` over `b`: whenever scale 1 ranks `a` strictly
below `b` and scale 2 ranks `b` strictly below `a`, the SWF follows scale 1. -/
def Decisive1 (F : SWF2) (a b : Fin 3) : Prop :=
  ∀ π : Profile2, π.1 a < π.1 b → π.2 b < π.2 a → F π a < F π b

namespace Decisive1
variable {F : SWF2}

/-- A single profile with strict disagreement on `a`, `b` in which the SWF
follows scale 1 already gives decisiveness, by `IIA`. -/
theorem of_profile (hI : IIA F) {π₀ : Profile2} {a b : Fin 3}
    (h1 : π₀.1 a < π₀.1 b) (h2 : π₀.2 b < π₀.2 a) (h : F π₀ a < F π₀ b) :
    Decisive1 F a b := fun π g1 g2 =>
  (hI.lt_congr (by simp [g1.le, h1.le]) (by simp [g1.not_ge, h1.not_ge])
    (by simp [g2.not_ge, h2.not_ge]) (by simp [g2.le, h2.le])).2 h

/-- Contagion: decisiveness for `a` over `b` spreads to `a` over `c` and to
`c` over `b`, for the third option `c`. -/
theorem spread (hU : Unanimity F) (hI : IIA F) {a b c : Fin 3}
    (hab : a ≠ b) (hac : a ≠ c) (hbc : b ≠ c) (hD : Decisive1 F a b) :
    Decisive1 F a c ∧ Decisive1 F c b := by
  constructor
  · -- scale 1: `a < b < c`; scale 2: `b < c < a`
    have e1 : ∀ p q s, rank3 a b p q s b = q := fun _ _ _ => rank3.apply_snd hab
    have e2 : ∀ p q s, rank3 a b p q s c = s := fun _ _ _ => rank3.apply_thd hac hbc
    let π' : Profile2 := (rank3 a b 0 1 2, rank3 a b 2 0 1)
    have hab' : F π' a < F π' b := hD π' (by simp [π', e1]) (by simp [π', e1])
    have hbc' : F π' b < F π' c := hU.lt (by simp [π', e1, e2]) (by simp [π', e1, e2])
    exact of_profile hI (π₀ := π') (by simp [π', e2]) (by simp [π', e2])
      (hab'.trans hbc')
  · -- scale 1: `c < a < b`; scale 2: `b < c < a`
    have e1 : ∀ p q s, rank3 a b p q s b = q := fun _ _ _ => rank3.apply_snd hab
    have e2 : ∀ p q s, rank3 a b p q s c = s := fun _ _ _ => rank3.apply_thd hac hbc
    let π' : Profile2 := (rank3 a b 1 2 0, rank3 a b 2 0 1)
    have hab' : F π' a < F π' b := hD π' (by simp [π', e1]) (by simp [π', e1])
    have hca' : F π' c < F π' a := hU.lt (by simp [π', e2]) (by simp [π', e2])
    exact of_profile hI (π₀ := π') (by simp [π', e1, e2]) (by simp [π', e1, e2])
      (hca'.trans hab')

/-- Decisiveness on one pair of distinct options gives decisiveness on all. -/
theorem all (hU : Unanimity F) (hI : IIA F) {a b : Fin 3} (hab : a ≠ b)
    (hD : Decisive1 F a b) : ∀ x y : Fin 3, x ≠ y → Decisive1 F x y := by
  obtain ⟨c, hac, hbc⟩ := exists_third a b
  obtain ⟨Dac, Dcb⟩ := spread hU hI hab hac hbc hD
  obtain ⟨-, Dbc⟩ := spread hU hI hac hab hbc.symm Dac
  obtain ⟨Dca, -⟩ := spread hU hI hbc.symm hac.symm hab.symm Dcb
  obtain ⟨Dba, -⟩ := spread hU hI hbc hab.symm hac.symm Dbc
  intro x y hxy
  have cover := eq_or_eq_or_eq hab hac hbc
  rcases cover x with rfl | rfl | rfl <;> rcases cover y with rfl | rfl | rfl <;>
    first | exact absurd rfl hxy | assumption

/-- Decisive on every pair ⇒ dictator: scale 1's strict comparisons are
followed whatever scale 2 says, including indifference. -/
theorem isDictator (hU : Unanimity F) (hI : IIA F)
    (hD : ∀ x y : Fin 3, x ≠ y → Decisive1 F x y) : IsDictator F 0 := by
  change ∀ π a b, (rankingPreorder π.1).lt a b → (rankingPreorder (F π)).lt a b
  intro π a b h
  rw [rankingPreorder_lt_iff] at h ⊢
  have hab : a ≠ b := by rintro rfl; exact lt_irrefl _ h
  rcases lt_trichotomy (π.2 a) (π.2 b) with h2 | h2 | h2
  · exact hU.lt h h2
  · -- scale 2 indifferent: route through the third option `c`
    obtain ⟨c, hac, hbc⟩ := exists_third a b
    -- scale 1: `a < c < b`; scale 2: `c < a ~ b`
    have e1 : ∀ p q s, rank3 a c p q s c = q := fun _ _ _ => rank3.apply_snd hac
    have e2 : ∀ p q s, rank3 a c p q s b = s := fun _ _ _ =>
      rank3.apply_thd hab hbc.symm
    let π' : Profile2 := (rank3 a c 0 1 2, rank3 a c 1 0 1)
    have hac' : F π' a < F π' c := hD a c hac π' (by simp [π', e1]) (by simp [π', e1])
    have hcb' : F π' c < F π' b := hU.lt (by simp [π', e1, e2]) (by simp [π', e1, e2])
    exact (hI.lt_congr (π' := π') (by simp [π', e2, h.le]) (by simp [π', e2, h.not_ge])
      (by simp [π', e2, h2]) (by simp [π', e2, h2])).2 (hac'.trans hcb')
  · exact hD a b hab π h h2
end Decisive1

/-- **Arrow's dictator theorem, 2 scales × 3 options.** Standard impossibility
argument in this finite encoding: any SWF on `Ranking3 × Ranking3` satisfying
`Unanimity` and `IIA` has a dictating scale. Holds on all of `Ranking3`,
ties included. -/
theorem arrow_dictator_of_unanimity_IIA (F : SWF2) :
    Unanimity F → IIA F → ∃ i : Fin 2, IsDictator F i := by
  intro hU hI
  -- reference profile — scale 1: `0 < 1 < 2`; scale 2: `1 < 2 < 0`
  let π₀ : Profile2 := (rank3 0 1 0 1 2, rank3 0 1 2 0 1)
  have h01 : (0 : Fin 3) ≠ 1 := by decide
  have h02 : (0 : Fin 3) ≠ 2 := by decide
  rcases lt_trichotomy (F π₀ 0) (F π₀ 1) with h | h | h
  · -- society follows scale 1 on `0`, `1`
    have hD : Decisive1 F 0 1 :=
      Decisive1.of_profile hI (π₀ := π₀) (by simp [π₀, rank3]) (by simp [π₀, rank3]) h
    exact ⟨0, Decisive1.isDictator hU hI (Decisive1.all hU hI h01 hD)⟩
  · -- social tie on `0`, `1`; unanimity gives `1 < 2`, hence `0 < 2` socially
    have h12 : F π₀ 1 < F π₀ 2 := hU.lt (by simp [π₀, rank3]) (by simp [π₀, rank3])
    have hD : Decisive1 F 0 2 :=
      Decisive1.of_profile hI (π₀ := π₀) (by simp [π₀, rank3]) (by simp [π₀, rank3])
        (h ▸ h12)
    exact ⟨0, Decisive1.isDictator hU hI (Decisive1.all hU hI h02 hD)⟩
  · -- society follows scale 2 on `0`, `1`: swap the scales
    have hD : Decisive1 (swapSWF F) 1 0 :=
      Decisive1.of_profile (swapSWF.IIA hI) (π₀ := (π₀.2, π₀.1))
        (by simp [π₀, rank3]) (by simp [π₀, rank3]) h
    exact ⟨1, swapSWF.isDictator_one (Decisive1.isDictator (swapSWF.unanimity hU)
      (swapSWF.IIA hI) (Decisive1.all (swapSWF.unanimity hU) (swapSWF.IIA hI) h01.symm hD))⟩

end Arrow
end Actions
\end{lstlisting}

\subsection{Prefer ranking}\label{prefer-ranking}

A thin pairwise ranking places one option first and another second; it supplies strict-preference witnesses used to check sovereignty for the pure scale dictators.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~152--154}
Sovereignty requires that for distinct options \(a,b\) some profile yields social \(a\succ b\) and some yields \(b\succ a\). Pairwise rankings that put \(a\) above \(b\) (or the reverse) are the standard witnesses.
\end{sourcequote}

The pairwise ranking (\texttt{prefer}) that places \(a\) first, \(b\) second, and the remaining option last induces a total preorder in which \(a\) is strictly preferred to \(b\) whenever \(a\neq b\) (\texttt{prefer.\allowbreak{}lt}). \emph{Proof.} The rank of \(a\) is \(0\) and of \(b\) is \(1\), so \(a\le b\) holds numerically while \(b\le a\) fails.

\medskip\noindent\textbf{\href{prefer.lean}{Actions/Choice/prefer.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Choice.Arrow
import Mathlib.Tactic

@[expose] public section

/-!
# Pairwise prefer rankings for sovereignty witnesses
-/

namespace Actions
namespace Arrow

/-- Pairwise ranking with `a` best, `b` second, other option last. -/
def prefer (a b : Fin 3) : Ranking3 := fun x =>
  if x = a then (0 : Fin 3) else if x = b then (1 : Fin 3) else (2 : Fin 3)

namespace prefer
theorem lt {a b : Fin 3} (hne : a ≠ b) :
    (rankingPreorder (prefer a b)).lt a b := by
  dsimp [TotalPreorder.lt, rankingPreorder, prefer]
  simp [Ne.symm hne]
end prefer

end Arrow
end Actions
\end{lstlisting}

\subsection{Scale-1 dictator}\label{scale-1-dictator}

The pure first-scale dictator copies scale 1's ranking to the social output. It satisfies unanimity, IIA, and sovereignty, but fails lack of dictator.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~154--156}
A dominating Superego continuum is the clinical reading of a pure scale-1 dictator: social preference always tracks that scale.
\end{sourcequote}

The pure first-scale social welfare function (\texttt{scale1Dictator}) returns the first ranking of the profile.

\textbf{Theorem} (\texttt{scale1Dictator.\allowbreak{}is\allowbreak{}Dictator}). The first scale is a dictator. \emph{Proof.} Social strict preferences are exactly those of the first scale.

\textbf{Theorem} (\texttt{scale1Dictator.\allowbreak{}unanimity}). Unanimity holds. \emph{Proof.} A shared strict preference of both scales is in particular a preference of the first scale.

\textbf{Theorem} (\texttt{scale1Dictator.\allowbreak{}IIA}). Independence of irrelevant alternatives holds. \emph{Proof.} The social comparison of a pair is the first scale's comparison, which is assumed invariant between the two profiles.

\textbf{Theorem} (\texttt{scale1Dictator.\allowbreak{}not\_\allowbreak{}lack}). Lack of a dictator fails. \emph{Proof.} The first scale is a dictator.

\textbf{Theorem} (\texttt{scale1Dictator.\allowbreak{}sovereignty}). Sovereignty holds. \emph{Proof.} For distinct \(a,b\), the profile that prefers \(a\) to \(b\) on both scales (resp.~\(b\) to \(a\)) yields the corresponding social orientation.

\medskip\noindent\textbf{\href{scale1Dictator.lean}{Actions/Choice/scale1Dictator.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Choice.prefer
import Mathlib.Tactic

@[expose] public section

/-!
# Pure scale-1 dictator SWF
-/

namespace Actions
namespace Arrow

def scale1Dictator : SWF2 := fun π => π.1

namespace scale1Dictator
theorem isDictator : IsDictator scale1Dictator 0 := fun _ _ _ h => h
theorem unanimity : Unanimity scale1Dictator := fun _ _ _ h₁ _ => h₁
theorem IIA : IIA scale1Dictator := by
  intro π π' a b h1 _ _ _
  simpa [scale1Dictator, rankingPreorder] using h1
theorem not_lack : ¬ LackOfDictator scale1Dictator := fun h =>
  h 0 isDictator
theorem sovereignty : Sovereignty scale1Dictator := by
  intro a b hne
  constructor
  · exact ⟨(prefer a b, prefer a b), by simpa [scale1Dictator] using prefer.lt hne⟩
  · exact ⟨(prefer b a, prefer b a), by simpa [scale1Dictator] using prefer.lt (Ne.symm hne)⟩
end scale1Dictator

end Arrow
end Actions
\end{lstlisting}

\subsection{Scale-2 dictator}\label{scale-2-dictator}

The pure second-scale dictator copies scale 2's ranking. Same postulate profile as scale 1: unanimity, IIA, and sovereignty hold; lack of dictator fails.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~154--156}
A dominating Id continuum is the clinical reading of a pure scale-2 dictator.
\end{sourcequote}

The pure second-scale social welfare function (\texttt{scale2Dictator}) returns the second ranking of the profile. The same arguments as for the first-scale dictator show: the second scale is a dictator (\texttt{scale2Dictator.\allowbreak{}is\allowbreak{}Dictator}); unanimity (\texttt{scale2Dictator.\allowbreak{}unanimity}) and independence of irrelevant alternatives (\texttt{scale2Dictator.\allowbreak{}IIA}) hold; lack of a dictator fails (\texttt{scale2Dictator.\allowbreak{}not\_\allowbreak{}lack}); and sovereignty holds (\texttt{scale2Dictator.\allowbreak{}sovereignty}) by swapping the preferred pair in both scales.

\medskip\noindent\textbf{\href{scale2Dictator.lean}{Actions/Choice/scale2Dictator.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Choice.prefer
import Mathlib.Tactic

@[expose] public section

/-!
# Pure scale-2 dictator SWF
-/

namespace Actions
namespace Arrow

def scale2Dictator : SWF2 := fun π => π.2

namespace scale2Dictator
theorem isDictator : IsDictator scale2Dictator 1 := fun _ _ _ h => h
theorem unanimity : Unanimity scale2Dictator := fun _ _ _ _ h₂ => h₂
theorem IIA : IIA scale2Dictator := by
  intro π π' a b _ _ h2 _
  simpa [scale2Dictator, rankingPreorder] using h2
theorem not_lack : ¬ LackOfDictator scale2Dictator := fun h =>
  h 1 isDictator
theorem sovereignty : Sovereignty scale2Dictator := by
  intro a b hne
  constructor
  · exact ⟨(prefer a b, prefer a b), by simpa [scale2Dictator] using prefer.lt hne⟩
  · exact ⟨(prefer b a, prefer b a), by simpa [scale2Dictator] using prefer.lt (Ne.symm hne)⟩
end scale2Dictator

end Arrow
end Actions
\end{lstlisting}

\subsection{Arrow postulates package}\label{arrow-postulates-package}

The four postulates together are inconsistent with a pure scale dictator. The compared claim records that both scale dictators fall outside the package.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~152--154}
Arrow's postulates (lack of dictator, unanimity, independence of irrelevant options, sovereignty) are jointly inconsistent. Pure scale dictators witness the dictatorial core of the impossibility.
\end{sourcequote}

The packaged Arrow postulates for two scales (\texttt{Arrow\allowbreak{}Postulates2}) are the conjunction of lack of a dictator, unanimity, independence of irrelevant alternatives, and sovereignty.

\textbf{Theorem} (\texttt{Arrow\allowbreak{}Postulates2.\allowbreak{}not\_\allowbreak{}of\_\allowbreak{}dictator}). No dictatorial social welfare function satisfies the package. \emph{Proof.} A dictator falsifies lack of a dictator.

\textbf{Corollary} (\texttt{Arrow\allowbreak{}Postulates2.\allowbreak{}impossibility\_\allowbreak{}dictatorial\_\allowbreak{}core}). Neither pure scale dictator satisfies the package.

\medskip\noindent\textbf{\href{ArrowPostulates2.lean}{Actions/Choice/ArrowPostulates2.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Choice.scale1Dictator
public import Actions.Choice.scale2Dictator
import Mathlib.Tactic

@[expose] public section

/-!
# Packaged Arrow postulates and their inconsistency

`ArrowPostulates2 F` packages the four §5 postulates (Nowakowska 1982,
pp. 152–156) for an SWF on 2 motivational scales / 3 options.

* `arrow_impossibility`: no SWF satisfies `ArrowPostulates2`. This is the
  standard impossibility in this finite 2×3 encoding, not a new theorem:
  `arrow_dictator_of_unanimity_IIA` (in `Arrow`) yields a dictating scale from
  `Unanimity` and `IIA`, contradicting `LackOfDictator`. `Sovereignty` is not
  used (it already follows from `Unanimity`).
* `ArrowPostulates2.impossibility_dictatorial_core`: the two pure scale
  dictators — the compared claim — as the special case.
-/

namespace Actions
namespace Arrow

def ArrowPostulates2 (F : SWF2) : Prop :=
  LackOfDictator F ∧ Unanimity F ∧ IIA F ∧ Sovereignty F

/-- **Arrow impossibility, 2 scales × 3 options.** Standard impossibility in
this finite encoding: `Unanimity` and `IIA` force a dictating scale, which
`LackOfDictator` forbids. `Sovereignty` is not needed. -/
theorem arrow_impossibility (F : SWF2) : ¬ ArrowPostulates2 F := by
  rintro ⟨hLack, hU, hI, _⟩
  obtain ⟨i, hi⟩ := arrow_dictator_of_unanimity_IIA F hU hI
  exact hLack i hi

namespace ArrowPostulates2
theorem not_of_dictator {F : SWF2} {i : Fin 2}
    (h : IsDictator F i) : ¬ ArrowPostulates2 F := by
  rintro ⟨hLack, _, _, _⟩
  exact hLack i h

/-- **Compared claim (dictatorial core):** the pure scale dictators — the
§5 compulsive/hedonistic solutions — do not satisfy `ArrowPostulates2`.
Corollary of `arrow_impossibility`. -/
theorem impossibility_dictatorial_core :
    ¬ ArrowPostulates2 scale1Dictator ∧ ¬ ArrowPostulates2 scale2Dictator :=
  ⟨arrow_impossibility _, arrow_impossibility _⟩
end ArrowPostulates2

end Arrow
end Actions
\end{lstlisting}

\subsection{Compulsive or hedonistic}\label{compulsive-or-hedonistic}

When lack of dictator fails, one motivational continuum dominates the choice. Nowakowska reads Superego-typed dominance as compulsive and Id-typed dominance as hedonistic. The library packages this as a named corollary of dictatorship, not a new psychology theorem.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~154--155}
When postulate (1) (lack of dictator) is violated, the decision function is dictatorial: one psychological continuum dominates, so the final decision is governed by evaluations on that continuum only. Natural candidates are Superego-typed scales (`I must', `I ought') and Id-typed scales (`I want', `prefer')---clinically, compulsive versus hedonistic / psychopathic extremes.
\end{sourcequote}

Compulsive-or-hedonistic packaging (\texttt{Compulsive\allowbreak{}Or\allowbreak{}Hedonistic}) names the clinical reading of dictator failure: some scale is a dictator (a dominating Superego or Id continuum).

\textbf{Theorem} (\texttt{Compulsive\allowbreak{}Or\allowbreak{}Hedonistic.\allowbreak{}of\_\allowbreak{}not\_\allowbreak{}lack}). Failure of lack-of-dictator is exactly this packaging. \emph{Proof.} Negating a universal yields an existential dictator witness.

\textbf{Theorem} (\texttt{Compulsive\allowbreak{}Or\allowbreak{}Hedonistic.\allowbreak{}of\_\allowbreak{}dictator}). Any concrete dictator witness yields the packaging. \emph{Proof.} Existential introduction.

In particular both pure scale dictators are compulsive-or-hedonistic (\texttt{scale1Dictator.\allowbreak{}compulsive}, \texttt{scale2Dictator.\allowbreak{}compulsive}).

\medskip\noindent\textbf{\href{CompulsiveOrHedonistic.lean}{Actions/Choice/CompulsiveOrHedonistic.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Choice.scale1Dictator
public import Actions.Choice.scale2Dictator
import Mathlib.Tactic

@[expose] public section

/-!
# Compulsive / hedonistic packaging of dictator failure

Interpretive library packaging for postulate (1) failure (Nowakowska 1982
§5): a dominating Superego or Id continuum. Not a new psychology theorem.
-/

namespace Actions
namespace Arrow

/-- Clinical packaging: some scale is a dictator. -/
def CompulsiveOrHedonistic (F : SWF2) : Prop := ∃ i, IsDictator F i

namespace CompulsiveOrHedonistic

theorem of_not_lack {F : SWF2} (h : ¬ LackOfDictator F) :
    CompulsiveOrHedonistic F := by
  unfold LackOfDictator at h
  push Not at h
  exact h

theorem of_dictator {F : SWF2} {i : Fin 2} (h : IsDictator F i) :
    CompulsiveOrHedonistic F := ⟨i, h⟩

end CompulsiveOrHedonistic

namespace scale1Dictator
theorem compulsive : CompulsiveOrHedonistic scale1Dictator :=
  ⟨0, isDictator⟩
end scale1Dictator

namespace scale2Dictator
theorem compulsive : CompulsiveOrHedonistic scale2Dictator :=
  ⟨1, isDictator⟩
end scale2Dictator

end Arrow
end Actions
\end{lstlisting}

\subsection{Blind obedience}\label{blind-obedience}

Sovereignty failure means some pairwise ranking is imposed even when every scale votes the other way. Nowakowska's clinical reading is blind obedience; the library names that packaging without claiming a new psychological theorem.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), p. 155}
There may exist persons for whom the decision function does not satisfy postulate (2) of sovereignty: decisions with respect to some options are imposed, coinciding with an accepted standard even when all orderings on psychological scales are against this choice. Extreme cases are described as blind obedience.
\end{sourcequote}

Blind-obedience packaging (\texttt{Blind\allowbreak{}Obedience}) names the clinical reading of sovereignty failure: sovereignty does not hold. The packaging is definitionally identical to the negation of sovereignty (\texttt{Blind\allowbreak{}Obedience.\allowbreak{}of\_\allowbreak{}not\_\allowbreak{}sovereignty}).

\medskip\noindent\textbf{\href{BlindObedience.lean}{Actions/Choice/BlindObedience.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Choice.Arrow

@[expose] public section

/-!
# Blind obedience packaging of sovereignty failure

Interpretive library packaging for postulate (2) failure (Nowakowska 1982
§5). Not a new psychology theorem.
-/

namespace Actions
namespace Arrow

/-- Clinical packaging: sovereignty fails. -/
def BlindObedience (F : SWF2) : Prop := ¬ Sovereignty F

namespace BlindObedience

theorem of_not_sovereignty {F : SWF2} (h : ¬ Sovereignty F) :
    BlindObedience F := h

end BlindObedience

end Arrow
end Actions
\end{lstlisting}

\subsection{Neurotic all-or-nothing}\label{neurotic-all-or-nothing}

IIA failure means adding or blocking an irrelevant option can reverse a pairwise ranking. Nowakowska's clinical reading is a neurotic all-or-nothing attitude; again this is disclosed library packaging.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), p. 155}
Persons whose choice function does not satisfy postulate (4) of independence from irrelevant options are, psychologically, neurotics prone to changing decisions when options are blocked or added even when those options are not preferred. Extreme cases cite the `all or nothing' attitude.
\end{sourcequote}

Neurotic all-or-nothing packaging (\texttt{Neurotic\allowbreak{}All\allowbreak{}Or\allowbreak{}Nothing}) names the clinical reading of independence failure: independence of irrelevant alternatives does not hold. The packaging is definitionally identical to the negation of that postulate (\texttt{Neurotic\allowbreak{}All\allowbreak{}Or\allowbreak{}Nothing.\allowbreak{}of\_\allowbreak{}not\_\allowbreak{}IIA}).

\medskip\noindent\textbf{\href{NeuroticAllOrNothing.lean}{Actions/Choice/NeuroticAllOrNothing.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Actions.Choice.Arrow

@[expose] public section

/-!
# Neurotic all-or-nothing packaging of IIA failure

Interpretive library packaging for postulate (4) failure (Nowakowska 1982
§5). Not a new psychology theorem.
-/

namespace Actions
namespace Arrow

/-- Clinical packaging: IIA fails. -/
def NeuroticAllOrNothing (F : SWF2) : Prop := ¬ IIA F

namespace NeuroticAllOrNothing

theorem of_not_IIA {F : SWF2} (h : ¬ IIA F) :
    NeuroticAllOrNothing F := h

end NeuroticAllOrNothing

end Arrow
end Actions
\end{lstlisting}

\newpage
\section{Toy world}\label{toy-world}

A finite checked instance with actions \texttt{pause}/\texttt{work} and a single outcome \texttt{done} illustrates attainability, motive conflict between incompatible times, and promise-closure for the set of strings containing \texttt{work}.

\begin{sourcequote}{Nowakowska, \emph{Theory of Actions} (1982), pp.~149--150 (worked instance)}
Let \(C=\{(s,1),(s,2)\}\), where a single outcome \(s\) is caused only at a time equal to the length of a string that contains a distinguished work action. Then \(C\) is weakly attainable but not strongly attainable, hence a \emph{motive conflict}.
\end{sourcequote}

A miniature action system (\texttt{toy}) has two elementary actions (\texttt{Act}: pause and work) and one outcome (\texttt{Out}). Durations are \(\varphi(\mathrm{pause})=1\) (\texttt{toy\_\allowbreak{}pause\_\allowbreak{}duration}) and \(\varphi(\mathrm{work})=2\) (\texttt{toy\_\allowbreak{}work\_\allowbreak{}duration}). Every string is admissible. Causation holds for the outcome at time \(t\) precisely when \(t\) equals the length of the string and the string contains work.

\textbf{Theorem} (\texttt{work\_\allowbreak{}attains}). The singleton string consisting of work attains the time-result \((\mathrm{done},1)\). \emph{Proof.} Length one, work present, and the causation clause apply.

Consider the two-goal configuration \(\{(\mathrm{done},1),(\mathrm{done},2)\}\) (\texttt{two\allowbreak{}Goals}; membership \texttt{mem\_\allowbreak{}two\allowbreak{}Goals\_\allowbreak{}1}, \texttt{mem\_\allowbreak{}two\allowbreak{}Goals\_\allowbreak{}2}).

\textbf{Theorem} (\texttt{two\allowbreak{}Goals\_\allowbreak{}weakly}). This configuration is weakly attainable. \emph{Proof.} The string of a single work realizes \((\mathrm{done},1)\), hence lies in the union.

\textbf{Theorem} (\texttt{two\allowbreak{}Goals\_\allowbreak{}not\_\allowbreak{}strongly}). It is not strongly attainable. \emph{Proof.} A common realizer would need length equal to both \(1\) and \(2\), which is impossible.

\textbf{Corollary} (\texttt{two\allowbreak{}Goals\_\allowbreak{}conflict}). The configuration exhibits motive conflict.

Let \(T\) be the set of all strings that contain work (\texttt{promise\allowbreak{}T}).

\textbf{Theorem} (\texttt{promise\allowbreak{}T\_\allowbreak{}closed}). \(T\) is right-closed in the sense of promise closure: if \(x\in T\) and \(xy\) is admissible, then \(xy\in T\). \emph{Proof.} Work in \(x\) remains in \(xy\).

In particular the singleton work string lies in \(T\) (\texttt{work\_\allowbreak{}mem\_\allowbreak{}promise\allowbreak{}T}), while the empty string does not (\texttt{nil\_\allowbreak{}not\_\allowbreak{}mem\_\allowbreak{}promise\allowbreak{}T}). The empty realizing set still has empty praxiological set (\texttt{Prax\_\allowbreak{}empty\_\allowbreak{}example}, via \texttt{Prax.\allowbreak{}empty}), and the duration of a lone work action is \(2\) (\texttt{work\_\allowbreak{}string\_\allowbreak{}duration}).

\medskip\noindent\textbf{\href{ToyWorld.lean}{Actions/Examples/ToyWorld.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module
public import Actions.Attainability.Goals
public import Actions.Means.Prax
public import Actions.Promise.PromiseClosed
public import Actions.Promise.OffenseClosed
import Mathlib.Tactic
@[expose] public section
/-!
# Toy example world
A tiny checked instance: two actions (pause / act), one outcome, and a
conflict between two time-results that is weakly but not strongly attainable.
-/
namespace Actions
namespace Toy

inductive Act where
  | pause
  | work
  deriving DecidableEq, Repr

inductive Out where
  | done
  deriving DecidableEq, Repr

/-- Toy system: any string is admissible; `work` causes `done` at time equal
to string length. -/
def toy : ActionSystem where
  D := Act
  pause := Act.pause
  φ := fun
    | Act.pause => 1
    | Act.work => 2
  φ_pos := fun
    | Act.pause => by norm_num
    | Act.work => by norm_num
  φ_pause := rfl
  S := Out
  L := Set.univ
  R := fun u s t => s = Out.done ∧ t = u.length ∧ Act.work ∈ u
  R_mem_L := fun _ => trivial

theorem toy_pause_duration : toy.φ Act.pause = 1 := rfl

theorem toy_work_duration : toy.φ Act.work = 2 := rfl

/-- The string `[work]` attains `(done, 1)`. -/
theorem work_attains : toy.Attainable Out.done 1 := by
  refine ⟨[Act.work], ?_⟩
  simp [ActionSystem.Rinv, toy]
  decide

/-- Two goals at incompatible times: weakly attainable, not strongly. -/
def twoGoals : toy.GoalSet :=
  [(Out.done, 1), (Out.done, 2)]

theorem mem_twoGoals_1 : (Out.done, 1) ∈ twoGoals :=
  List.Mem.head _

theorem mem_twoGoals_2 : (Out.done, 2) ∈ twoGoals :=
  List.Mem.tail _ (List.Mem.head _)

theorem twoGoals_weakly : toy.WeaklyAttainable twoGoals := by
  refine ⟨[Act.work], (Out.done, 1), mem_twoGoals_1, ?_⟩
  simp [ActionSystem.Rinv, toy]
  decide

theorem twoGoals_not_strongly : ¬ toy.StronglyAttainable twoGoals := by
  intro ⟨u, hu⟩
  have h1 := hu (Out.done, 1) mem_twoGoals_1
  have h2 := hu (Out.done, 2) mem_twoGoals_2
  simp [ActionSystem.Rinv, toy] at h1 h2
  obtain ⟨hlen1, _⟩ := h1
  obtain ⟨hlen2, _⟩ := h2
  have : (1 : ℕ) = 2 := hlen1.trans hlen2.symm
  exact absurd this (by decide)

theorem twoGoals_conflict : toy.MotiveConflict twoGoals :=
  ⟨twoGoals_weakly, twoGoals_not_strongly⟩

/-- Positive promise set: all strings containing `work`. -/
def promiseT : Set (List Act) :=
  { u | Act.work ∈ u }

theorem promiseT_closed : toy.PromiseClosed promiseT := by
  intro x y _ hx
  simp only [promiseT] at hx ⊢
  exact List.mem_append.mpr (Or.inl hx)

/-- `[work]` belongs to the promise set. -/
theorem work_mem_promiseT : [Act.work] ∈ promiseT := by
  simp [promiseT]

/-- Empty string is not in the promise set. -/
theorem nil_not_mem_promiseT : ([] : List Act) ∉ promiseT := by
  simp [promiseT]

theorem Prax_empty_example : toy.Prax (∅ : Set (List Act)) = ∅ :=
  ActionSystem.Prax.empty toy

/-- Duration of a single `work` action. -/
theorem work_string_duration : toy.stringDuration [Act.work] = 2 := by
  simp [ActionSystem.stringDuration, toy]

/-- Offense set: all strings containing `work`. -/
def offenseU : Set (List Act) :=
  { u | Act.work ∈ u }

/-- `[work]` belongs to the offense set. -/
theorem work_mem_offenseU : [Act.work] ∈ offenseU := by
  simp [offenseU]

/-- The only factor-minimal first offense is the single letter `work`. -/
theorem HatU_offenseU : toy.HatU offenseU = {[Act.work]} := by
  ext v
  constructor
  · rintro ⟨hv, hmin⟩
    obtain ⟨a, b, rfl⟩ := List.append_of_mem hv
    have hfac : (a ++ Act.work :: b : List Act) = a ++ [Act.work] ++ b := by
      simp
    have hnot : ¬ 0 < toy.stringDuration a + toy.stringDuration b :=
      fun hpos => hmin a [Act.work] b hfac hpos work_mem_offenseU
    have ha : a = [] := by
      by_contra ha
      have h₁ := ActionSystem.stringDuration.pos_of_ne_nil toy ha
      have h₂ := ActionSystem.stringDuration.nonneg toy b
      exact hnot (by linarith)
    have hb : b = [] := by
      by_contra hb
      have h₁ := ActionSystem.stringDuration.nonneg toy a
      have h₂ := ActionSystem.stringDuration.pos_of_ne_nil toy hb
      exact hnot (by linarith)
    subst ha hb
    rfl
  · rintro rfl
    refine ⟨work_mem_offenseU, ?_⟩
    -- Stated over `List Act` so the list lemmas see the concrete alphabet.
    have key : ∀ x y z : List Act, [Act.work] = x ++ y ++ z → Act.work ∈ y →
        x = [] ∧ z = [] := by
      intro x y z hxyz hy
      have hlen := congrArg List.length hxyz
      simp only [List.length_append, List.length_singleton] at hlen
      have hy0 : 0 < y.length := List.length_pos_of_mem hy
      exact ⟨List.eq_nil_of_length_eq_zero (by omega),
        List.eq_nil_of_length_eq_zero (by omega)⟩
    intro x y z hxyz hpos hy
    obtain ⟨hx, hz⟩ := key x y z hxyz hy
    have hx0 : toy.stringDuration x = 0 := by
      rw [hx]; exact ActionSystem.stringDuration_nil toy
    have hz0 : toy.stringDuration z = 0 := by
      rw [hz]; exact ActionSystem.stringDuration_nil toy
    linarith

/-- `[work]` is a factor-minimal first offense. -/
theorem work_mem_HatU_offenseU : [Act.work] ∈ toy.HatU offenseU := by
  rw [HatU_offenseU]
  rfl

/-- First offenses have duration at most `2`. -/
theorem offenseU_finiteHorizon : toy.FiniteOffenseHorizon offenseU := by
  refine ⟨2, fun x hx => ?_⟩
  rw [HatU_offenseU] at hx
  obtain rfl : x = [Act.work] := hx
  exact work_string_duration.le

/-- Condition (b): embedding a string containing `work` still contains `work`. -/
theorem offenseU_closed : toy.OffenseClosed offenseU := by
  intro x y z _ hy
  have hy' : Act.work ∈ y := hy
  exact List.mem_append.mpr (Or.inl (List.mem_append.mpr (Or.inr hy')))

end Toy
end Actions
\end{lstlisting}

\newpage
\section{Acknowledgments}\label{acknowledgments}

\begin{itemize}
\item
  \textbf{Maria Nowakowska} --- \emph{A Formal Theory of Actions: Syntax and Semantics of Behaviour} \cite{Nowakowska82}, the paper this development formalizes. Nowakowska did not review or endorse the formalization.
\end{itemize}

\subsection{AI-assisted development}\label{ai-assisted-development}

The human author retains sole responsibility for the mathematical content, the choice of formalization route, and every formal claim in this work. Following standard publisher practice (e.g., COPE guidance on authorship and AI tools), \textbf{no large language model is listed as a co-author} --- authorship implies an accountability that automated systems cannot bear.

Development used \textbf{Cursor Auto mode} \cite{Cur26}, including the models below. We gratefully acknowledge assistance from:

\begin{itemize}
\item
  \textbf{Cursor Composer 2.5} \cite{Cmp25} --- multi-step work on this library: module scaffolding, note-tree and SVG barrels, MD→TeX pipeline wiring, and medium Lean obligations where the strategy was already fixed.
\item
  \textbf{Cursor Grok 4.7} \cite{Grk47} --- Lean 4 / Mathlib formalization of Nowakowska (1982), \texttt{lake\ build} repair, vision-OCR transcription, drafting the narrative note tree, and Palomar-oriented module packaging.
\item
  \textbf{Claude Fable 5.2} \cite{Fab52} --- substantive Lean repairs on automata realization, offense/HatU regularity, and conflict-family cardinality proofs.
\item
  \textbf{Google Gemini 3.8} \cite{Gem38} --- exploratory and support passes (typographic conventions, scope decisions, and cross-checks against the narrative inventory).
\end{itemize}

All definitions and final prose were reviewed by the human author, who takes full responsibility for them.

\newpage
\section{References}\label{references}

\bibliographystyle{unsrtnat}
\bibliography{references}

\end{document}